\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools}
\usepackage{microtype}
\usepackage[table]{xcolor}
\usepackage{graphicx,array,tabularx}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{hyperref}
\usepackage{bookmark}
\usepackage{needspace}
\definecolor{ink}{HTML}{253D55}
\definecolor{ocean}{HTML}{006965}
\definecolor{rust}{HTML}{A84A19}
\definecolor{arxivblue}{HTML}{0044CC}
\hypersetup{colorlinks=true,linkcolor=arxivblue,citecolor=arxivblue,urlcolor=arxivblue,
  pdfauthor={Dantong Li},pdftitle={Infinite or Indefinite: The Query Cost of Simulating the Quantum Switch},
  pdfdisplaydoctitle=true,bookmarksnumbered=true,bookmarksopen=true,bookmarksopenlevel=0}
\newcolumntype{L}[1]{>{\raggedright\arraybackslash}m{#1}}
\newcolumntype{Y}{>{\raggedright\arraybackslash}X}
\newcommand{\papergrid}{%
  \small\setlength{\tabcolsep}{8pt}%
  \setlength{\arrayrulewidth}{.55pt}%
  \arrayrulecolor{ink!42}%
  \renewcommand{\arraystretch}{1.50}}
\newcommand{\gridhead}{\rowcolor{ink!7}\color{ink}\bfseries}
\newcommand{\ghead}[1]{\textcolor{ink}{\textbf{#1}}}
\newcommand{\seclink}[1]{\hyperref[#1]{\S\ref*{#1}}}
\newcommand{\applink}[1]{\hyperref[#1]{App.~\ref*{#1}}}
\newcommand{\doi}[1]{doi: \href{https://doi.org/#1}{\begingroup\urlstyle{rm}\nolinkurl{#1}\endgroup}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\eps}{\varepsilon}
\newcommand{\ket}[1]{\lvert#1\rangle}
\newcommand{\bra}[1]{\langle#1\rvert}
\newcommand{\proj}[1]{\ket{#1}\!\bra{#1}}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\ej}[1]{\langle #1\rangle}
\newcommand{\Tr}{\operatorname{Tr}}
\newcommand{\av}{\operatorname{tr}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\TD}{\operatorname{TD}}
\newcommand{\SW}{\mathcal S}
\newcommand{\Swap}{\mathsf{SWAP}}
\newcommand{\real}{\operatorname{Re}}
\newcommand{\D}{\mathcal D}
\newcommand{\T}{\mathcal T}
\newcommand{\flag}{\bot}
\newcommand{\Bin}{\operatorname{Bin}}
\newcommand{\hs}{\mathrm{HS}}
\newcommand{\diag}{\operatorname{diag}}
\renewcommand{\Re}{\operatorname{Re}}
\newcommand{\first}{\mathsf{AB}}
\newcommand{\second}{\mathsf{BA}}
\allowdisplaybreaks[1]
\begin{document}

\title{\textbf{Infinite or Indefinite:\\The Query Cost of Simulating the Quantum Switch}}
\author{Dantong Li\\[4pt]{\normalsize Department of Computer Science, Yale University}}
\date{December 2026}
\maketitle

\ifdefined\XeTeXversion
  % Keep uniform spacing between sentences when font expansion is unavailable.
  \frenchspacing
\fi
\pdfbookmark[1]{Abstract}{abstract}
\begin{abstract}
\noindent
The quantum switch applies two unknown channels in a superposition
of orders with one call to each. In dimension $d\ge2$, no finite
ordinary circuit can do this exactly for all channels, even when both
boxes implement the same fair mixture of two unknown unitaries. At
fixed positive error below $1/2$ in half the diamond norm, the quadratic
cost in $d$ was known. Earlier simulations used $O(d^2/\eps)$ calls for
error $\eps$. Optimal storage and retrieval of a single channel reduces
this to $O(d^2/\eps^{1/2})$. We break this barrier with a fixed three-batch
circuit using $O(d^2/\eps^{1/3})$ calls. For any fixed $0<\eps_0<1/2$,
we prove a matching lower bound for all $0<\eps\le\eps_0$, even for
identical channels of unrestricted Kraus rank and control $\ket+$.
With separate call budgets $1\le M_A\le M_B$, the optimal worst-case
error over all pairs is $\Theta(\min\{1,d^2/M_A\}\min\{1,d^2/M_B\}^2)$.
The switch can also save exponentially many calls when we ask for just one output bit. In
a noise test motivated by quantum error correction, a device makes an
unread measurement in a hidden basis. Reusing a single Haar basis gives
dephasing, while drawing a fresh one on every call gives depolarizing
noise. The two channels have the same average gate fidelity. Switching
two calls and measuring the control distinguishes them with bounded
error in $O(1)$ trials. Ordinary circuits need $\Omega(\sqrt d)$ calls,
exponentially many in the number of qubits. All lower bounds allow
adaptive queries and unlimited quantum memory.
\end{abstract}

\medskip
\begin{quote}
\pdfbookmark[1]{AI disclosure}{disclosure}
\phantomsection\label{sec:authors}
\small\hyphenpenalty=10000\exhyphenpenalty=10000\relax
\noindent\textbf{AI disclosure.} The author chose the research questions,
directed the work, and suggested specific proof techniques for v1.
In v2, AI simplified the proof of Theorem~\ref{thm:exact-simulation} and
closed the gap for approximate simulation (Theorems~\ref{thm:simulation-summary}
and~\ref{thm:separate}). AI wrote the text. The author guided the content
and organization, worked on the visual aids, and used a custom AI revision
skill to refine the whole paper until satisfied with the abstract and
introduction. Readers may find it helpful to consult their own AI assistant
when working through the rest of v2. This paper is formalized in Lean~4 on
\href{https://github.com/dtlics/Indefinite-Causal-Order}{GitHub}.
\end{quote}
\clearpage

\section{Introduction}\label{sec:intro}

The \emph{quantum switch} calls each of two unknown channels
$A$ and $B$ once~\cite{chiribella2013}. A control qubit in $\ket0$
sends the target through $A$ then $B$, and $\ket1$ reverses
the order. With $\ket+$ the switch puts the two orders in superposition
(Figure~\ref{fig:access}). We can see them interfere by measuring
the control in the $X$ basis. Even after we discard the target,
the probabilities of $\ket+$ and $\ket-$ can depend on $A$ and $B$.
If we first measured the control in the computational basis
to choose an order, the two outcomes of the final $X$ measurement
would always be equally likely.

Without a switch, how many calls does a standard quantum circuit
need to reproduce the joint output on the control and target~\cite{chiribella2013,araujo2015}?
If $A$ is unitary, one extra call suffices~\cite{chiribella2013,bavaresco2025}.
In the sequence $A,B,A$, controlled swaps send the target through
the first $A$ on $\ket0$ and the last $A$ on $\ket1$. The other
call acts on a spare register, which ends in the same state either
way. Now let $A$ be a mixture of two unitaries. A fresh private
coin toss selects one on each call. The switch calls $A$ once, so both
orders share that draw. The circuit calls $A$ twice. If the draws differ,
the spare can end in different states on the two routes. Discarding
it can then weaken the interference.

\begin{figure}[!bhtp]
\centering
\begin{tikzpicture}[x=1cm,y=.94cm,>=Latex,font=\small,
  gate/.style={draw=ocean,line width=.65pt,fill=ocean!6,inner sep=1pt,
      minimum width=7.4mm,minimum height=5.5mm,rounded corners=1pt},
  gateB/.style={gate,draw=rust,fill=rust!6},
  lab/.style={font=\footnotesize\sffamily,text=ink,anchor=east,inner sep=1pt},
  title/.style={font=\small\sffamily\bfseries,text=ink,anchor=west,inner sep=0pt},
  wire/.style={draw=ink,semithick},
  arrow/.style={wire,-{Latex[length=1.6mm]}},
  pathzero/.style={draw=ink,line width=.82pt},
  pathone/.style={draw=ink,line width=.82pt,dash pattern=on 2.4pt off 1.6pt},
  inst/.style={draw=ink,fill=ink!4,rounded corners=1pt,minimum height=1.86cm,
      minimum width=7.2mm,inner sep=1pt},
  classic/.style={draw=rust!86!black,double,double distance=.78pt,line width=.42pt}]
\node[title] at (0,1.66) {(a) Quantum switch};
\draw[ink!36,dashed,rounded corners=3pt] (1.66,-.97) rectangle (4.86,.91);
\node[lab] at (1.02,1.17) {control};
\draw[arrow] (1.17,1.17)--(5.42,1.17);
\fill[ink] (3.26,1.17) circle(1.8pt);
\draw[wire] (3.26,1.17)--(3.26,.91);
\node[lab] at (1.02,-.03) {target};
\draw[wire] (1.17,-.03)--(1.48,-.03);
\node[gate] (A) at (3.26,.47) {$A$};
\node[gateB] (B) at (3.26,-.53) {$B$};
\draw[pathzero] (1.48,-.03) .. controls (1.94,-.03) and (2.03,.55) .. ([yshift=2.1pt]A.west);
\draw[pathone] (1.48,-.03) .. controls (1.94,-.03) and (2.03,-.61) .. ([yshift=-2.1pt]B.west);
\draw[pathone,-{Latex[length=1.2mm,width=.97mm]}] ([yshift=-2.1pt]B.east) .. controls (4.62,-.61) and (4.5,-.22) ..
 (3.26,-.03) .. controls (2.02,.16) and (1.90,.4) .. ([yshift=-2.1pt]A.west);
\draw[pathzero,preaction={draw=white,line width=2.8pt},-{Latex[length=1.2mm,width=.97mm]}] ([yshift=2.1pt]A.east)
 .. controls (4.62,.55) and (4.5,.16) .. (3.26,-.03)
 .. controls (2.02,-.22) and (1.90,-.46) .. ([yshift=2.1pt]B.west);
\draw[pathzero] ([yshift=2.1pt]B.east) .. controls (4.43,-.46) and (4.61,-.03) .. (5.06,-.03);
\draw[pathone] ([yshift=-2.1pt]A.east) .. controls (4.43,.40) and (4.61,-.03) .. (5.06,-.03);
\draw[arrow] (5.06,-.03)--(5.42,-.03);
\draw[pathzero] (.34,-1.32)--(.96,-1.32);
\node[lab,anchor=west] at (1.03,-1.32) {$\ket0$\ \ $A$ then $B$};
\draw[pathone] (2.98,-1.32)--(3.6,-1.32);
\node[lab,anchor=west] at (3.67,-1.32) {$\ket1$\ \ $B$ then $A$};
\draw[ink!30,thin] (5.76,-1.49)--(5.76,1.78);
\node[title] at (6.12,1.66) {(b) Ordinary circuit with adaptive queries};
\begin{scope}[yshift=-1.4mm]
\node[lab] at (7.21,.66) {query};
\node[lab,align=right,text=rust!85!black] at (7.21,0) {classical\\[-1pt]outcomes};
\node[lab] at (7.21,-.66) {memory};
\foreach \y in {.66,-.66}{
 \draw[wire] (7.35,\y)--(12.09,\y);
 \draw[arrow] (12.93,\y)--(14.89,\y);
 \node[text=ink] at (12.51,\y) {$\cdots$};
}
\draw[classic] (7.35,0)--(12.09,0);
\draw[classic,-{Latex[length=1.55mm]}] (12.93,0)--(14.89,0);
\node[text=rust!85!black] at (12.51,0) {$\cdots$};
\foreach \x/\i in {7.90/0,9.89/1,11.88/2,14.25/q}
 \node[inst] at (\x,0) {$W_{\i}$};
\foreach \x/\i/\gate/\operation in {8.895/1/gate/A,10.885/2/gateB/B,13.33/q/gate/A}{
 \node[\gate] at (\x,.66) {$\operation$};
 \node[lab,anchor=center] at (\x,1.25) {call $\i$};
 \fill[rust!86!black] (\x,0) circle(1.4pt);
 \draw[classic,-{Latex[length=1.35mm]}] (\x,0)--(\x,.37);
 \draw[wire] (\x-.075,-.78)--(\x+.075,-.54);
}
\node[lab,anchor=center] at (10.98,-1.27) {One possible sequence of calls to the two boxes};
\end{scope}
\end{tikzpicture}
\caption{In (b) each $W_i$ can keep quantum memory and use past
outcomes to choose the next box.}
\label{fig:access}
\end{figure}

\Needspace{14\baselineskip}
\subsection{Model and main results}\label{sec:results}

To ask whether a different ordinary circuit can work for every pair of channels,
we first specify the switch on arbitrary channels on $\C^d$, $d\ge2$.
In the opening example, the coin toss is a private record shared by both
orders. For a general channel this record can be quantum. Write
$A(\rho)=\sum_i A_i\rho A_i^\dagger$ and similarly for $B$. A call to $A$
acts by the isometry $V_A\ket\psi=\sum_i A_i\ket\psi\otimes\ket i_E$, where
$E$ is a fresh private register kept by the box. Sharing the same two
records across both orders defines the quantum switch $\SW[A,B]$ as the
channel with Kraus operators
\begin{equation}\label{eq:switch}
 S_{ij}=\proj0\otimes B_j A_i+\proj1\otimes A_i B_j .
\end{equation}
Each pair $(i,j)$ occurs in both terms, and even for $A=B$ the two calls
keep separate records. This map depends only on the channels $A$ and $B$,
not on the choice of Kraus operators: any other Kraus representation differs
by a unitary on the private register after padding with zeros~\cite{watrous2018},
which cancels when that register is traced out.

An \emph{ordinary circuit} has no switch (Figure~\ref{fig:access}(b)).
It may apply arbitrary known operations, retain unlimited quantum memory,
and choose the next box adaptively from earlier measurement
outcomes~\cite{chiribella2009,wechs2021}; operationally, this model covers
all extensibly causally separable processes (quantum circuits with classical
control of causal order) on the query slots~\cite{weipang2026,wechs2026}.
We count only calls to the unknown memoryless channels on $\C^d$.
Let $Q_\eps(d)$ be the minimum worst-case total number of calls, summed
over both boxes, for a single ordinary circuit that simulates $\SW[A,B]$
to error $\eps$ for every pair $(A,B)$. We measure error in half the
diamond norm, the largest trace distance between outputs over all inputs,
including those entangled with an untouched reference system.

\begin{theorem}[Exact simulation]\label{thm:exact-simulation}
No finite ordinary circuit simulates $\SW[A,B]$ exactly even for
control $\ket+$ and $A=B$ a uniform mixture of two unknown unitaries.
Thus $Q_0(d)=\infty$.
\end{theorem}

Earlier proofs ruled out an exact universal circuit for general
channels~\cite{li2026v1,cheng2026}. Theorem~\ref{thm:exact-simulation}
shows that the obstruction already appears when each call uses just one
random bit. For a qubit, fix an unknown change of basis $U$, and let both
boxes flip a fresh fair coin on each call to choose between $UXU^\dagger$
and $UYU^\dagger$. Because $X^2=Y^2=I$ while $XY=-YX=iZ$, matching draws
return the target intact with control $\ket+$, whereas differing draws
apply the hidden phase flip $UZU^\dagger$ and flip the control to $\ket-$.
Calling the boxes sequentially reproduces the average target state, and a
fair coin reproduces the flag distribution. Section~\ref{sec:exact} shows
why no finite circuit can reproduce their joint state for every $U$---in fact,
no finite circuit can even achieve an arbitrarily small positive chance of
a certified hidden phase flip while recovering the input perfectly on failure.

How close can finitely many calls get? At fixed $0<\eps<1/2$,
Cheng~\cite{cheng2026} proved a quadratic lower bound $\Omega_\eps(d^2)$.
On the algorithmic side, earlier switch simulations using independent
Bell-pair ports needed $O(d^2/\eps)$ calls~\cite{li2026v1,cheng2026},
whereas optimal single-channel storage and retrieval of $B$ alone
reduces this to $O(d^2/\eps^{1/2})$ using just one call to
$A$~\cite{christandl2021,yoshida2026,retrieval}. We show that extra calls
to $A$ break this single-channel barrier, pin down the exact joint scaling
in $d$ and $\eps$, and determine the minimax error for arbitrary separate
budgets on $A$ and $B$.

\begin{theorem}[Approximate simulation]\label{thm:simulation-summary}
Fix any $0<\eps_0<1/2$. For all $d\ge2$ and $0<\eps\le\eps_0$,
\[
       Q_\eps(d)=\Theta\bigl(d^2/\eps^{1/3}\bigr).
\]
Only the lower-bound constant may depend on $\eps_0$.
Three batches of parallel calls in a fixed order suffice for all
$A,B$. The lower bound holds even for $A=B$ and control $\ket+$.
\end{theorem}

\begin{theorem}[Separate query budgets]\label{thm:separate}
For all $d\ge2$ and separate budgets $1\le M_A\le M_B$, the optimal
worst-case half-diamond error over all pairs $(A,B)$ of any ordinary
circuit making at most $M_A$ calls to $A$ and $M_B$ calls to $B$ is
\[
 \Theta\!\left(\min\{1,d^2/M_A\}\min\{1,d^2/M_B\}^2\right)
\]
with absolute constants.
\end{theorem}

Theorem~\ref{thm:separate} explains the cube root. Give $B$ a budget
of $Ld^2$ calls, with $L\ge1$. With just one call to $A$, the best
possible error is $\Theta(L^{-2})$, even if the circuit can choose when
to make that call. Giving $A$ the same budget as $B$ lowers the error to
$\Theta(L^{-3})$. Thus $L$ of order $\eps^{-1/3}$ suffices.
When $A$ and $B$ are promised identical,
a circuit can pool the two budgets.

At the endpoint $\eps=1/2$, just two calls suffice. Measuring the
control in the computational basis and applying the channels in the
indicated order erases the off-diagonal blocks of the switch output.
This is equivalent to flipping the phase of the output control with
probability $1/2$, so the trace distance is at most $1/2$ even with a
reference.

For large $d$, the lower bounds in Theorems~\ref{thm:simulation-summary}
and~\ref{thm:separate} use an untouched reference and mixtures of
unitaries of unrestricted Kraus rank. The number of terms in a uniform
mixture can depend on both $d$ and the required accuracy.
For channels of Kraus rank at most two, Proposition~\ref{prop:qubit}
(Appendix~\ref{sec:bitprecision}) still proves an $\Omega(\eps^{-1/3})$ lower
bound. Its proof uses non-unital channels, which cannot be mixtures of
unitaries. Both the dimension scaling at Kraus rank two and the approximate
query complexity of the two-unitary mixtures in
Theorem~\ref{thm:exact-simulation} remain open.

\Needspace{9\baselineskip}
A simulation with half-diamond error $\eps$ reproduces the outcome
distribution of any joint measurement on the control, target, and
reference to within $\eps$ in total variation distance. Many protocols discard the target and measure only the control
qubit~\cite{chiribella2012,wei2019,zhao2020,azado2025}.
Could an ordinary circuit reproduce a single measured bit cheaply? Building on
a measurement-disturbance test from earlier joint work~\cite{gao2023}, we ask
whether a noisy device preserves a hidden basis across calls. With known
probability $p\in(0,1]$, each call performs an unread projective measurement
(returning the post-measurement state without reporting the outcome) and
otherwise acts as the identity. Reusing one fixed unknown basis gives
dephasing; drawing an independent Haar basis on each call gives
depolarizing noise. Both channels have the same average gate fidelity.

\begin{theorem}[Dephasing versus depolarizing noise]\label{thm:c6}
For $d\ge2$ and $0<p\le1$, distinguishing these two noise models with
success probability at least $2/3$ on every instance takes
$\Theta(1/p)$ device calls if a switch can take a block of calls
in each slot. Ordinary circuits need $\Omega(\sqrt d/p)$ calls.
\end{theorem}

Why switch whole blocks? With control $\ket+$ and target $I/d$, the
outcome $\ket-$ requires a measurement in \emph{both} slots. With one
call per slot, the probability of $\ket-$ is zero for dephasing and
$\Theta(p^2)$ for depolarization. Thus $O(1)$ trials suffice at $p=1$.
For small $p$, putting $\lceil1/p\rceil$ consecutive calls in each slot
makes the gap constant. Even adaptive use of switches with one call per
slot cannot match this $O(1/p)$ guarantee uniformly
(Section~\ref{sec:noise-lower}).

Switching blocks saves a factor of $\Omega(\sqrt d)$ in calls,
exponential in the number of qubits $\log_2 d$. The ordinary lower bound
is tight up to a logarithmic factor. Proposition~\ref{prop:ordinary}
(Appendix~\ref{app:ordinary-test}) gives an ordinary circuit that obtains
this one bit using $O(\sqrt d\log d/p)$ calls and a final joint measurement.

\begin{table}[!htbp]
\centering
\papergrid
\renewcommand{\arraystretch}{1.72}
\newcommand{\taskref}[2]{\textbf{#1}\par\hyperref[#2]{Theorem~\ref*{#2}}}
\begin{tabularx}{\linewidth}{|L{.215\linewidth}|Y|l|}
\hline
\gridhead Task & \ghead{What changes without a switch?} & \ghead{Proof}\\
\hline
\taskref{Exact simulation}{thm:exact-simulation} &
No finite circuit suffices, even when both boxes use\newline
the same fair mixture of two unknown unitaries. &
\seclink{sec:exact}\\
\hline
\taskref{Approximation}{thm:simulation-summary} &
For small errors, the call count scales as $d^2$ times\newline
the cube root of the inverse error. &
\seclink{sec:simulation}, \seclink{sec:lower}\\
\hline
\taskref{Separate budgets}{thm:separate} &
Above $d^2$ calls per box, the error scales inversely with\newline
the smaller budget and the square of the larger one. &
\seclink{sec:budgets}, \applink{app:separate}\\
\hline
\taskref{One-bit noise test}{thm:c6} &
Telling dephasing from depolarization takes $\Omega(\sqrt d)$\newline
times as many calls as switching two blocks. &
\seclink{sec:c6-proof}, \applink{app:ordinary-test}\\
\hline
\end{tabularx}
\caption{The four main results and where to find their proofs.}\label{tab:summary}
\end{table}

\Needspace{10\baselineskip}
\subsection{Proof overview}\label{sec:overview}

\noindent\textbf{Exact impossibility (Section~\ref{sec:exact}).}
Suppose each box tosses a fair coin to choose between $UXU^\dagger$ and $UYU^\dagger$
on a qubit. The switch either returns the input intact with flag $\ket+$
or applies $UZU^\dagger$ with flag $\ket-$. Why can no finite circuit
reproduce this joint state for every $U$? We rotate the hidden
basis in two directions. After adjusting for a phase, the two derivatives
agree on the target component that detects a successful flip. Inside the
circuit, however, they leave orthogonal vectors $u,w$ in the private
record of the differentiated call. We construct a skew-Hermitian
operator $J_q$ on the $q$ private records that maps $w$ to $u$ there and
passes backwards through all later calls. This would make the success
probability purely imaginary, so it must vanish. The argument is
sensitive to error because each column of $J_q$ has norm $\sqrt{2^q-1}$.

\Needspace{7\baselineskip}
\smallskip
\noindent\textbf{Why three batches help (Section~\ref{sec:simulation}).}
How can extra calls to $A$ help us apply $B$ more accurately? Suppose $B$ has
$N=Ld^2$ calls ($L\ge1$). With one call to $A$, we might try placing a call
to $B$ on each side of it. As in the opening example, different draws at
$B$ can leave a record in the spare register. We have no controlled gate
to turn off an unwanted call. Instead, we make \emph{all}
$N$ calls to $B$ before $A$ to prepare one quantum state---a \emph{program} for
$B$---and control when a known \emph{decoder} runs on that program
(Figure~\ref{fig:ports}). On $\ket1$ the decoder runs before $A$; on $\ket0$
we carry the program past $A$ and decode on its output. Each route uses the
same program and workspace once. This implements $\SW[A,\widetilde B]$,
where $\widetilde B$ is the channel retrieved from the program.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/ports.pdf}
\caption{The shaded registers form one program from $N$ calls
to $B$ (three Bell pairs shown). The two decoder boxes share the
same workspace. We discard it and the unused ports only at the end.}
\label{fig:ports}
\end{figure}

In port-based teleportation~\cite{ishizaka2008,ishizaka2009}, we prepare $N$
Bell pairs, send one half of each through $B$ (forming $N$ \emph{ports}), and
let a joint operation on the target and retained halves coherently select and
route a port to the output. Independent Bell pairs give error $O(1/L)$
(the $O(d^2/\eps)$ rate of~\cite{li2026v1}); optimizing the joint entangled
state of the pairs and the decoder~\cite{christandl2021,yoshida2026,retrieval}
reduces the error to $O(1/L^2)$.

Can we make one branch exact? Write the ideal (non-isometric) port-selection
map as $R_B=U_B\sqrt{G_B}$, where $U_B$ is a known isometry (the decoder) and
$G_B=R_B^\dagger R_B$ acts only on the target and retained halves. On $\ket1$,
the input to $B$ is available from the start, so folding $\sqrt{G_B}$ directly
into the state preparation before $B^{\otimes N}$ preserves norms and yields
$B$ \emph{exactly} while still using all $N$ wires in a uniform superposition
(Figure~\ref{fig:schedule}(b), Proposition~\ref{prop:one-A}). On $\ket0$, the
input to $B$ is $A$'s output, which arrives too late to include $\sqrt{G_B}$
before $B^{\otimes N}$.

\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/schedule.pdf}
\caption{Solid gates are unconditional calls. With $N=Ld^2$ optimized
$B$ ports, (a) and (b) give error $O(L^{-2})$. In (c), two batches of
$m=\Theta(N)$ calls to $A$ reduce it to $O(L^{-3})$.}
\label{fig:schedule}
\end{figure}

\Needspace{11\baselineskip}
How can we prepare the correction before the input arrives? First
replace $\sqrt{G_B}$ by an invertible approximation $p(D)=\sqrt{I+D}$.
Clipping and centering $G_B-I$ costs only $O(L^{-3})$ by a third-moment
bound on the correlated $B$ ports. If we knew $A$'s isometry $V_A$, we
could compute $K=V_A^\dagger D V_A$. Since $(U_B p(D)V_A)^\dagger(U_B p(D)V_A)=I+K$, dividing
$U_B p(D)V_A$ on the right by $p(K)$ makes it an isometry. We could
then supply the missing factor $p(K)$ in the preparation.

We have only forward calls to $A$. We therefore use the known Bell-pair
decoder $U_A$ in place of $V_A$ and form $X=U_A^\dagger DU_A$.
In Figure~\ref{fig:schedule}(c) the early batch of $m$ calls to $A$ supplies
a program for including $p(X_1)$ in the preparation of the $B$ ports on
$\ket0$. The late batch of $m$ calls encodes the target on both routes.
On $\ket1$ we decode $A$ exactly after $B$. On $\ket0$ we apply the
combined isometry $U_B p(D)U_A p(X_2)^{-1}$.

Why should $p(X_1)$ and $p(X_2)^{-1}$ nearly cancel? The two $A$
programs are independent. We compare them only in the overlap of the
unused registers. On $\ket1$ the first program stays untouched and the
last batch encodes the input to $A$. Projecting onto these unused
registers puts a map $S=JT^\dagger$ between the two factors. It takes the
inner product with the first program ($T^\dagger$) and encodes the target
in the second ($J$). The mismatch is a commutator with $S$.

Bell symmetry makes $S$ a scalar when compressed to the encoded
subspace. Terms that stay inside cancel, and those that leave without
returning have zero overlap. The error from changing programs thus
requires two crossings (Figure~\ref{fig:overlap}). Each costs
$O(\sqrt{d^2/m})$ in amplitude. Together they supply an extra factor
$d^2/m$ on top of the $O((d^2/N)^2)$ loss from the $B$ ports. For
$m=N=Ld^2$ this gives $O(L^{-3})$ (Theorem~\ref{thm:ub-three-batch}).
\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/overlap.pdf}
\caption{The band marks the inputs encoded by the last $A$ batch.
Each crossing, including one at either end, costs $O(d^2/m)$ in
squared amplitude. Here $m=Ld^2$.}
\label{fig:overlap}
\end{figure}

\Needspace{14\baselineskip}
\noindent\textbf{Matching lower bounds (Section~\ref{sec:lower}).}
When $d^2\le M_A\le M_B$, why can no adaptive circuit beat $(d^2/M_A)(d^2/M_B)^2$? Every pair of calls,
one to $A$ and one to $B$, faces an unavoidable timing conflict: if $A$ acts
before $B$, $A$'s output can feed into $B$, but $B$ cannot supply an input that
$A$ has already received. In any schedule, each $(A,B)$ pair is ordered
backwards in one of the two switch branches (shaded entries below):
\par\smallskip
\noindent\includegraphics[width=\linewidth]{figures/timing.pdf}\par\smallskip

How does this timing conflict force a lower bound? In Figure~\ref{fig:lower-overview}(a) we give each box a path bit ($0\to1$ outward, $1\to0$ return) and a quantum one-time pad that stores its input in one private register while outputting half of a fresh Bell pair from another, swapping those two roles on return. On half a Bell pair with an untouched reference $R$, swapping $R$ and the final data $F$ aligns all three Bell pairs across the two ideal switch orders, whereas any backwards circuit pair must match a stored input to a later fresh half, succeeding by chance with probability only $O(1/d^2)$.

The circuit need only reproduce the \emph{observable} output. To relate it to the private records, in Figure~\ref{fig:lower-overview}(b) we attach an auxiliary Bell pair $h,h'$ controlling a hidden Haar return rotation $U_h$ and differentiate the purified output along every Pauli direction $H\neq I$. Haar invariance moves the derivative off the $O(\sqrt\eps)$ error component, centering kills the circuit's mean response, and the product rule hits a \emph{third} call slot on top of the $(A,B)$ pair---giving a norm bound of order $(q/d^2)^{3/2}$ and forcing $1\lesssim(q/d^2)^{3/2}\sqrt\eps$, i.e., $q=\Omega(d^2/\eps^{1/3})$.

Repeated inputs force a split at $m\asymp d^3$ calls per box
(Figure~\ref{fig:lower-overview}(c)). Measuring the Bell input and
repeating one state $m$ times gives about $m/d^3$ accidental joint
matches. As this count reaches one, Haar classical shadows become
accurate enough to discount repeated directions. Below $d^3$ we extract common pairs directly from interference using hidden Haar blocks and telescoping inverse weights (Appendices~\ref{sec:both}, \ref{app:locations}, and~\ref{app:weights}); above $d^3$ we rarely \emph{mark} an input at $A$, track it to $B$ via cancelling inner rotations $G^\dagger,G$, and average all Pauli derivatives together using $2m$ pre-allocated supply Bell pairs with $m$ kept in reserve (Appendices~\ref{sec:follow} and~\ref{app:sampling}). Appendices~\ref{sec:completion}, \ref{app:fixed}, and~\ref{app:separate}
handle identical boxes, fixed error, and separate budgets.
\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/lower_overview.pdf}
\caption{Why the cube root appears in the lower bound (Section~\ref{sec:lower}).
(a) On the return trip the private registers $u,v$ exchange roles.
(b) The pair test sums over two calls. Differentiating the hidden rotation
$U_h$ adds a third sum, giving the exponent $3/2$ in the norm bound.
The separate-budget inequality shown here assumes $d^2\le M_A\le M_B$.
(c) At $m\asymp d^3$ calls per box, accidental matches become common
just as classical shadows become accurate enough to detect repeated inputs.}
\label{fig:lower-overview}
\end{figure}

\Needspace{9\baselineskip}
\smallskip
\noindent\textbf{Paired path recording for a hidden measurement (Section~\ref{sec:c6-proof}).}
Condition on the positions of the $k$ calls that actually measure.
For a fixed Haar basis and for fresh draws on each call, the mean
outputs after $k$ adaptive queries differ by $O(k/\sqrt d)$ in trace distance
(Lemma~\ref{lem:noise-comparison}). Averaging over $k\sim\Bin(q,p)$ gives
$O(pq/\sqrt d)$, as required for Theorem~\ref{thm:c6}. The birthday problem suggests
$\Omega(\sqrt d)$, yet an adaptive circuit can force an immediate repeat by
feeding its last output $\ket{u_i}$ straight back into the device---giving up its
copy in hand. We adapt Ma and Huang's path recording~\cite{mahuang2025} to
record each whole measurement projector $P_i=\proj{u_i}$ in a single hidden
register pair $(X_i,Y_i)$ so forced repeats reuse their record cleanly.
For \emph{chance} repeats, the triangle inequality gives only
$O(k^{3/2}/\sqrt d)$. Projecting onto functions linear in $P_i$ and
telescoping the Hellinger overlap losses of the nonlinear residuals
recovers $O(k/\sqrt d)$ (Appendix~\ref{app:haar}).

\smallskip
\noindent\textbf{Organization of the paper.}
Sections~\ref{sec:exact}--\ref{sec:lower} and Appendices~\ref{app:ports}--\ref{app:separate}
prove the simulation results in Table~\ref{tab:summary}. The one-bit
channel noise test in Section~\ref{sec:c6-proof} and
Appendices~\ref{app:haar}--\ref{app:collisions} can be read independently.
Section~\ref{sec:discussion} lists open problems.

\Needspace{10\baselineskip}
\subsection{Related work and conventions}\label{sec:model}

Photonic experiments have put gates and noisy channels in a
superposition of orders~\cite{procopio2015,goswami2018,guo2020,rozema2024}.
The switch can save exponentially in one-way communication~\cite{guerin2016}.
Savings in calls depend on the promise. For some families of
$k$ unitaries, a $k$-switch uses $k$ calls where a fixed order
needs at least $2k-1$~\cite{renner2022}. A fixed order solves the
Fourier promise with factoradic labeling in $O(k\log k)$
calls~\cite{araujo2014,renner2021}. For a standard Boolean oracle,
quantum control of query order alone saves no calls~\cite{abbott2024}.

For exact simulation on $\log_2 d$ qubits, Bavaresco et
al.~\cite{bavaresco2025} ruled out two calls to each box, as well as
one call to one box and fewer than $d$ to the other.
Goldin~\cite{goldin2026} used a different one-bit task to prove
an $\Omega(d^{1/3})$ simulation lower bound for identical channels.
Cheng~\cite{cheng2026} independently proved exact impossibility for general
channels, an $O(d^2/\eps)$ simulation, and a fixed-error $\Omega_\eps(d^2)$
lower bound. For our noise test, the first version of this paper gave the block
protocol and an ordinary lower bound of $\Omega(d^{1/16}/p)$ on qubit
registers~\cite{li2026v1}; here we raise this to $\Omega(\sqrt d/p)$ via
adapted path recording~\cite{mahuang2025} and provide the nearly matching
$O(\sqrt d\log d/p)$ ordinary construction (Appendix~\ref{app:ordinary-test}).
The \hyperref[sec:prior]{end note} details the relation to earlier and
independent work.

\smallskip
\noindent\textbf{Reduction to fixed pure-state schedules.}
For total-call lower bounds it is convenient to eliminate adaptivity: pad any
$q$-call adaptive ordinary circuit to $q$ alternating rounds of $A$ then $B$,
sending a spare register to the unused box in each round. This costs at most
$2q$ calls in total (for separate budgets $M_A\le M_B$, Appendix~\ref{app:separate}
uses a greedy block schedule preserving both budgets up to constants). We can
then keep all measurement outcomes coherently and work with a pure state.

\smallskip
\noindent\textbf{Notation.}
Write $\Phi_{XY}$ for the projector onto
$\ket{\Phi_d}=d^{-1/2}\sum_i\ket{ii}$, $\TD(\rho,\sigma)=\|\rho-\sigma\|_1/2$,
$\|\cdot\|$ for operator or vector norm, and $\Tr,\av$ for trace and
normalized trace ($\av M=\Tr(M)/d$, or $\Tr(M)/n$ on an $n$-dimensional register).
We use $\lesssim,\gtrsim,\asymp$ to suppress constant factors. For background
on quantum channels see~\cite{watrous2018}.

\section{Exact simulation and a hidden phase flip}\label{sec:exact}

Why is it hard to reproduce the flag in Section~\ref{sec:results}?
For a qubit, two calls in sequence already give the right target
state on average. The difficulty is to tell which transformation
occurred while preserving its action on the input. For the two
gates $UXU^\dagger$ and $UYU^\dagger$, equal draws give the
identity in both orders. Unequal draws give the products $iUZU^\dagger$
and $-iUZU^\dagger$. Their relative sign changes $\ket+$ to $\ket-$.
Thus the switch identifies precisely the trials in which the
hidden phase flip occurred.

An ordinary circuit sees $U$ only through the mixture. In the
hidden basis, averaging over $X$ and $Y$ cancels the off-diagonal
entries and exchanges the two diagonal entries. Equivalently, the
device measures in that basis and returns the other basis
state~\cite{chiribella2021}. Two calls in sequence therefore
dephase the qubit, as does a fair mixture of the identity and
the hidden phase flip.

For the proof we need a channel on $d$ levels, since a simulator
could use the other $d-2$ levels during its calls. With $P$ the
projector onto those levels, take the isometry in the standard basis
to be
\begin{equation}\label{eq:bitflip}
 D=K_0\otimes\ket0+K_1\otimes\ket1,\qquad
 K_0=\ket1\bra0,\quad K_1=\ket0\bra1+P .
\end{equation}
The box keeps the last qubit. Writing this record in the $X$ basis gives
a fair mixture of $K_0+K_1$ and $K_0-K_1$. Both are unitary and restrict to $X$ and
$-iY$ on the qubit. The phase has no effect on qubit inputs.
Extend $U$ by the identity on the other levels and conjugate both
unitaries by $U$. The resulting channel $D_U$ satisfies the promise
of Theorem~\ref{thm:exact-simulation}.

On the qubit the only nonzero products are $K_1K_0=\proj0$ and
$K_0K_1=\proj1$. Reversing the order exchanges them. Their sum
is $I$ and their difference is $Z$. Thus by~\eqref{eq:switch},
with $D_U$ in both slots and control $\ket+$, the switch acts as
\begin{equation}\label{eq:reflection}
 \rho\longmapsto
 \tfrac12\proj+\otimes\rho+\tfrac12\proj-\otimes Z_U\rho Z_U ,
 \qquad Z_U=UZU^\dagger .
\end{equation}
Thus an exact simulator would let us attempt a hidden phase flip
without risking the input. The outcome $\ket-$ would certify success,
and on $\ket+$ we would recover the input and could try again.
Ordinary teleportation can simulate a qubit switch with probability
$1/4$~\cite{chiribella2013}, but a failed attempt can destroy
the input. We show that perfect recovery on failure rules out
even an arbitrarily small positive chance of a certified flip.

\begin{proof}[Proof of Theorem~\ref{thm:exact-simulation}]
Allow the two weights $1/2,1/2$ in~\eqref{eq:reflection} to be
$1-p_U,p_U$. Suppose a finite circuit with access to $D_U$
implements this operation for every $U$, with $p_U>0$ for some $U$.
A fixed change of basis can be absorbed into the known gates,
so it suffices to rule out $p_I>0$. Pad to $q$ calls and purify, keeping the
environment qubits in order. On qubit inputs the resulting
isometry has the form
\[
              V_U\ket\psi=\ket\psi\,a_U+Z_U\ket\psi\,b_U .
\]
The vectors $a_U,b_U$ carry the orthogonal flags $\ket+,\ket-$
and $\|b_U\|^2=p_U$. Indeed, on half a Bell pair each flagged
outcome leaves the target and reference in a pure state.
Projecting onto that state and its flag defines $a_U$ and $b_U$
smoothly in $U$ even when the outcome has probability zero,
which lets us differentiate $V_U\ket1$ below.

\Needspace{11\baselineskip}
We compare two infinitesimal rotations of the basis. On input
$\ket1$, only success can produce a component along $\ket0$.
The rotations have the same effect on that component up to a
phase, yet leave different signs in the environment (private) qubits. On the qubit subspace (extended by the identity on $P$), take
\[
 U=\frac{I+z\ket0\bra1-\bar z\ket1\bra0}{\sqrt{1+|z|^2}},
 \quad z=x+iy,\qquad
 h=\partial_x V_U\ket1,\quad k=-i\partial_y V_U\ket1
\]
at $z=0$. Write $a=a_I$, $b=b_I$ and $v_0=V_I\ket0=\ket0(a+b)$.
Since $\bra0 Z_U\ket1=-2z/(1+|z|^2)$, we have
\begin{equation}\label{eq:equal-response}
                   \bra0 h=\bra0 k=-2b .
\end{equation}

Inside the circuit, direct expansion gives
$UK_0U^\dagger=K_0+zZ+O(|z|^2)$ and $UK_1U^\dagger=K_1+\bar zZ+O(|z|^2)$,
where $Z=\proj0-\proj1$ vanishes on $P$; hence
$UDU^\dagger=D+Z\otimes(z\ket0+\bar z\ket1)+O(|z|^2)$.
Differentiating thus replaces one call $D$ at a time by $Z\otimes u$ for $h$ and $Z\otimes w$ for $k$,
where $u=\ket0+\ket1=\sqrt2\ket+$ and $w=\ket0-\ket1=\sqrt2\ket-$. For any operator $J$ on the private qubits, the
orthogonal flags and~\eqref{eq:equal-response} give
\[
  \langle v_0|J|k\rangle=-2\langle b|J|b\rangle,\qquad
  \langle v_0|h\rangle=-2p_I .
\]
The first number is purely imaginary whenever $J$ is
skew-Hermitian. We will construct such a $J$ that makes it
equal to the second.

For the last call, $F=\ket1\bra0-\ket0\bra1$ works since $Fw=u$.
For an earlier derivative, cancel the later circuit gates
against their adjoints. They leave the private qubits alone.
We need a second term to carry the comparison through each
unchanged call. This term must vanish at the differentiated
call, where $F$ already does the job. Set
\[
 J_0=0,\qquad J_t=I\otimes F+J_{t-1}\otimes uu^\dagger .
\]
Each $J_t$ is skew-Hermitian. At the differentiated call the second
term vanishes since $u^\dagger w=0$, and $Fw=u$. At an unchanged call,
$D^\dagger J_t D=J_{t-1}$, since $K_0^\dagger K_1=0$ and the diagonals
of $F$ and $uu^\dagger$ are zero and one, respectively. Equivalently,
$\bra r J_t\ket s=\operatorname{sgn}(r-s)$ for binary strings with
the earliest bit first.
Cancelling back to the differentiated call in each summand gives
$\langle v_0|J_q|k\rangle=\langle v_0|h\rangle$. Hence $-2p_I$ is
purely imaginary, contradicting $p_I>0$.
\end{proof}

Note that the proof rules out not only exact simulation of the switch, but any heralded hidden phase flip~\eqref{eq:reflection} with exact recovery on $\ket+$ and $p_U>0$ for even a single $U$. At the same time, each column of $J_q$ has norm $\sqrt{2^q-1}$, so this exact comparison breaks down rapidly once nonzero simulation error is permitted. We turn next to how accurately finitely many ordinary calls can approximate the switch.

\Needspace{13\baselineskip}
\section{Simulating the switch in three batches}\label{sec:simulation}

The circuit in Figure~\ref{fig:schedule}(c) makes $2m+N$ calls.
It uses the first $m$ calls to $A$ to prepare for a late input to
$B$ and the last $m$ to apply $A$ to the target. The two powers
of $d^2/N$ in the error bound come from the middle batch. The
outer batches supply the remaining factor $d^2/m$.

\begin{theorem}\label{thm:ub-three-batch}
For $N\ge m\ge d^2$, an ordinary circuit with the fixed schedule
\[
 A^{\otimes m}\ \longrightarrow\ B^{\otimes N}\
 \longrightarrow\ A^{\otimes m}
\]
simulates $\SW[A,B]$ for every pair of channels $A,B$ on $\C^d$ with error $O(a_A a_B^2)$ in half the diamond norm,
where $a_A=d^2/m$ and $a_B=d^2/N$. Taking $m=N$ gives query
complexity $O(d^2/\eps^{1/3})$.
\end{theorem}

As throughout this paper, we count only channel queries; the circuit uses quantum memory and known unitaries whose gate complexity we do not bound. In the $A,B,A$ circuit of the introduction the target went
through different calls to $A$ on the two routes. Here we use
the last batch on both routes, avoiding the problem of two
different draws in the coin-toss example. This creates a timing
constraint. On $\ket1$ the input to $B$ is ready in
the middle batch. On $\ket0$ it is the output of $A$, which
arrives only after the last batch. We first show how to make the $\ket1$ branch exact and obtain error $O(a_B^2)$ with a single call to $A$ (Proposition~\ref{prop:one-A}). We then use the
first batch of $A$ calls to precondition how we store $B$ and gain the
extra factor $a_A$.

\subsection{What is lost when the input arrives late?}\label{sec:late-input}

Why does using one program on both routes preserve interference?
In Figure~\ref{fig:ports} we use $N$ calls to $B$ to prepare a
program. A known decoder applied to the target and program
retrieves a channel $\widetilde B$. The two decoder boxes use
the same wires, including the workspace for the index. Only one
acts on each route. Thus both routes implement the same dilation
of $\widetilde B$, with the environment of $A$ separate. This
gives precisely $\SW[A,\widetilde B]$. For any fixed $A$, the map $B\mapsto\SW[A,B]$ is a completely positive, trace-preserving superchannel using $B$ once (implementable as a one-query circuit applying controlled-$V_A$ before $B$ on $\ket0$ and after $B$ on $\ket1$ into the same environment), so the half-diamond simulation error is at
most the retrieval error $\frac12\|\widetilde B-B\|_\diamond$.

Before computing that error, we isolate an elementary fact used twice below: when a purified simulation agrees with the ideal output on one subspace of the discarded registers and the remainder lies in an orthogonal subspace, discarding those registers avoids any square-root loss in trace distance.

\begin{lemma}[Orthogonal remainder]\label{lem:orth-rem}
Let $\ket{\psi_{\mathrm{id}}}$ and $\ket{\psi_{\mathrm{sim}}}$ be unit vectors on $\mathcal H_{\mathrm{out}}\otimes\mathcal H_{\mathrm{disc}}$, and let $\Pi_{\mathrm{disc}}$ project onto a subspace of $\mathcal H_{\mathrm{disc}}$ containing the support of $\ket{\psi_{\mathrm{id}}}$. If $\|(I\otimes\Pi_{\mathrm{disc}})\ket{\psi_{\mathrm{sim}}}-\ket{\psi_{\mathrm{id}}}\|\le\delta$, then
\[
 \TD\big(\Tr_{\mathrm{disc}}\proj{\psi_{\mathrm{sim}}},\,
         \Tr_{\mathrm{disc}}\proj{\psi_{\mathrm{id}}}\big)\le 2\delta .
\]
\end{lemma}

\begin{proof}
Write $\ket{\psi_{\mathrm{sim}}}=\ket u+\ket r$ with $\ket u=(I\otimes\Pi_{\mathrm{disc}})\ket{\psi_{\mathrm{sim}}}$ and $\ket r=(I\otimes(I-\Pi_{\mathrm{disc}}))\ket{\psi_{\mathrm{sim}}}$. Because $\ket u$ and $\ket r$ have orthogonal supports on $\mathcal H_{\mathrm{disc}}$, tracing out $\mathcal H_{\mathrm{disc}}$ kills their cross terms:
$\Tr_{\mathrm{disc}}\proj{\psi_{\mathrm{sim}}}=\Tr_{\mathrm{disc}}\proj u+\Tr_{\mathrm{disc}}\proj r$.
Since $\|\ket u-\ket{\psi_{\mathrm{id}}}\|\le\delta$ and both have norm at most one, $\|\proj u-\proj{\psi_{\mathrm{id}}}\|_1\le 2\delta$. Moreover, for $\delta\le 1$ we have $\|\ket u\|\ge 1-\delta$, so $\|\ket r\|^2=1-\|\ket u\|^2\le 2\delta$ (and the claim is trivial if $\delta>1$). By contractivity of the trace norm and the triangle inequality, the trace norm of the difference is at most $2\delta+2\delta=4\delta$, giving trace distance at most $2\delta$.
\end{proof}

The decoder selects a port using only the input and retained
halves. Selection therefore commutes with the calls to $B$.
Putting selection first in the analysis shows that we apply
$B$ after the teleportation channel. The resulting error is
$O(a_B)$ for independent Bell pairs and $O(a_B^2)$ with
optimized ports~\cite{christandl2021,yoshida2026,retrieval}.
The latter bound concerns storage and retrieval. Our one-call
lower bound in Theorem~\ref{thm:separate} also covers circuits
that interleave the calls.

To see where the error comes from, it helps to write down a
decoder that gives the right answer but can increase the norm.
Write $C$ for either box and send one half of each of $k$ Bell
pairs through $C$. Projecting
the target and the retained half $I_s$ onto $\ket{\Phi_d}$ gives
the desired output at port $s$ with amplitude $1/d$. Rescaling
and taking a uniform superposition over ports gives the formal map
\[
 R_C=\frac d{\sqrt k}\bigoplus_{s=1}^k
          \bra{\Phi_d}_{\mathrm{target},I_s},
\]
where summand $s$ moves port $s$ to the output and saves the
index. This map is exact on the prepared program. The decoder we implement
must preserve norms on its entire input space.

\Needspace{6\baselineskip}
When the input is ready we can put the part that changes the norm
into the preparation. Take the polar decomposition $R_C=U_C\sqrt{G_C}$ with
$G_C=R_C^\dagger R_C$, and extend $U_C$ to an isometry on the full space by sending $\ker(G_C)$ into an orthogonal failure sector (flagged so that the projection $\Lambda_C^\dagger$ below annihilates it). Let $T_C$ append the $k$ ports and retained halves,
including the environments in the analysis. If $V_C$ is the isometry
of one call, Bell contraction gives
\begin{equation}\label{eq:upper-port}
 U_C\sqrt{G_C}\,T_C=\Lambda_C V_C,\qquad
 T_C^\dagger G_C T_C=I .
\end{equation}
Here $\Lambda_C$ appends a fixed state of the index and unused
ports. In the proof we list the selected environment first,
using the saved index. Only the accessible outputs actually
move in the circuit (Appendix~\ref{app:ports}).
The decoder $U_C$ is known, and $G_C$ acts only on the target and
retained halves. These facts also hold for the correlated ports in
Appendix~\ref{app:ports}. Thus we can include $\sqrt{G_C}$ in the preparation, before
the calls. The second identity in~\eqref{eq:upper-port} ensures
that the combined preparation preserves norms.

This explains the change from Figure~\ref{fig:schedule}(a) to (b).
To see what goes into the calls, take $C=\id$ in the first
identity and undo the routing of the selected port. In the term
with index $s$, the input occupies wire $s$ and the remaining
wires hold the unused program. The index is in a uniform
superposition. Selection acts only on the target and retained
halves, so we can insert the calls to $C$ on the outgoing wires
just before routing. We obtain one exact use of $C$. The
circuit needs the input during preparation, but never has
to learn it or the index.

When the input arrives late we can still apply $U_C$, but we missed
the chance to include $\sqrt{G_C}$ in the preparation. To compare with the exact route we
project the index and unused ports onto the state appended by
$\Lambda_C$, keeping the selected output and its environment.
The part that can interfere with the exact route is therefore
\[
        \Lambda_C^\dagger U_C T_C=V_C\,\E_C\sqrt{G_C},
        \qquad \E_C Y=T_C^\dagger Y T_C .
\]
Indeed, the flag used to extend $U_C$ on the kernel of $G_C$
is removed by the projection. On the support, the selected
output and its environment lie in the range of $V_C$, so
multiplying by $V_C^\dagger$ and using~\eqref{eq:upper-port}
suffices to check the identity. Appendix~\ref{app:ports}
proves the more general form~\eqref{eq:port-projection}.

The loss in this projection is quadratic in the deviation of the
square root from the identity. Indeed, $\E_C G_C=I$ gives
\[
 I-\E_C\sqrt{G_C}=\tfrac12\E_C(\sqrt{G_C}-I)^2 .
\]
For independent Bell pairs, $G_C=(d^2/k)\sum_s\Phi_{\mathrm{target},I_s}$,
so $G_C-I=(d^2/k)\sum_s(\Phi_{\mathrm{target},I_s}-I/d^2)$.
Because the $k$ retained halves $I_s$ are independent and maximally mixed, each centered projector has mean zero and squared expectation $(1/d^2)(1-1/d^2)I$. Cross terms between distinct $s\ne t$ vanish, leaving
$\E_C(G_C-I)^2=(d^2-1)I/k$. Since $(\sqrt{G_C}-I)^2\preceq(G_C-I)^2$, this bounds the loss by $O(d^2/k)$.

In the middle batch we change both the program and the formal
decoder. Correlating the ports reduces the variance from $O(a_B)$
to $O(a_B^2)$. We purify the state $\sigma_N=\E_\tau\tau^{\otimes N}$
on the retained halves, where the density on $d\times d$ density matrices $\tau$ is proportional
to $\det(\tau)^{4d}$ with respect to Hilbert--Schmidt volume.
The other halves go through $B$.
For this program $R_B$ in~\eqref{eq:ub-retrieval} first removes the factor $\sqrt{\sigma_N}$
used in the preparation. After selecting a port it restores
$\sqrt{\sigma_{N-1}}$ on the unused halves. Multiplying $G_B-I$
on both sides by $\sqrt{\sigma_N}$ cancels the two inverse factors.
The remaining sum inserts a matrix into each position of
$\tau^{\otimes N}$ in turn. This is a derivative, so integration
by parts moves it to the density of $\tau$ and leaves a factor
$1/N$ from the port average. The particular choice of density
controls the dependence on $d$. Lemma~\ref{lem:ub-ports} in Appendix~\ref{sec:ub-ports} bounds
the second and third absolute moments by $O(a_B^2)$ and
$O(a_B^3)$, respectively.

\begin{proposition}[One-$A$ exact-branch simulation]\label{prop:one-A}
For $N\ge d^2$, the circuit of Figure~\ref{fig:schedule}(b) makes $N$ parallel calls to $B$ followed by one call to $A$, implements the $\ket1$ ($B$ then $A$) branch exactly, and simulates $\SW[A,B]$ for every pair $A,B$ with half-diamond error $O(a_B^2)$.
\end{proposition}

\begin{proof}
In Figure~\ref{fig:schedule}(b) the sole call to $A$ acts on
the target on both routes. On $\ket1$ it follows an exact
use of $B$ prepared by $\sqrt{G_B}\,T_B$. On $\ket0$ the decoder $U_B$ receives the output of
$A$ along with the unmodified program $T_B$. Projecting the unused
registers onto the state appended by $\Lambda_B$ on $\ket1$ inserts $\E_B\sqrt{G_B}$
between $V_A$ and $V_B$. By Lemma~\ref{lem:ub-ports},
$\|I-\E_B\sqrt{G_B}\|\le\frac12\|\E_B(G_B-I)^2\|=O(a_B^2)$.
Applying Lemma~\ref{lem:orth-rem} on any pure input entangled with a reference yields half-diamond error $O(a_B^2)$.
\end{proof}

Thus the error remains $O(a_B^2)$, matching optimal single-channel storage and retrieval, but we now need to improve only the $\ket0$ route.

\Needspace{12\baselineskip}
\subsection{Splitting the correction across the calls to \texorpdfstring{$B$}{B}}

On $\ket0$ we missed the factor $\sqrt{G_B}$ because we
needed the output of $A$ to include it in the preparation.
Why not restore it after $A$? The identity
$T_B^\dagger G_B T_B=I$ ensures norm preservation on inputs
with the program attached. A decoder must preserve norms on
\emph{all} inputs, and $\sqrt{G_B}$ can stretch vectors outside
this space. To see what the preparation must supply, imagine
for now that we know $V=V_A$.

We will divide the decoder by a positive factor and supply
that factor in the preparation. For the inverse to be bounded,
first replace $\sqrt{G_B}$ by an invertible approximation $p(D)$,
where
$p(x)=\sqrt{1+x}$. Clip $G_B-I$ to $[-1/8,1/8]$ and subtract the
mean under $\E_B$ to obtain $D$. By Lemma~\ref{lem:ub-ports} in Appendix~\ref{sec:ub-ports}, this mean is scalar, $D$ commutes with $G_B$, $\E_B D=0$,
$\|D\|\le1/4$,
and $\|\E_B[(\sqrt{G_B}-p(D))^2]\|=O(a_B^3)$. In particular, this loss fits within
our error bound since $a_B\le a_A$.

The squared norm after decoding is determined by an operator
on the input to $A$,
\[
      (U_B p(D)V)^\dagger (U_B p(D)V)=I+K,\qquad K=V^\dagger D V .
\]
Dividing on the right by $p(K)$ makes the decoder an isometry. We can supply exactly the missing factor in the preparation.
Writing $f=1/p$, we get
\[
 U_B p(D)V T_B
  =\underbrace{U_B p(D)V f(K)}_{\text{decode}}\,
   \underbrace{p(K)T_B}_{\text{prepare and call }B}.
\]
Since $\E_B K=0$, the preparation is isometric as well.
We cannot in general form $K$ from the box, which gives us only
forward calls to $A$.

Storing $A$ in ports separates the information we lack from the
operation we need. The program depends on the unknown channel,
whereas the decoder $U=U_A$ is known. In place of $K$ we can
therefore form $X=U^\dagger D U$. The permutation of private
environments cancels in this expression because $D$ acts on
neither the port index nor the environments
(Appendix~\ref{app:ports}).
The factor $p(X)$ requires an $A$ program before the calls to
$B$. On the other route, exact decoding of $A$ requires an
encoding of the output of $B$, available only after those calls.
This is why the circuit uses two batches of $A$ ports.

\Needspace{12\baselineskip}
Use independent Bell pairs in each $A$ batch and write $X_1,X_2$ for
the two copies of $X$. Write $T=T_A$ for the first batch, which leaves the target free.
The last batch encodes its input by $J=\sqrt{G_A}\,T$ on
both routes. The two rows below give the branches of
Figure~\ref{fig:schedule}(c). Each entry is one isometry,
including any preparation or decoding at that stage. The
position of $U_B$ shows when we retrieve $B$.
\par\smallskip
\noindent\includegraphics[width=\linewidth]{figures/batches.pdf}\par\smallskip

To check that the circuit uses ordinary calls, write
$T_B=V_B^{\otimes N}\widehat T_B$, where $\widehat T_B$ appends
the known state before the calls. Since $X_1$ leaves the outgoing
halves alone,
\[
        p(X_1)T_B=V_B^{\otimes N}\,p(X_1)\widehat T_B .
\]
The product $p(X_1)\widehat T_B$ is a known isometry because
$\E_B X_1=U^\dagger(\E_B D)U=0$. The same reasoning implements $J$
and the preparation $\sqrt{G_B}\,T_B$ on the lower route.
In particular the $B$ calls need no control. The preparation
depends on the route, but the same $N$ wires enter $B$ in either case.
The last decoder in the upper row is an isometry since
\[
  f(X_2)U^\dagger p(D)^2 U f(X_2)=f(X_2)(I+X_2)f(X_2)=I .
\]
The circuit controls only these known isometries. It never
applies $U^\dagger$ as a separate gate or acts on a private
environment.

The lower route is exact since $U_2 J_2=\Lambda_{A,2} V$ and the input
to $B$ is ready (the first $A$ program $T_1$ stays untouched). On the upper route $p(X_1)$ and $f(X_2)$ act on
different programs, so they need not cancel as operators. The interference
depends on how much of the upper route leaves the same state in the
unused registers as the lower route. Project onto that state, keeping both selected
environments. Because $T_1$ appends the first $A$ program while leaving the target wire free, projecting out that untouched first program by $T_1^\dagger$ commutes past the later stages acting only on the target, $B$ program, and second $A$ program (namely $U_B p(D) U_2 f(X_2) J_2$), landing directly between $J_2$ and $p(X_1)$. The factors involving the two $A$ programs therefore
occur in the order
\[
         f(X_2)\,J_2 T_1^\dagger\,p(X_1).
\]
The two program spaces are copies of the same space. Identifying
them inside this projected inner product, we write this product as $f(X)S p(X)$ with $S=JT^\dagger$.
This is the change of programs in Figure~\ref{fig:overlap}.
It occurs only in the overlap calculation. No gate transfers
a state from one $A$ program to the other.
Write
$W=\Lambda_A^\dagger U$ and $I+Z=\sqrt{G_B}\,p(D)$. The projected
route is $V_B M$, where
\begin{equation}\label{eq:upper-M}
 M=\E_B\!\left[(I+Z)\,W f(X)S p(X)T\right].
\end{equation}
Both corrections use the same $B$ ports, so we average over them
last. Appendix~\ref{app:two-programs} derives~\eqref{eq:upper-M}.

We can now see exactly what prevents the corrections from
cancelling. If $S$ commuted with $p(X)$, we would have
$W f(X)p(X)S T=WJ=V$. Thus the entire effect of changing $A$
programs is a commutator. Writing $Y=p(X)-I$, we have
\[
 \Delta:=W f(X)S p(X)T-V=W f(X)[S,Y]T .
\]

\Needspace{10\baselineskip}
\subsection{Why the errors multiply}\label{sec:product}

By~\eqref{eq:upper-M} the error splits into three terms,
\[
             M-V=(\E_B Z)V+\E_B\Delta+\E_B(Z\Delta).
\]
The first is the cost of clipping and centering the correction
for $B$. Only the other two depend on the change of $A$ programs.
Consider $\E_B\Delta$ first. The same identity that made the
retrieval loss a squared distance will give two factors of $a_B$.
The two crossings in Figure~\ref{fig:overlap} will supply $a_A$.

Let $\Pi$ project onto the prepared $B$ program, including its
environments. It commutes with the $A$ maps $W,S,T$. Since
$X=U^\dagger D U$ and $\E_B D=0$, we have $\Pi X\Pi=0$. Compress
$2Y+Y^2=X$ to the prepared state to obtain
\[
 \Pi Y\Pi=-\tfrac12\Pi Y^2\Pi .
\]
The right side is a product $(Y\Pi)^\dagger(Y\Pi)$ times $-1/2$.
Each factor has norm $O(a_B)$ (as we formalize in Lemma~\ref{lem:crossing-final} below),
even though $\|Y\|$ can be constant.
To keep the operators inside the commutator $O(1)$-bounded---so that the $O(\sqrt{a_A})$ crossing bound below survives after pulling out $a_B$---put $H=Y\Pi/a_B$ and abbreviate $f=f(X)$.
Then $\Pi H=-a_B H^\dagger H/2$, and using $f-I=-Yf$ with $Y^\dagger=Y$ gives $\Pi(f-I)=-\Pi Yf=-(Y\Pi)^\dagger f=-a_B H^\dagger f$.
Substituting into $\Pi f[S,H]=[S,\Pi H]+\Pi(f-I)[S,H]$ gives
\begin{equation}\label{eq:finite}
 \begin{aligned}
   \Delta\Pi &= a_B W f[S,H]T,\\
   \Pi\Delta\Pi&=-a_B^2 W\big(H^\dagger f[S,H]+[S,H^\dagger H]/2\big)T .
 \end{aligned}
\end{equation}

\Needspace{11\baselineskip}
It remains to find the extra factor $a_A$ in the commutators
in~\eqref{eq:finite}. Let $P=JJ^\dagger$ project onto the
encoded inputs and put $Q=I-P$. The crucial property of the
change of programs $S=JT^\dagger$ is that it acts as a scalar
after projection onto this space. Indeed, in $J^\dagger T$ the
returned systems cancel, leaving an average
over the maximally mixed retained halves. Rotating the target
and applying the conjugate rotation to all the retained halves
fixes every Bell test. The average therefore commutes with
every target unitary. Since the average is positive, we get $J^\dagger T=\gamma I$
for a real $\gamma$ and hence $PSP=\gamma P$. For any operator
$K$ on the joint space we then have $[PSP,PKP]=0$.
Inserting $I=P+Q$ between the factors and using $QS=0$ leaves
\[
                 P[S,K]P=PSQKP .
\]
Reading from right to left, only the part that $K$ sends out of
the encoded space and $S$ brings back survives
(Figure~\ref{fig:overlap}).

\Needspace{6\baselineskip}
For the operators we use, each crossing costs
$O(\sqrt{a_A})$. Lemma~\ref{lem:upper-crossing} (Appendix~\ref{app:two-programs})
gives $\|QT\|,\|WQ\|\le\sqrt{a_A}$ and $\|SQ\|=\|QT\|$. The same
lemma bounds the off-diagonal blocks of $U^\dagger F U$ by
$\sqrt{a_A}\|F\|$ for any $F$ on the decoded target and $B$ program.
Apply this to $D$ and to $D\Pi/a_B$, which both have bounded norm.
Thus the gain survives even after dividing by $a_B$ in
$H=(2I+Y)^{-1}U^\dagger(D\Pi/a_B)U$.

Lemma~\ref{lem:crossing-final} in Appendix~\ref{app:crossing-final} carries these bounds through
the square root and inverse: $f,H$ and any fixed product of
them and their adjoints are bounded, with off-diagonal blocks of
norm $O(\sqrt{a_A})$. For two such operators $L,K$, use
$S=\gamma P+SQ$ to get
\[
 \|[S,K]\|=O(\sqrt{a_A}),\qquad
 \|P[S,K]P\|=\|PSQKP\|=O(a_A).
\]
In $WL[S,K]T$, all other blocks get the second factor $\sqrt{a_A}$
from $WLQ$ or $QT$. Thus~\eqref{eq:finite} gives
\[
 \|\Delta T_B\|=\|\Delta\Pi\|=O(a_A a_B),\qquad
 \|\E_B\Delta\|=\|\Pi\Delta\Pi\|=O(a_A a_B^2).
\]
The truncation estimate~\eqref{eq:upper-centered} in Lemma~\ref{lem:ub-ports} gives
$\|\E_B Z\|=O(a_B^3)$ and $\|ZT_B\|=O(a_B)$. Since $D$ commutes with $G_B$, $Z$ is
Hermitian and $\E_B(Z\Delta)=(ZT_B)^\dagger\Delta T_B$.
Using $a_B\le a_A$, we get
\[
 \|M-V\|\le\|\E_B Z\|+\|\E_B\Delta\|+
 \|ZT_B\|\,\|\Delta T_B\|=O(a_A a_B^2).
\]
For any pure input entangled with a reference, the projected vector differs
from the ideal switch vector by at most $\delta=\|M-V\|$.
Applying Lemma~\ref{lem:orth-rem} to the discarded unused registers gives half-diamond error at most $2\delta=O(a_A a_B^2)$, proving Theorem~\ref{thm:ub-three-batch}.\qed

\subsection{Upper bound for separate query budgets}\label{sec:budgets}

Combining Theorem~\ref{thm:ub-three-batch} with Proposition~\ref{prop:one-A} immediately gives the upper-bound half of Theorem~\ref{thm:separate} (and, setting $M_A=M_B$, Theorem~\ref{thm:simulation-summary}). Given budgets $1\le M_A\le M_B$, put the box with the larger budget in the middle. If $M_B<d^2$, the error bound $1$ is trivial. Otherwise set $N=M_B$: when $M_A\ge 2d^2$, Theorem~\ref{thm:ub-three-batch} with $m=\lfloor M_A/2\rfloor$ gives error $O((d^2/M_A)(d^2/M_B)^2)$; when $M_A<2d^2$, Proposition~\ref{prop:one-A} uses one call to $A$ and gives error $O((d^2/M_B)^2)=O(\min\{1,d^2/M_A\}(d^2/M_B)^2)$.

Notice why the three-batch circuit works without relying on any single pair of calls: its port superpositions spread weight evenly across all $mN$ call pairs. Can an adaptive circuit with unlimited quantum memory do any better---either for separate budgets or when $A=B$ and the control is fixed to $\ket+$? We next prove matching lower bounds.

\Needspace{10\baselineskip}
\section{Matching lower bounds: why interference requires \texorpdfstring{$\Omega(d^2/\eps^{1/3})$}{Omega(d\string^2/eps\string^(1/3))} calls}\label{sec:lower}

Section~\ref{sec:exact} compared all $q$ private records at once via $J_q$, whose columns have norm $\sqrt{2^q-1}$, so even a small error spoils that proof. Meanwhile, Section~\ref{sec:simulation} achieved error $O((d^2/M_A)(d^2/M_B)^2)$ by spreading amplitude evenly across all port pairs. We now prove matching lower bounds for arbitrary adaptive circuits with unlimited quantum memory, establishing the converse halves of Theorems~\ref{thm:simulation-summary} and~\ref{thm:separate}. (Readers who wish to see the cube-root exponent on a qubit first can consult the self-contained rank-two argument in Appendix~\ref{sec:bitprecision}.)

We return to the timing conflict in Section~\ref{sec:overview}. If $A$ is called at $s$
and $B$ at $t>s$, using the same calls in reverse would require
the output of $B$ before the circuit calls $A$.
Our basic test compares the private records of two calls,
using earlier records to discount repeated inputs.
No particular pair of calls has to pass the test; the simulator
need only reproduce the output, but its interference forces a
large \emph{sum} over pairs. We first allow distinct
channels and arbitrary control inputs, then reduce to identical
channels and control $\ket+$.

\subsection{Three Bell pairs and the role of entanglement}\label{sec:paths}

To test whether the output of one box reached the input of the
other, we look for a correlation between their private registers.
We give the target a path bit in addition to an $n$-dimensional data
register, with $n=2^k$. Throughout this section and Appendices~\ref{app:force}--\ref{app:separate}, we write $N=n^2$ for the squared data dimension (distinct from the middle-batch call budget $N$ of Section~\ref{sec:simulation}). In the switch the bit starts at zero
and each box flips it. Thus in either order the first call goes
out on path 0 and the second returns on path 1. We write
$\first$ for $A$ then $B$, and $\second$ for the reverse.

Each box stores its input and returns half of a new Bell pair.
To let the two orders interfere we use the same private registers
$u,v$ on both paths, exchanging their roles on the return trip.
Writing $O$ for the returned data, we have
\begin{equation}\label{eq:private}
 \begin{array}{ccl}
  \text{outward }(0\to1)&\ket x\ \longmapsto&\ket x_u\ket{\Phi_n}_{vO},\\
  \text{return }(1\to0)&\ket x\ \longmapsto&\ket x_v\ket{\Phi_n}_{uO}.
 \end{array}
\end{equation}
In either direction the returned data alone are maximally
mixed. To see what happens to a superposition of paths, we can
also implement the channel by a quantum one-time pad~\cite{pad}.
Draw a fresh uniform key $(a,z)$ at each call. Both paths of
that call use this key. Apply $D=X^a Z^z$ on
path 0 and $D^{\mathsf T}=(-1)^{a\cdot z}D$ on path 1. A Fourier
transform of the key register $z$ gives the two Kraus blocks
$\ket v\bra u/\sqrt n$ and $\ket u\bra v/\sqrt n$, where $u$ is the
frequency and $v=u\oplus a$.

What can we observe when each output alone looks random?
Averaging the off-diagonal block between the two paths gives the scaled transpose map $\rho\mapsto\rho^{\mathsf T}/n$ (Appendix~\ref{app:variation}). On an unentangled pure input this has trace norm only $1/n$, but on half of a Bell pair with an untouched reference $R$ it produces $\Swap/n^2$ of trace norm $1$---this is why entanglement with $R$ is load-bearing for our $d^2$ lower bound.
With the data and $R$ in a Bell pair and the
control in $\ket+$, each order leaves three Bell pairs
(Figure~\ref{fig:records}). The first box stores the partner of
$R$. The second box stores the first output and keeps the partner
of the final data $F$. Although
the boxes keep all four middle registers, swapping $R$ and $F$
on one route aligns the two rows exactly. Before the swap the
overlap is the trace of the swap against $I/n^2$, namely $1/n$.
The controlled swap thus raises the expectation of $X$ on the
control from $1/n$ to one.
\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/records.pdf}
\caption{Each bond joins a Bell pair in the ideal switch. Exchanging
$R$ and $F$ in one row aligns all three pairs. In a circuit with $s<t$,
the lower middle bond would have to link a stored input to a fresh
half. Their Bell test succeeds with probability $1/n^2$.}
\label{fig:records}
\end{figure}

Suppose the circuit calls $A$ at $s$ and $B$ at $t>s$. Feeding
the output at $s$ into $t$ creates the upper middle pair. In the lower
row, $A$ must act on the return path and $B$ on the outward path.
Thus $v_s$ has already stored the input at $s$ before we call $B$. The fresh half $v_t$ created
at $t$ is independent of that input, so the Bell test
$P_t=\Phi_{v_s v_t}$ succeeds with probability $1/N$, where $N=n^2$.

\Needspace{7\baselineskip}
At $N$ candidate positions the expected number of matches by
chance is already one. Just as in Section~\ref{sec:late-input}, subtracting this background lets us
add squared norms even when the circuit uses quantum memory.
For example, if the circuit sends path 0 on each of $m$ designated
calls after $s$, its final purified state $\psi$ satisfies
\[
 \Big\|\sum_t(P_t-I/N)\psi\Big\|^2
    =\sum_t\|(P_t-I/N)\psi\|^2
    =\frac mN\Big(1-\frac1N\Big).
\]
In each cross term, cancel operations after the later call. Its fresh
half is maximally mixed and independent of earlier registers. Averaging
the centered test against that half gives zero. This is how a sum over
$m$ positions can cost only $\sqrt{m/N}$ in norm.

\subsection{From the output to the calls}\label{sec:causal}

So far the boxes in~\eqref{eq:private} are known. A simulator
could build the switch for this example from scratch. We hide
rotations in the boxes and study how their effect on the output
can arise from the calls. Consider the three Bell tests in the
lower row of Figure~\ref{fig:records},
\[
                 \Phi_{F u_s}\,\Phi_{v_s v_t}\,\Phi_{R u_t}.
\]
The factor $\Phi_{F u_s}$ acts on the final data. It prevents
us from cancelling the gates after $t$ as we did for the middle
pair. How can we evaluate its contribution at the calls themselves?
Every correlation we need appears in the expansion of the
Bell projector in Hermitian $k$-qubit Paulis,
\begin{equation}\label{eq:paulis}
        \Phi_{F u}-I/N=N^{-1}\sum_{H\ne I}H_F H_u^{\mathsf T}.
\end{equation}
Each $H_F$ is, up to a factor of $i$, the derivative at zero
of $e^{izH}$ acting on the final data. We build this rotation
into the box on the return trip. Differentiating the purified
output of the switch inserts $iH_F$. In a circuit the product rule
expresses the derivative as a sum over all calls to that box. We can now cancel backwards
to the last of \emph{three} positions, the two in the Bell tests
and the one we differentiated.

There is a catch. Rotating the maximally mixed state $I/n$ alone
has no visible effect. To compare two
rotations coherently, give the target a qubit
$h$ in a Bell pair with $h'$. On the return trip let $A$ apply $U_h$
to the data, with $U_0,U_1$ independent Haar unitaries fixed across
all calls. In order $\second$ keep only $h,h'$ and the final data.
The $(00,11)$ block in $hh'$ is now $U_0U_1^\dagger/(2n)$. Thus the relative rotation remains visible
even though the data alone are maximally mixed.

In Section~\ref{sec:regimes} below, our channel constructions will also allow optional diversions to an auxiliary third path $\flag$ (for failed returns or rare marks) and classical bit flips on $h$. After we undo the output rotation on path 0, a flip reverses the $Z$ correlation of $h,h'$ while preserving $X_h X_{h'}=1$. The three paths $\{0,1,\flag\}$, the bit $h$, and the $n$-dimensional data together give target dimension $6n$.

We can now quantify how closely the circuit must reproduce
the response to a small rotation. Let $v$ be the full purified output
when we request order $\second$, before any postselection.
In the analysis we undo the ideal rotation. Put
$w=C_{\second}^\dagger v$, where $C_{\second}$ acts by
$U_h$ on path 0 (projector $\Pi$) and is independent of $U$ elsewhere.
Ideally only bit flips on $h$ remain, so $X_hX_{h'}=1$ and
$\Sigma=Z_hZ_{h'}$ gives their parity. Split $w=w_++w_-$ according to
$X_hX_{h'}$. The ideal probability of observing $-1$ is zero, so
$\|w_-\|\le\sqrt\eps$.

We want the signal on the final data to equal a sum of responses
at the calls, up to an error proportional to $\sqrt\eps$.
Vary $U_h$ to $U_h e^{iz(-1)^h H}$ in every call, writing $\partial_H$
for the derivative at zero. Pair each $H_F$ with a Hermitian operator
$B_H$ on $R$ and the environments, independent of $U$. Put
\[
       M=\Pi\sum_{H\ne I} H_F B_H,\qquad
       \D=\sum_{H\ne I} B_H\partial_H .
\]
Differentiating $v=C_{\second}w$ gives
$C_{\second}^\dagger\D v=\D w+i Z_h M w$. Thus the difference between
the response inside the circuit and the test at the output is
\[
 \langle v|Z_{h'}\D v\rangle-i\langle w|\Sigma M|w\rangle
       =\langle w|Z_{h'}\D w\rangle .
\]
Only cross terms survive on the right, since $Z_{h'}$ exchanges the
two eigenspaces. Although $w_-$ is small, its derivative need not be.
This is why we average over the hidden rotations. Right invariance
of Haar measure makes the average derivative of an inner product
zero. Thus we can move the derivative to $w_+$,
$\E\langle w_+|Z_{h'}\D w_-\rangle=-\E\langle\D w_+|Z_{h'}w_-\rangle$.
With $\|\cdot\|_2$ denoting root mean square over the hidden parameters,
Cauchy--Schwarz gives
\begin{equation}\label{eq:response}
 \big|\E\langle v|Z_{h'}\D v\rangle-i\E\langle w|\Sigma M|w\rangle\big|
 \le 2\sqrt\eps\,\|\D w\|_2
 \le 2\sqrt\eps\,(\|\D v\|_2+\|Mw\|_2).
\end{equation}

This inequality compares two ways to measure the response.
The first term on the left sums over calls inside the circuit.
The second tests the correlation with the final data. We can
make the first vanish for every circuit by choosing coefficients
that have mean zero at the relevant call. Suppose $B_H=\sum_t B_{Ht}$ over
calls to $B$. Require $B_{Ht}$ to use only $R$ and environments through
$t$ and to be \emph{centered}, meaning $T_t^\dagger B_{Ht}T_t=0$ for
the call isometry $T_t$. On inputs restricted to path 0 at $t$,
the natural choice
\[
 B_{Ht}=\frac1N\sum_{s<t} H_{u_s}^{\mathsf T}
       (\Phi_{v_s v_t}-I/N)\Phi_{R u_t}
\]
is centered because $v_t$ is fresh. An arbitrary circuit could
send a superposition of paths, and $v_t$ stores an input on
the return path. In Appendix~\ref{sec:both} the box sometimes
records the path privately. We use the test only on a recorded
outward call and set it to zero on the other sectors. This
centers the test on the whole input space. For larger budgets we will
use the zero mean of a fresh sign instead.

With these choices the first term in~\eqref{eq:response} vanishes.
Expand the derivative over calls $i$ to $A$ and cancel
backwards to the later of $i$ and $t$. If $t$ comes last, centering gives zero.
If $i$ comes last, $T_i^\dagger\partial_H T_i=0$ since $H$ is traceless
and acts on a fresh Bell half. The two positions cannot coincide. Thus
\begin{equation}\label{eq:backward}
 \big|\E\langle w|\Sigma M|w\rangle\big|
 \le 2\sqrt\eps\,(\|\D v\|_2+\|Mw\|_2).
\end{equation}

\subsection{Assembling the lower bounds across regimes and budgets}\label{sec:regimes}

Inequality~\eqref{eq:backward} is useful only if its left side
is large. A circuit asked only for $\second$ could call $B$ first and
avoid every pair with an earlier return at $A$. Reproducing
interference forces a large mean on such pairs in at least one
of the two orders. Pad $q$ total calls to $m=\max(q,N)$ per box
and put $b=m/N$.

\Needspace{11\baselineskip}
\begin{lemma}\label{lem:backward}
Suppose $n$ is sufficiently large and the circuit has error $\eps$
for every pair of mixtures of unitaries on $6n$ levels, with $b^3\eps$
sufficiently small. After possibly exchanging the boxes and increasing
$m$ by a constant factor, one can choose a distribution of
channels, a final rotation and centered tests as in
Section~\ref{sec:causal} for which
\[
   \E\langle w|\Sigma M|w\rangle\gtrsim1,\qquad
   \|\D v\|_2+\|Mw\|_2\lesssim b^{3/2}.
\]
\end{lemma}

Combining this with~\eqref{eq:backward} gives
\begin{equation}\label{eq:goallb}
             1\lesssim b^{3/2}\sqrt\eps,
       \qquad\text{hence}\qquad q=\Omega(n^2/\eps^{1/3})
       \quad\text{for small $\eps$.}
\end{equation}
If $b^3\eps$ is already bounded below, the conclusion follows
directly. For small enough $\eps$, either argument forces $b>1$,
so padding to $N$ has no effect. The challenge in recovering the
dimension factor is that the circuit may repeat an input.

Why do repetitions force a split at $m\asymp n^3$? A circuit could measure the input
half of the Bell pair and send the resulting $\ket x$ on $m$
outward calls to $B$. Since $R$ is in $\ket{\bar x}$,
each input passes the reference test with probability $1/n$.
The middle test against a fixed earlier $v_s$ still costs $1/n^2$,
giving $m/n^3$ expected joint matches. At $n^3$ calls,
chance alone can produce a constant signal---precisely the threshold where we have enough calls to estimate which input directions the circuit repeats. The following table lists the three parts of the lower bound.

\begin{center}
\papergrid
\setlength{\tabcolsep}{6pt}
\begin{tabularx}{\linewidth}{|l|Y|l|l|}
\hline
\gridhead Regime & \ghead{Method} & \ghead{Result} & \ghead{Appendices}\\
\hline
$N\le m\le\alpha n^3$ & Hidden blocks and inverse weights & Lemma~\ref{lem:backward} & \ref{sec:both}, \ref{app:locations}, \ref{app:weights}\\
\hline
$m\ge n^3$ & Rare marks, shadows and reserve pairs & Lemma~\ref{lem:backward} & \ref{sec:follow}, \ref{app:sampling}\\
\hline
$q\le cN$, $\eps\le\tfrac12-\mu$ & Pair extraction without padding & Prop.~\ref{prop:fixed-error} & \ref{sec:completion}, \ref{app:fixed}\\
\hline
\end{tabularx}
\end{center}

\smallskip
\noindent\textbf{Moderate budgets ($N\le m\le\alpha n^3$).}
Below the $n^3$ threshold, say $b\le\alpha n$ for a small constant
$\alpha$, we can find both calls at once. Put a hidden random matrix
($X,Y,Z$ in Appendix~\ref{sec:both}) on each of the three connections in Figure~\ref{fig:records},
and let each return succeed with probability $p$ (diverting failed returns to $\flag$).
To test interference, multiply the control-qubit off-diagonal block between $\first$ and $\second$ by
entries of the two outer matrices and average. Each outer matrix belongs
to one box and appears only in the overlap between an
outward path and a successful return
(Appendix~\ref{sec:both}). Without such a pair of paths at that
box, the corresponding entry averages to zero.

To control how often this happens, let each box copy the path
into a private register with probability $1-\eta$. The two paths
then leave orthogonal records. Only the remaining probability
$\eta$ contributes to their overlap. Expand the off-diagonal block over
pairs of circuit histories. Each time one history goes out and
the other returns successfully, we get a factor $\eta$ and an
entry of the middle matrix or its conjugate. Multiplying the
matrix by a common phase leaves its law unchanged, so the two
directions must occur equally often. The shortest terms use one
call per box and carry $\eta^2$. Longer terms carry at least
four factors of $\eta$. Choosing $\eta$ to be a small constant
times $1/b$ keeps their sum small (Appendix~\ref{app:locations}).
Taking return probability $p\asymp 1/b$ ensures that a fresh output half contributes only $mp/N=O(1)$ expected matches against a fixed earlier register, while the ideal interference $p\eta^2\asymp b^{-3}$ remains visible at the stated accuracy.

The leading term gives two lists of vectors, one per requested order:
up to a constant, it is $\eta^2$ times the mean real part of
their inner product, of order $p$. In the list
for each order, the entry for calls $(s,t)$ is what remains
after projecting the six registers in the corresponding row of Figure~\ref{fig:records}
onto their three Bell pairs, with weights from the hidden matrices
(Appendix~\ref{app:extract}). Each list has mean squared
norm $O(p)$. For each $(s,t)$ the return comes first in exactly
one list. Splitting the inner product by time order and applying
Cauchy--Schwarz forces mean squared norm $\Omega(p)$ on such
pairs in one list.

To turn this weight into a large left side in~\eqref{eq:backward}
we must suppress accidental matches. Consider the sum of the $m$
reference tests: repeating a measured input gave mean $m/n$,
whereas for an independent Bell pair the expectation is $m/n^2=b$.
We discount directions whose earlier test sum exceeds $b$ using telescoping inverse weights. Appendix~\ref{app:weights}
shows that even with correlations, weighting and centering retain mean
$\Omega(p)$ with both norms $O(\sqrt b)$. Dividing by $p\asymp 1/b$ yields Lemma~\ref{lem:backward}.

\smallskip
\noindent\textbf{Large budgets ($m\ge n^3$).}
For $b\ge n$ (padding to $n^3$ if $\alpha n<b<n$), we follow a single input instead of extracting pairs from interference.
Independently on half of the ordinary calls, the proof measures the private registers using Haar classical shadows~\cite{huang2020} (each shadow has scalar variance $O(1)$ and range $n$, so over a $1/4$-net of all directions in $\C^n$ the sum over $m$ calls fluctuates in operator norm by $O(\sqrt{mn})$). Comparing this fluctuation against the uniform directional count $m/n$ gives
\[
        \left(\frac{\sqrt{mn}}{m/n}\right)^2=\frac{n^3}{m}\le1 ,
\]
the exact reciprocal of the expected accidental matches above. Just when pair extraction loses its signal, empirical shadow estimates become sharp enough to discount repeated inputs.

To locate an input to $A$ in order $\first$, we occasionally \emph{mark} an outward call at $A$ with probability $p_\flag=\delta/b^2$, diverting it to path $\flag$ and using a hidden Pauli measurement of the input to bias a flip of $h$. Varying the bias probes how $A$'s input correlates with $R$. Although a simulator can react to a mark, cancelling later operations leaves only the state entering the call; since the decision to mark is independent of that state, marks determine the same input correlation $T$ on ordinary calls. Choosing $p_\flag=\delta/b^2$ keeps the expected mark count $mp_\flag=\delta N/b$ at most $\delta\min(b,N)$ for $b\ge n$ (so Bernstein's derivative truncation has degree $O(b)$), while remaining large enough that dividing the $O(\sqrt{p_\flag b\eps})$ mark-variation error by the signal $p_\flag$ yields $O(\sqrt{b\eps/p_\flag})=O(b^{3/2}\sqrt\eps)$, matching the order-comparison bound below.

Next, insert a hidden rotation $G^\dagger$ after $A$ on path 0 and its inverse $G$ before $B$ on path 1; they cancel in the switch in order $\first$ and never appear in $\second$. Varying $G$ and the final rotation at $B$ in order $\first$ transports the input correlation $T$ at $A$ into a pair test $M_{\first}$ summed over $s<t$ ($A$ before $B$). Swapping $R$ and $F$ then transfers this $\Omega(1)$ signal via interference to the matching test $M_{\second}$ in order $\second$---where $s<t$ now puts $A$'s \emph{return} before $B$'s outward call! To center both tests we let each box flip $h$ with a fresh fair coin on ordinary paths, so the product of the two signs equals $\Sigma$ in the switch while the later sign centers the circuit response.
The two signed sums and the Pauli-averaged derivative each contribute a factor $O(\sqrt b)$, whose \emph{product} gives the $O(b^{3/2})$ norm bound in Lemma~\ref{lem:backward}. Bounding one Pauli derivative at a time would cost $O(\sqrt m)=O(n\sqrt b)$; Appendices~\ref{app:supply}--\ref{app:reserve} save the factor $n$ by averaging all Pauli directions together using a pre-allocated supply of $2m$ Bell pairs and keeping $m$ untouched pairs in reserve to bound the resulting conditioning bias.

\smallskip
\noindent\textbf{Fixed error, separate budgets, and identical boxes.}
Three steps complete the lower bounds of Theorems~\ref{thm:simulation-summary} and~\ref{thm:separate}.
First, padding to $N$ slots hid the distinction between $q\ll N$ and $q=N$. Dropping the padding yields the fixed-error bound proved in Appendix~\ref{app:fixed}:

\begin{proposition}[Fixed-error lower bound]\label{prop:fixed-error}
Fix any margin $\mu>0$. For sufficiently large $n\ge n_0(\mu)$, any adaptive ordinary circuit simulating $\SW[A,B]$ to half-diamond error $\eps\le 1/2-\mu$ on every pair of mixtures of unitaries on $6n$ levels makes $q=\Omega_\mu(n^2)$ calls.
\end{proposition}

Indeed, taking $p=1$ and choosing hidden blocks from unitaries of size $n+r$ with $\eta<1$ close to $1$ and $r/n$ small makes the ideal interference score exceed $1-2\mu$ by a positive constant, forcing constant weight on return-first pairs; yet the fresh later half and weighted reference tests cap that weight at $O(q/N)$ for $q\le cN$.

Second, for separate budgets $1\le M_A\le M_B$ over arbitrary pairs $(A,B)$, Appendix~\ref{app:separate} embeds any adaptive circuit into a fixed schedule of $2M_A$ blocks of $(A,B^{\lceil M_B/M_A\rceil})$, sets $\beta=\max(1,2M_A/N)$ and $b=\max(1,4M_B/N)$, and counts positions from the two boxes separately (randomly deactivating $B$ below $\beta b=N$, and pairing shadow weights on $B$ with Appendix~\ref{app:weights}'s inverse filter on $A$ above $\beta b=N$), proving the matching converse of Theorem~\ref{thm:separate}.

Third, to upgrade the equal-budget lower bound to \emph{identical} boxes and fixed control $\ket+$ in Theorem~\ref{thm:simulation-summary}, Lemma~\ref{lem:selector} (Appendix~\ref{sec:completion}) embeds $(A,B)$ into a single mixed-unitary channel $E$ on $12n$ levels using a selector qubit that it dephases, uses to choose $A$ on $0$ or $B$ on $1$, and flips after each call: switching $E$ with itself on control $\ket+$, XORing the selector into the physical control, and discarding the physical control recovers $\SW[A,B]$ exactly. Choosing a power of two $n$ with $12n\le d<24n$ covers all $d\ge 24n_0(\mu)$, while $2\le d<24n_0(\mu)$ follows from the zero-call bound and Proposition~\ref{prop:qubit} (Appendix~\ref{sec:bitprecision}).

This completes the query complexity of full switch simulation: simulating $\SW[A,B]$ on all inputs (including those entangled with a reference) costs $\Theta(d^2/\eps^{1/3})$ ordinary calls. Could an ordinary circuit still bypass this barrier when we discard the target and ask only for a single measured bit on the control? We turn to this question next.

\Needspace{20\baselineskip}
% XeTeX does not use microtype's font expansion.
\ifdefined\XeTeXversion
  \setlength{\abovedisplayskip}{7pt plus 2pt minus 4pt}
  \setlength{\belowdisplayskip}{7pt plus 2pt minus 4pt}
\fi
\section{Testing for dephasing at fixed fidelity}\label{sec:c6-proof}

Two devices can have the same average gate fidelity even if one
preserves a whole basis and the other mixes every pure input.
The structure of the noise matters for error correction. For
instance, a surface code tailored to biased noise can tolerate
higher local error rates~\cite{tuckett2018}. We study a question
about the whole register. Can we tell whether a device preserves
a basis without learning the basis itself?

\subsection{From measurement disturbance to a noise test}\label{sec:switch-test}

In earlier joint work~\cite[Appendix~D]{gao2023} we asked how
much one measurement disturbs another. If we could read the
outcomes, we could check whether measuring in basis $V$ between
two measurements in basis $U$ changes the result. With input
$I/d$ the first outcome $i$ is uniform. Given $i$, the probability
of the path $i\to j\to i$ is
$|\langle u_i|v_j\rangle|^4$. Thus the probability that the two
$U$ outcomes disagree is the squared \emph{mutual eigenspace
disturbance}
\begin{equation}\label{eq:med}
 \operatorname{MED}^2(U,V)=
       1-\frac1d\sum_{i,j}|\langle u_i|v_j\rangle|^4 .
\end{equation}
An \emph{unread} measurement returns the post-measurement state
but withholds the outcome. We can no longer count disagreements.
Yet with one call to each device the switch gives $\ket-$ on
the control with exactly half the disagreement probability.

To see this, take any channels $A,B$ with Kraus operators $A_i,B_j$
as in~\eqref{eq:switch}. Prepare the control in $\ket+$ and the
target in $I/d$. Projecting the control onto $\ket-$ gives the
target operator $\bra- S_{ij}\ket+=(B_j A_i-A_i B_j)/2$.
The probability of this outcome is therefore~\cite{chiribella2012,gao2023}
\begin{equation}\label{eq:visibility}
 \Pr[-\mid A,B]=\frac1{4d}\sum_{i,j}\|[A_i,B_j]\|_{\hs}^2 .
\end{equation}
For the unread measurement in basis $U$ write
$\Delta_U(\rho)=\sum_i P_i\rho P_i$ with $P_i=\proj{u_i}$.
Since $\|[P,Q]\|_{\hs}^2=2\Tr(PQ)-2\Tr(PQPQ)$ for projectors
$P,Q$, summing over the two bases gives
\[
       \Pr[-\mid\Delta_U,\Delta_V]=\tfrac12\operatorname{MED}^2(U,V).
\]
The probability of this one-bit outcome determines the disturbance
even when both devices keep their measurement outcomes private.

Now we can test a single device by placing it in both slots. Two measurements in a fixed
basis have zero disturbance. If the device draws a fresh Haar
basis on each call, the bases in~\eqref{eq:med} are independent.
Averaging one call using the Haar second moment
$\E_\psi(\proj\psi)^{\otimes2}=(I+\Swap)/[d(d+1)]$~\cite{watrous2018}
gives the depolarizing channel
\begin{equation}\label{eq:validation-pair}
 \Lambda=\E_{U\ {\rm Haar}}\Delta_U=\frac{\id+d\Omega}{d+1},
 \qquad \Omega(\rho)=I\Tr(\rho)/d .
\end{equation}
This is the unitary twirl familiar from randomized
benchmarking~\cite{harper2020}. Now suppose each call measures
with probability $p$ and otherwise does nothing. The two channels in
Theorem~\ref{thm:c6} are
\begin{equation}\label{eq:promise}
 \mathcal E_{p,U}=(1-p)\id+p\Delta_U,\qquad
 \mathcal M_p=(1-p)\id+p\Lambda .
\end{equation}
The first channel preserves every $\ket{u_i}$. The second replaces
the input by $I/d$ with probability $pd/(d+1)$. On a uniformly random pure state $\psi$, a measurement in any
fixed basis has mean fidelity
$\E_\psi\sum_i|\langle u_i|\psi\rangle|^4=2/(d+1)$.
Both noise models therefore have average gate fidelity $1-p(d-1)/(d+1)$
relative to the identity.

The same moment calculation gives mean squared disturbance
$(d-1)/(d+1)$ for independent Haar bases. Only two measurements can give
$\ket-$, since the identity commutes with every Kraus operator. Thus
\[
 \Pr[-\mid\mathcal E_{p,U},\mathcal E_{p,U}]=0,\qquad
 \Pr[-\mid\mathcal M_p,\mathcal M_p]=\frac{p^2}{2}\frac{d-1}{d+1}.
\]
\Needspace{6\baselineskip}
Why switch whole blocks? If $p$ is small, even an ideal switch
with one call per slot usually sees an identity in at least one
slot. Repeating this test under depolarization takes
$\Theta(1/p^2)$ calls on average to see $\ket-$. The protocol in
the first version~\cite{li2026v1} puts $m=\lceil1/p\rceil$
consecutive calls in each slot. Both blocks then contain a
measurement with constant probability. In a fixed basis the
projectors still commute, so $\ket-$ never occurs. As we show below, even
adaptive use of the gate $\SW[\mathcal N,\mathcal N]$, with the
device $\mathcal N$ alone in each slot, cannot match this
guarantee uniformly.

A depolarizing block replaces the input by $I/d$ with probability
$t=1-(1-pd/(d+1))^m\ge1-e^{-2/3}$. To compute the signal when
both blocks replace the input, set $p=1$ above. By~\eqref{eq:validation-pair}
a single call then replaces the input with probability $d/(d+1)$.
Only the term with two replacements contributes, so
\[
  2\Pr[-\mid\Omega,\Omega]
       =\Big(\frac{d+1}{d}\Big)^2\frac{d-1}{d+1}=1-d^{-2}.
\]
Substituting the block probability $t$ therefore gives
\[
  \Pr[-\mid\mathcal M_p^m,\mathcal M_p^m]
    =\tfrac12(1-d^{-2})t^2\ge\tfrac38(1-e^{-2/3})^2=:c .
\]
Report depolarization if $\ket-$ occurs in any trial and dephasing
otherwise. Twelve independent trials suffice for success at least
$2/3$ since $(1-c)^{12}<1/3$. This uses $24m$ calls.

Conversely, pad to $q$ calls and expand over the independent
choices of whether to measure. With probability $(1-p)^q$
all calls act as the identity in either model. Even with switches
the two outputs have trace distance at most $1-(1-p)^q\le pq$.
This proves the $\Theta(1/p)$ bound.

For example, on ten qubits with $p=0.01$ both models have
average gate fidelity near $99\%$.
Under depolarization the probability of $\ket-$ rises from about
$0.00005$ with one call per slot to about $0.201$ with $100$.
Five trials of the latter test use $1{,}000$ device calls and
give success probability above $2/3$. This count assumes coherent
control of the order of two whole blocks and excludes the cost
of implementing that control.

\subsection{What can an ordinary circuit learn from repeated calls?}\label{sec:noise-lower}

Because the test must work for every fixed basis, we may draw
that basis once from Haar measure. The two models now agree
on a single call, even for an entangled input. The difference
lies in \emph{when} we average. For a fixed basis we must average
the output after all the calls. For fresh bases we can average
each call separately.

\begin{lemma}[A hidden measurement]\label{lem:noise-comparison}
Let $\rho(A)$ be the final state of an ordinary adaptive circuit
using $q$ calls to $A$ on $\C^d$. For Haar-random $U$,
\[
             \TD\bigl(\E_U\rho(\Delta_U),\rho(\E_U\Delta_U)\bigr)
                     =O(q/\sqrt d).
\]
\end{lemma}

For noise of strength $p$, pad to $q$ calls. In the analysis,
condition on the positions at which a measurement takes place. The remaining calls
are identities. Applying the lemma to the $L\sim\Bin(q,p)$ measurements
and averaging gives trace distance $O(\E L/\sqrt d)=O(pq/\sqrt d)$
by convexity. Success at least $2/3$ on every instance requires
distance at least $1/3$. This proves Theorem~\ref{thm:c6} once we
establish the lemma.

Proposition~\ref{prop:ordinary} in Appendix~\ref{app:ordinary-test} gives a
nearly matching ordinary circuit. It uses $O(\sqrt d\log d/p)$ calls to
look for a collision in a list of $\Theta(\sqrt d)$ maximally mixed
registers. It reuses the list and measures the collected address
registers jointly at the end.

Even sampling the control bit on one input can require many
calls. At $p=1$ the switch acts on $\proj+\otimes I/d$. If an
ordinary circuit samples the control outcome within total
variation distance $\xi$ on every instance, its probabilities
of reporting $\ket-$ in the two models differ by at least
\[
                       \frac{d-1}{2(d+1)}-2\xi .
\]
Here we average over $U$ in the fixed case. For fixed
$\xi<1/4$ the gap stays positive as $d$ grows, so
Lemma~\ref{lem:noise-comparison} forces $\Omega_\xi(\sqrt d)$
calls.

Suppose an ordinary circuit can also call the gate
$\SW[\mathcal N,\mathcal N]$ adaptively. Replace each such
gate by $\id_C\otimes\mathcal N^2$. The two agree
whenever either call acts as the identity, so each replacement
costs at most $p^2$ in half diamond norm. The remaining circuit
is ordinary. By the triangle inequality, with $q$ device calls
the distinguishing gap is at most $O(qp^2+pq/\sqrt d)$. At
$q=O(1/p)$ this vanishes as $p\to0$ and $d\to\infty$.

\Needspace{15\baselineskip}
\subsection{When does a repeat give a second copy?}\label{sec:recording}

To prove Lemma~\ref{lem:noise-comparison}, take $p=1$. With
independent maximally mixed inputs, the measurement labels in
a fixed basis are independent and uniform. The birthday problem
suggests that the first repeated label should take order
$\sqrt d$ calls.
Yet an adaptive circuit can force a repeat immediately by sending
the last answer $\ket{u_i}$ back. It gets the same state again,
but has given up the copy it held. A chance repeat could give it
a second copy. What matters for the lower bound is how quickly
the circuit can detect that it has seen the same basis before.

The distinction is harder to make for a coherent query. If the circuit probes with $I/d$ (or half of a Bell pair), outcome $i$ leaves $\ket{u_i}$ in its hands; applying a fixed unitary $R=aI+R_0$ with $\Tr R_0=0$ to that state and sending it back gives repeat probability $|a+\bra{u_i}R_0\ket{u_i}|^2$. For this uniform column the second
amplitude has mean square $(1-|a|^2)/(d+1)$. It can still interfere
with the first, and later queries can depend on the column. We
need to keep track of what the circuit has learned about each
label.

We adapt the \emph{path recording} method that Fermi Ma and
Hsin-Yuan Huang~\cite[Sections~8--10]{mahuang2025} introduced
for queries to a Haar unitary and its inverse. They keep a coherent record of the input and output
indices in registers hidden from the circuit. A measurement in
basis $U$ applies
$U^\dagger$, measures in the standard basis and applies $U$. Both
queries involve the \emph{same column} $i$. We therefore record a whole measurement at once, using just
one pair of hidden registers $X_i,Y_i$ for each distinct label.
Returning a state can then reuse its record.

To build the record, purify the circuit and keep the sequence
of outcomes in the environment.
For a given sequence let $S$ be the set of distinct labels seen so far.
The unnormalized state depends only on those columns of $U$. If
all the labels are distinct, each projector $P_i$ occurs once.
Each occurrence contributes one column of $U$ and its conjugate.
Store their row indices in $X_i,Y_i$, and write $w_{x,y}$ for the unnormalized state vector on the circuit registers (including the query register $Q$) when the hidden registers $(X_i,Y_i)_{i\in S}$ hold $(x,y)$. To recover the
state for a particular $U$, substitute the matrix entries,
\begin{equation}\label{eq:noise-eval}
 (\Gamma_S w)(U)=d^{|S|}\sum_{x,y}w_{x,y}
             \prod_{i\in S}U_{x_i i}\overline{U_{y_i i}} .
\end{equation}
The factor $d$ per label is a normalization. For instance,
for outcome $i$ on the first query,
\[
 P_i\ket\psi=\Gamma_{\{i\}}
        \big(d^{-1/2}\ket{\Phi_d}_{QX_i}\ket{\psi}_{Y_i}\big).
\]
The record stores the input in $Y_i$ and pairs $X_i$ with
the query register $Q$ via the normalized Bell vector $\ket{\Phi_d}=d^{-1/2}\sum_x\ket{x,x}$. If the circuit sends the state back,
$P_i^2=P_i$ and the same record suffices. Figure~\ref{fig:paths}
shows these two updates. Let $W_i$ insert $\ket{\Phi_d}$ on $QX_i$
and $T_j$ move $Q$ to $Y_j$. Substitution gives the following
identities, the second on the range of $W_i$.
\begin{align}
 P_j\Gamma_S w
   &=d^{-1/2}\Gamma_{S\cup\{j\}} W_j T_j w
                       &&(j\notin S),\label{eq:noise-new}\\
 P_j\Gamma_S W_i v
   &=\mathbf1_{j=i}\Gamma_S W_i v
                       &&(i\in S).\label{eq:noise-return}
\end{align}
\begin{figure}[!htbp]
\centering
\includegraphics[width=\linewidth]{figures/paths.pdf}
\caption{Only $Q$ goes back to the circuit. A return consumes the
current query and reuses the private record. These maps precede
normalization. The return tests overlap, so Appendix~\ref{sec:errproof}
orthogonalizes them together.}
\label{fig:paths}
\end{figure}

\Needspace{9\baselineskip}
To compare the two noise models we need the record to preserve
norms. Different tensors can describe the same function of $U$.
Contracting $X_i$ with $Y_j$ in~\eqref{eq:noise-eval} gives zero
for $i\ne j$ and removes two factors for $i=j$. We work with
\emph{traceless} tensors, those killed by every such contraction.
For $k=|S|$ labels with $k^2\ll d$, evaluation on this space changes
squared norms by only a factor $1+O(k^2/d)$ on average over $U$
(Appendix~\ref{sec:errproof}).

We test whether $Q$ forms a Bell pair with any stored $X_i$.
Distinct return spaces overlap by $1/d$ in amplitude. Even after
we project the inserted pairs onto traceless records, the Gram
matrix of the insertion maps is within $O(k/d)$ of the identity.
Multiplying the combined map by the inverse square root of this
matrix separates the tests. For a return we restore the pair and
reuse its label. Otherwise we choose a uniformly random unused
label and create a new pair. In both cases we project and
normalize the inserted pair to keep the record traceless.

The test acts only on the query and the private record, so
averaging over its outcome leaves the circuit's remaining memory
unchanged. Returning half of an exact Bell pair would then give
a maximally mixed output independent of this memory, just as
$\Omega$ does. Working backward from the last call $q$ down to the first (so that after each replacement the remaining calls ignore the private record, allowing it to be traced out) and replacing $\Omega$ by $\Lambda$ at cost at most $1/(d+1)$ per call via~\eqref{eq:validation-pair}, Appendix~\ref{app:haar} bounds the distance from $q$ calls to $\Lambda$ by $O(q^2/d)$, including the cost of separating the return spaces.

It remains to compare the record with the fixed-basis experiment.
The bound is trivial unless $q^2/d$ is small, since trace
distance is at most one.
Errors from separating and normalizing the tests sum to
$O(q/\sqrt d)$ (Lemma~\ref{lem:noise-step}). The difficulty
is a chance repeat. Let $w_0$ be the part of the record orthogonal
to every return
space. The recording procedure gives it a new label. A real
measurement can still give an old label $i$, with vector
$e_i=P_i\Gamma_S w_0$. These chance repeats have combined
$L^2$ norm $O(\sqrt{k/d})$ over the Haar basis per unit input.
Adding norms over $q$ calls would give $O(q^{3/2}/\sqrt d)$.
We need $O(q/\sqrt d)$. When can errors at different times interfere?

Fix a history. Write $f$ for the true vector, $w$ for the
record and $z=f-\Gamma_S w$ for their difference before the
call. On an old outcome $i$, ignoring the small orthogonalization remainder, the updated error is $P_i z+e_i$, whose squared norm expands as
\[
 \|P_i z+e_i\|^2=\|P_i z\|^2+\|e_i\|^2+2\Re\langle P_i z,e_i\rangle .
\]
The squared terms $\|e_i\|^2$ sum to only $O(k/d)$ per call (accumulating to $O(q^2/d)$ overall), so the bottleneck is the cross term $\langle P_i z,e_i\rangle$.
In $L^2$ over the basis, let $L_i$
project onto functions linear in $P_i$ with the other seen
columns fixed. By~\eqref{eq:noise-eval}, $\Gamma_S w$ is linear
in $P_i$, whereas $e_i$ has a second factor of $P_i$.
For a unit record, $\|e_i\|=O(1/\sqrt d)$ but
$\|L_i e_i\|=O(1/d)$. Because $P_i e_i=e_i$, the cross term splits as
\[
    \langle P_i z,e_i\rangle
     =\langle L_i z,L_i e_i\rangle+
       \langle P_i(I-L_i)z,e_i\rangle .
\]
The first term is small. In the second,
$(I-L_i)z=(I-L_i)f$. Only the part of the true vector already
nonlinear in $P_i$ that predicts \emph{this same outcome} can contribute.

How large can this last part be after we apply $P_i$?
Consider the mixture experiment that chooses between the true and
recorded processes by a fair coin at the outset (so that its square-root history probability simultaneously bounds both $\|f\|$ and $\|w\|$). Given the
history, let $u_j$ be the square root of the probability of
outcome $j$ next. For each old label $i$, the nonlinear part
of the true vector gives its own prediction
\[
  v_j=\frac{\|P_j(I-L_i)z\|}{\|(I-L_i)z\|},
  \qquad \sum_j v_j^2=1
\]
when the denominator is nonzero. Only $v_i$ enters the bound on the
cross term. While $v$ depends on $i$, $u$ is common to all
labels. If every label predicted $u$, Cauchy--Schwarz would cost $(\sum_{i\in S}u_i^2)^{1/2}
\le1$ in place of $\sqrt k$.

What do we lose by replacing $v_i$ by $u_i$? Since $u$ and
$v$ are unit vectors, we have
\[
       (v_i-u_i)^2\le\|v-u\|^2=2\bigg(1-\sum_j v_j u_j\bigg).
\]
The right side measures the loss of overlap between the two
predictions. We can sum these losses over successive calls.
Indeed, if the next outcome is $j\ne i$, multiplication by
$P_j$ preserves linearity in $P_i$. The nonlinear part at the
child history can then come only from the nonlinear part at its
parent. Only another occurrence of $i$ can add to this part
and replenish the overlap. Appendix~\ref{sec:accum} weights
the inequality by the norms of the two parent vectors. The
losses then telescope up to this replenishment, giving squared
error $O(q^2/d)$ and hence trace distance $O(q/\sqrt d)$ in
Lemma~\ref{lem:noise-comparison}.

\Needspace{12\baselineskip}
\section{Discussion and open problems}\label{sec:discussion}

Our results show that simulating the quantum switch is hard for unknown
noisy channels---and even sampling one control bit can be exponentially
expensive---yet every obstruction depends sharply on what the circuit does
not know. We first examine three settings where the barrier disappears,
and then collect the main questions left open.

When can we simulate the switch exactly despite the noise? Suppose each box independently flips a
qubit with probability $1/2$. In either order the net operation on
the target depends only on the parity of the flips. Each pair of
draws therefore gives exactly the same operation in both orders.
Applying $A$ then $B$ and leaving the control untouched simulates
the switch without learning either draw. In the $A,B,A$ circuit of the introduction,
the two draws at $A$ disagree half the time; when they
do, a spare initialized in $\ket0$ ends in orthogonal states on
the two routes, so for control initially in $\ket+$ the expectation
of $X$ falls from one to $1/2$.

The hidden basis in Section~\ref{sec:exact} matters for a different
reason. If $A$ is a Pauli channel in a \emph{known} basis, the
circuit can identify a sampled Pauli with one call. Sending half
a Bell pair through $A$ produces orthogonal Bell states for distinct
Paulis~\cite{chen2022pauli}. A Bell measurement therefore returns a sample $P$ from
the Pauli distribution of $A$. Once we know $P$, we can
apply it before or after an arbitrary $B$ under quantum control.
\par\smallskip
\noindent\includegraphics[width=\linewidth]{figures/pauli.pdf}\par\smallskip

The double wire carries the same classical sample to both
gates. Only the timing of the known gate depends on the control.
Averaging over $P$ gives~\eqref{eq:switch} with one call per
box, even when $A$ has full Kraus rank. In Theorem~\ref{thm:exact-simulation}
the two unitaries themselves are unknown.
For the broader family of channels of Kraus rank at most two,
Appendix~\ref{sec:bitprecision} gives an $\Omega(\eps^{-1/3})$
lower bound. How much of the $d^2$ cost survives at bounded rank?

Knowing the basis would also change the noise test. We could send
in a basis state and check whether it changed. Dephasing always
preserves it, while depolarization changes the outcome with
probability $p(d-1)/(d+1)$. Thus $O(1/p)$ ordinary calls
would suffice, matching the switch up to a constant factor.
When the basis is hidden, the circuit can still look for repeated
labels. In a fixed basis a list of $r=\Theta(\sqrt d)$ maximally mixed
registers represents independent uniform labels, containing a collision with
constant probability. On each trial we prepare a fresh uniform
superposition of addresses, swap the chosen entry into the
device, and put the output back; equal labels leave identical
records, so their equal amplitudes cancel when we project
onto the difference of their addresses. Repeating this query
$O(\sqrt d\log d/p)$ times on the same list and applying a joint
measurement to all collected address registers gives the
$O(\sqrt d\log d/p)$ test of Proposition~\ref{prop:ordinary}
(Appendix~\ref{app:ordinary-test}).

The same hidden-basis comparison also gives an
$\Omega(\sqrt d/p)$ lower bound for estimating the disturbance of
two fixed unknown bases to small constant error when each device measures
with probability $p$ (Corollary~\ref{cor:two-device} in Appendix~\ref{app:collisions}).

Five open problems stand out from our analysis.
First, for channels of Kraus rank at most two, Proposition~\ref{prop:qubit}
gives an $\Omega(\eps^{-1/3})$ lower bound using non-unital channels: how much
of the quadratic $d^2$ cost survives at bounded Kraus rank, and what is the
approximate query complexity of the two-unitary mixtures in
Theorem~\ref{thm:exact-simulation}?
Second, our $d^2$ lower bounds rely on an untouched reference system $R$ in the
diamond norm; does $\Omega(d^2/\eps^{1/3})$ persist for worst-case unentangled
inputs?
Third, our three-batch simulation optimizes query count without bounding gate
or ancilla complexity, and it is natural to ask whether similar preconditioned
port schedules yield tight error scaling for $k$-party causal supermaps.
Fourth, can the $\log d$ factor in Proposition~\ref{prop:ordinary} be removed?
Fifth, both Theorem~\ref{thm:c6} and Corollary~\ref{cor:two-device} use global
Haar bases on $\C^d$; does a superpolynomial separation persist when the noise
comes from local interactions?

\Needspace{18\baselineskip}
\medskip
\appendix
\begingroup
\fontsize{9.5}{11.2}\selectfont
\setlength{\abovedisplayskip}{6.5pt plus 1.75pt minus 2.25pt}
\setlength{\belowdisplayskip}{6.5pt plus 1.75pt minus 2.25pt}
\numberwithin{equation}{section}
\begin{center}
\pdfbookmark[1]{Appendix guide}{appendixguide}
\papergrid
\begin{tabularx}{\linewidth}{|c|Y|l|r|}
\hline
\gridhead Appendix & \ghead{Argument} & \ghead{Main text} & \ghead{Page}\\
\hline
\ref{app:ports} & Port selection and the three-batch error bound & \seclink{sec:simulation} & \pageref{app:ports}\\
\hline
\ref{sec:bitprecision} & Cubic lower bound for a qubit at Kraus rank two & \seclink{sec:lower} & \pageref{sec:bitprecision}\\
\hline
\ref{app:force}--\ref{app:sampling} & Finding the two calls and controlling repeated inputs & \seclink{sec:lower} & \pageref{app:force}\\
\hline
\ref{app:separate} & Lower bound for separate budgets & \seclink{sec:regimes} & \pageref{app:separate}\\
\hline
\ref{app:haar} & Recording a hidden measurement basis & \seclink{sec:recording} & \pageref{app:haar}\\
\hline
\ref{app:collisions} & Two-device disturbance and the ordinary noise test & \seclink{sec:noise-lower} & \pageref{app:collisions}\\
\hline
\end{tabularx}
\end{center}
\medskip
\section{Port selection and the three-batch error bound}\label{app:ports}

\subsection{Selecting one port coherently}
A decoder can return the right target state and still leave a
record of the order in the unused ports. We will specify the
unused state on the exact route and compute the projection
onto that state on the other route.

Let $V_C$ implement one call to $C$ including its environment, and
let $T_C$ append a purified $k$-port program. To prepare it, start with
$(\sigma_k^{1/2}\otimes I)\ket\Omega^{\otimes k}$, where
$\ket\Omega=\sum_i\ket{i,i}$ is unnormalized and $\sigma_k$ is a full-rank state on
the retained halves $I_1,\ldots,I_k$. Send the other halves through
$C$. We use permutation-invariant states with marginal
$\sigma_{k-1}$ on any $k-1$ registers and $\sigma_0=1$.
For independent Bell pairs, selecting a port leaves the
others unchanged. For correlated ports the formal map must
also restore the desired state of the unused ports. Stack the
$k$ choices in a column,
\begin{equation}\label{eq:ub-retrieval}
 R_C=\frac{1}{\sqrt k}\bigoplus_{s=1}^k
   \left(\bra\Omega_{\mathrm{target}, I_s}\otimes
   \sigma_{k-1,\widehat s}^{1/2}\right)\sigma_k^{-1/2},
 \qquad G_C=R_C^\dagger R_C .
\end{equation}
Here summand $s$ routes port $s$ to the output and saves its
index coherently. The hat omits that port. The inverse square root
cancels $\sigma_k^{1/2}$ in the preparation. For the Bell pairs
in Figure~\ref{fig:ports}, $\sigma_k=I/d^k$ and these two powers
of $\sigma$ together supply the factor $\sqrt d$. The
unnormalized Bell bra supplies another $\sqrt d$, giving the
coefficient $d/\sqrt k$ of Section~\ref{sec:late-input}.
Bell contraction
selects one call, and $\sigma_{k-1,\widehat s}^{1/2}$ prepares
the remaining program. Thus $R_C T_C=\Lambda_C V_C$.
Here $\Lambda_C$ appends a uniform superposition of port
indices and a purified $(k-1)$-port program. We list the selected
environment first in every summand. This amounts to permuting
discarded registers according to the saved index, in the same
way on both routes. The circuit routes only accessible ports.

The identity proves that $R_C$ preserves norms when the
program is attached. We need an isometry on the whole space.
Take the polar decomposition $R_C=U_C\sqrt{G_C}$ on accessible
registers first. On the kernel, $U_C$ saves the target and retained
halves in a fresh register, sets a distinct flag and chooses a
fixed index. On the support it appends a blank register and
a success flag, both included in $\Lambda_C$. In either case it routes the indexed port to the output. Viewing $R_C$ into this flag-and-blank-enlarged codomain, $R_C=U_C\sqrt{G_C}$ holds on the full input space (including $\ker G_C$). In identities involving $V_C$ we include the environment
permutation in $U_C$ as a change of coordinates on the discarded
registers.
This proves \eqref{eq:upper-port}. The accessible decoder is known
and the permutation cancels in $U_C^\dagger F U_C$ whenever $F$
leaves the index and environments untouched.

Write $\E_C Y=T_C^\dagger Y T_C$. If $Y$ acts on the target, retained halves
and any external registers, this is partial expectation against
$\sigma_k$, and
\begin{equation}\label{eq:port-projection}
       \Lambda_C^\dagger U_C Y T_C
          = V_C\,\E_C[\sqrt{G_C}\,Y].
\end{equation}
To see why this holds even for a noisy $C$, the projection removes
the extra flag on the kernel. On the support, $U_C=R_C(G_C^+)^{1/2}$
with $G_C^+$ the pseudoinverse. In summand $s$, neither $Y$ nor the
contraction before routing touches the returned systems or their
environments. The selected output and environment together therefore
lie in $\operatorname{ran}V_C$. Projecting the unused registers
preserves this property. We can now check the identity by multiplying
by $V_C^\dagger$ and using
$V_C^\dagger\Lambda_C^\dagger U_C=T_C^\dagger R_C^\dagger U_C
=T_C^\dagger\sqrt{G_C}$.

\subsection{Preparing the middle ports}\label{sec:ub-ports}

Set $L=G_B-I$. We have $\E_B L=0$ by \eqref{eq:upper-port}.
We package the moment and clipping estimates needed by Section~\ref{sec:simulation} into a single lemma.

\begin{lemma}[Correlated middle ports and clipping]\label{lem:ub-ports}
Let $a_B=d^2/N$, let $\sigma_N=\E\tau^{\otimes N}$ where $\tau$ has density proportional to $\det(\tau)^{4d}$ with respect to Hilbert--Schmidt volume on trace-one positive $d\times d$ matrices, and define $R_B$ and $G_B=R_B^\dagger R_B$ by~\eqref{eq:ub-retrieval}. Put $L=G_B-I$, clip $L$ to $[-1/8,1/8]$ to obtain $L_0$, and set
\[
 D=L_0-\E_B L_0,\qquad I+Z=p(L)p(D),
\]
where $p(x)=\sqrt{1+x}$. Then $\E_B D=0$, $D$ commutes with $L$, $\|D\|\le 1/4$, and
\begin{align}
 \|\E_B |L|^j\|&=O(a_B^j)\qquad (j=2,3),\label{eq:upper-moment}\\
 \|\E_B D^2\|+\|\E_B Z^2\|&=O(a_B^2),\qquad
 \|\E_B Z\|=O(a_B^3).\label{eq:upper-centered}
\end{align}
\end{lemma}

\begin{proof}
First we deduce~\eqref{eq:upper-centered} from~\eqref{eq:upper-moment}.
The second moment bounds the loss without correction since
$(\sqrt{I+L}-I)^2\preceq L^2$. To make the correction invertible
we clip the spectrum away from the singularity at $-1$;
the third moment controls the clipping error.
By the $\bar U\otimes U^{\otimes N}$ symmetry of $G_B$ and the
$U^{\otimes N}$ symmetry of $\sigma_N$ for every unitary $U$,
$\E_B L_0$ is scalar. Thus $D$ commutes with $L$, has mean zero
and satisfies $\|D\|\le 1/4$. Writing the loss as a squared distance gives
\[
 -2\E_B Z=\E_B(p(L)-p(D))^2
 \preceq \tfrac43\E_B(L-D)^2
 \preceq \tfrac43\E_B(L-L_0)^2
 \preceq \tfrac{32}3\E_B|L|^3 .
\]
Here centering decreases the mean square and clipping only changes
eigenvalues with modulus above $1/8$. The second moments follow from
$\E_B D^2\preceq \E_B L^2$ and $\E_B Z^2=\E_B LD-2\E_B Z$,
using $2LD\preceq L^2+D^2$ and $-2\E_B Z\preceq\frac43\E_B(L-L_0)^2\preceq\frac43\E_B L^2$.

It remains to prove~\eqref{eq:upper-moment}. For independent
Bell pairs the variance of $G_B$ is of order $d^2/N$. We need its
\emph{standard deviation} to be this small. Averaging $\tau^{\otimes N}$ over
a smooth density turns the sum over ports into a derivative.
Take density proportional to $\det(\tau)^r$ with $r=4d$, and
set $\sigma_k=\E\tau^{\otimes k}$. Equivalently, $\tau$ is the reduced state of
a Haar vector on $\C^d\otimes\C^{5d}$~\cite{induced}. We purify
$\sigma_N$ itself. Sampling $\tau$ classically and preparing
independent ports conditional on it would give a different program.

Put $Y=\tau^{-1}$ and $c=d^2-1+rd$. For a constant matrix $H$,
the tangent field $H-(\Tr H)\tau$ has divergence
$-(d^2-1)\Tr H$. Integrating by parts gives
\begin{equation}\label{eq:upper-ibp}
 \E\,\partial_{H-(\Tr H)\tau} F(\tau)
 =\E\big[(c\Tr H-r\Tr(YH)) F(\tau)\big] .
\end{equation}
We extend from Hermitian $H$ by linearity. The density times
each function below is polynomial with a determinant factor, hence
vanishes at the boundary.

The sum over ports inserts a single matrix into every possible
position of $\tau^{\otimes N}$. To see this, first multiply $L$ on both sides
by $\sigma_N^{1/2}$ to cancel the inverse factors
in~\eqref{eq:ub-retrieval}. Its $i,j$ block on the target, multiplied
by $N$, is now
\[
   \sum_{s=1}^N (E_{ij})_s\otimes\sigma_{N-1,\widehat s}
                      - N\delta_{ij}\sigma_N .
\]
This is exactly the average derivative of $F(\tau)=\tau^{\otimes N}$
in~\eqref{eq:upper-ibp} for $H=E_{ij}$. Restoring the inverse
factors gives
\[
 L=\E\left[C_\tau^\dagger
   \left(\frac{cI-rY^{\mathsf T}}{N}\otimes I\right) C_\tau\right],
 \quad C_\tau=I\otimes(\tau^{\otimes N})^{1/2}\sigma_N^{-1/2},
 \quad \E C_\tau^\dagger C_\tau=I .
\]
By unitary covariance $\E_B g(L)$ is scalar. Also $L$ commutes
with $\sigma_N$ since $L$ is permutation invariant and
$\sigma_N$ is in the permutation algebra by Schur--Weyl duality.
In a common eigenbasis $\{v\}$ of $L$ and $I/d\otimes\sigma_N$, each eigenvalue of $L$ is a
scalar average of eigenvalues of $(cI-rY^{\mathsf T})/N$ with
weights summing to $\E\|C_\tau v\|^2=1$ for the corresponding
unit vector $v$. Thus scalar Jensen applies to any convex $g$,
including $|x|^3$:
$g(\langle v|L|v\rangle)\le\E\langle v|C_\tau^\dagger(g((cI-rY^{\mathsf T})/N)\otimes I)C_\tau|v\rangle$.
Because $I/d\otimes\sigma_N$ is diagonal in this same eigenbasis, weighting by its eigenvalues and summing over $v$ reassembles the trace against $I/d\otimes\sigma_N$. Using
$C_\tau(I/d\otimes\sigma_N)C_\tau^\dagger=I/d\otimes\tau^{\otimes N}$ gives
\[
 \E_B g(L)\preceq
 \frac{I}{d}\,\E\Tr\,g\left((cI-rY)/N\right).
\]
It remains to bound the first three moments of $\tau^{-1}$.
Reuse the same integration by parts. Take $F=(Y^j)_{ij'}$,
$H=E_{ij'}$ in \eqref{eq:upper-ibp} and sum over $i,j'$.
Using $\partial_H Y=-YHY$ and $u_j=\E\Tr Y^j$ gives, for
$j=0,1,2$,
\[
 r u_{j+1}=(c-j)u_j+
 \sum_{t=1}^j\E[(\Tr Y^t)(\Tr Y^{j+1-t})]
 \le c u_j+jd\,u_{j+1},
\]
by H\"older's inequality. Since $r=4d$ (so $r-jd\ge 2d$ for $j\le 2$) and $u_0=d$, we have
$u_j/d=O(d^j)$ for $j\le3$. Taking $g(x)=|x|^j$, $j=2,3$,
proves \eqref{eq:upper-moment}.
\end{proof}

\subsection{Comparing the two programs}\label{app:two-programs}

Suppress the subscript $A$. Both batches use Bell pairs, so
$\sigma_m=I/d^m$. Equation~\eqref{eq:upper-port} gives $UJ=\Lambda V$.
In the lower row of the
circuit the first program stays untouched and the second decodes
exactly. Project the upper row onto the same state of these unused
registers. Equation~\eqref{eq:port-projection} for the middle batch
leaves $V_B$ times
\[
 \E_B\!\left[\sqrt{G_B}\,p(D)\,
    \big(W_2 f(X_2)J_2\big)\big(T_1^\dagger p(X_1)T_1\big)\right].
\]
The first batch is compared with an untouched program, giving
$T_1^\dagger$. The second batch receives the encoded input, giving
$J_2$. The two parentheses still act on the same retained $B$ halves.
Once we identify the two copies of the $A$ program space, their
product contains $S=J_2T_1^\dagger$, giving~\eqref{eq:upper-M}.
This identification is made only in the projected inner product.
The physical circuit keeps the programs separate. The projected
map on the two routes is therefore
\[
  \proj0\otimes V_B M+\proj1\otimes V_A V_B ,
\]
with selected environments ordered identically on both routes.
We now prove the bounds used in Section~\ref{sec:simulation} for
moving into and out of the subspace encoded by $J$.

\begin{lemma}\label{lem:upper-crossing}
With $a_A=d^2/m$, set $P=JJ^\dagger$ and $Q=I-P$. Then for some scalar $\gamma\in[0,1]$,
\[
 J^\dagger T=\gamma I,\qquad
 \|QT\|^2=1-\gamma^2\le a_A,\qquad
 \|WQ\|\le\sqrt{a_A} .
\]
Let $F$ act on the target and on auxiliary registers disjoint from the
$A$ program. Each off-diagonal block of $X(F)=U^\dagger F U$ in the decomposition $P+Q$ has norm
at most $\sqrt{a_A}\,\|F\|$.
\end{lemma}

\begin{proof}
Here $G=\sum_{s=1}^m G_s$ with
$G_s=(d/m)\proj\Omega_{\mathrm{target},I_s}$.
The returned systems cancel in $T^\dagger\sqrt G\,T$, leaving
the maximally mixed state on the retained halves. Now $G$ is
invariant under $\bar U_0$ on the target and $U_0$ on each retained
half for every unitary $U_0$. Hence $T^\dagger\sqrt G\,T$ commutes
with every target unitary and is scalar, regardless of $A$. Since
$G_s^2=a_A G_s$ and distinct terms factor under expectation over
the Bell pairs,
\[
 1-\gamma^2\le 2(1-\gamma)
 \le \|T^\dagger(G-I)^2T\|=(d^2-1)/m .
\]
We have $WJ=V$ and $W^\dagger V=J$, so
$QW^\dagger=W^\dagger(I-VV^\dagger)$.
For a unit vector $z\perp\operatorname{ran}V$,
$W^\dagger z=(G^+)^{1/2}R^\dagger\Lambda z$ with $G^+$ the
pseudoinverse. The $m$ summands are orthogonal. In summand $s$ the
output and environment at port $s$ contain $z$, while all other
ports lie in $\operatorname{ran}V$. The inverse acts only on the
target and input halves. Tracing the unused ports leaves
$I/d^{m-1}$ on their retained halves, so
\[
 \|W^\dagger z\|^2
 =\frac{1}{m d^{m-1}}\sum_s\Tr(G^+G_s)
 =\frac{\operatorname{rank}G}{m d^{m-1}}
 \le\frac{d^{m+1}}{m d^{m-1}}=a_A ,
\]
where the trace and rank are on the target and $m$ retained halves (dimension $d^{m+1}$).
Finally $F$ acts away from the unused program, so it passes
through $\Lambda$. Hence $Q X(F)J=QW^\dagger F V$ by $UJ=\Lambda V$.
Taking adjoints gives the other direction.
\end{proof}

\subsection{The two operators in the commutator bound}\label{app:crossing-final}

It remains to check that the normalization by $a_B$ in
$H=(p(X)-I)\Pi/a_B$ preserves the gain from the outer batches.

\begin{lemma}[Commutator stability under rescaling and inversion]\label{lem:crossing-final}
In the setting of Section~\ref{sec:product}, let $\Pi$ project onto the entire purified $B$ program (acting as the identity on all other registers), and put $Y=p(X)-I$, $f=(I+Y)^{-1}$, and $H=Y\Pi/a_B$. Then $f$, $H$, and any fixed finite product of them and their adjoints have operator norm $O(1)$ and off-diagonal blocks of norm $O(\sqrt{a_A})$ relative to $P+Q$.
\end{lemma}

\begin{proof}
For a bounded operator $K$, having off-diagonal blocks of norm $O(\sqrt{a_A})$ relative to $P+Q$ amounts to $\|[P,K]\|=O(\sqrt{a_A})$. This property passes to adjoints, products of
a constant number of $O(1)$-norm such operators, and bounded inverses, since
$[P,K^{-1}]=-K^{-1}[P,K]K^{-1}$.

The projector $\Pi$ commutes with the $A$ maps.
By Lemma~\ref{lem:ub-ports} and $[\Pi,U]=0$,
\[
 X\Pi=U^\dagger(D\Pi)U,\qquad
 \|D\Pi\|=\|DT_B\|=O(a_B).
\]
Apply Lemma~\ref{lem:upper-crossing} first to $D$ and then to
$D\Pi/a_B$. The latter acts on the target and the $B$ program, which are
disjoint from the $A$ ports. Thus $X$ and $X\Pi/a_B$ both have norm $O(1)$ and commutator with $P$ of norm $O(\sqrt{a_A})$. The normalization by $a_B$ therefore preserves the factor
$\sqrt{a_A}$ even when the change of subspace occurs at an endpoint.

For $Y=p(X)-I$ we have $\|Y\|<1/4$ since $\|X\|\le1/4$.
Commuting $P$ with $X=2Y+Y^2$ gives
\[
        (2-2\|Y\|)\|[P,Y]\|\le\|[P,X]\| .
\]
The claim now follows from
$f=(I+Y)^{-1}$ and $H=(2I+Y)^{-1}X\Pi/a_B$.
\end{proof}

\section{The cubic bound on a qubit}\label{sec:bitprecision}

The comparison in Section~\ref{sec:exact} uses a matrix whose
norm grows exponentially with the number of calls. For a robust
bound we use a larger family of channels of Kraus rank at most two
and vary the overlap of their private records. The switch uses two
calls, so the quadratic response to this variation will identify
pairs of calls in the circuit. Differentiating with respect to the
returned state will remove the final control measurement. We show
that the resulting sum over three positions has norm $O(q^{3/2})$,
including terms in which two positions coincide.

\begin{proposition}\label{prop:qubit}
For $d\ge2$ and $q\ge1$ the worst-case error of a $q$-call circuit is
$\Omega(q^{-3})$ even for identical channels of Kraus rank at most
two, control $\ket+$ and a fixed Bell pair on two target levels and
an untouched reference.
\end{proposition}

\begin{proof}
Let $\eps$ be the worst-case trace distance on this input. We may assume
$q\ge2$ by padding a one-call circuit (so the trigonometric polynomial below has degree at most $q$). Map leakage outside the qubit subspace to a fixed qubit
state and purify the circuit. With control $\ket+$ and
channel~\eqref{eq:bitflip}, write the outputs for target inputs
$\ket0,\ket1$ as $v_0=\ket0 a+\ket1 b$ and $v_1=\ket1 c+\ket0 e$,
where $a,b,c,e$ are unnormalized vectors on the control $C$, circuit ancilla, and all $q$ private record qubits.
In the switch, input $\ket0$ leaves strings $01$ and $10$ in the
two environments, one string per order. Changing the input to
$\ket1$ exchanges them just as a bit flip $X_C$ on the control
does. Hence
\[
             \|b\|\le\sqrt{2\eps},\qquad
             \|c-X_Ca\|\le 2\sqrt\eps .
\]
Indeed, flip the control conditioned on the reference. Ideally the
Bell pair is now intact. Projecting reference and target onto $\ket{01}$
or $(\ket{00}-\ket{11})/\sqrt2$ gives $b/\sqrt2$ or $(a-X_Cc)/2$,
respectively. Each projection has ideal probability zero.

The Bell input also lets us test each basis input separately.
Before the auxiliary control flip, measuring the untouched reference
prepares $\ket0$ or $\ket1$ with probability $1/2$ each. Thus for
every channel we test the trace distance on either input is at most
$2\eps$. Start with $\ket0$. Keep $K_0,K_1$ fixed and give the two
private record states overlap $r e^{i\phi}$, with $|r|\le1$. This
preserves the isometry since $K_0^\dagger K_1=0$. In the switch,
comparing $01$ with $10$ multiplies the overlap by its conjugate,
so the expectation of $X_C$ is $r^2$.

In the circuit no operation touches a record after its call.
We can therefore account for the change by inserting the Gram matrix
$I+r(e^{i\phi}W+e^{-i\phi}W^\dagger)$ on each record at the end,
where $W=\ket0\bra1$. After averaging over $\phi$, the only
quadratic terms that survive use $W$
at one call and $W^\dagger$ at another. The two orientations give
conjugate terms. We put $W$ at the later call so that it will
annihilate the derivative there. The circuit's coefficient of $r^2$ is
\[
             2\Re\langle v_0|X_C T|v_0\rangle,\qquad
             T=\sum_{s<t}W_s^\dagger W_t .
\]
To bound the error in this coefficient, put $r=\sin x$.
The phase-averaged answer differs from $\sin^2 x$ by a trigonometric
polynomial of degree at most $q$ and uniform norm at most $4\eps$
by the conditional error bound.
The second derivative at zero is twice the coefficient error. Bernstein's
inequality therefore gives
$2\Re\langle v_0|X_C T|v_0\rangle\ge1-2q^2\eps$.

We have found a sum over pairs, but $X_C$ prevents us from
cancelling the circuit against its adjoint. This is where the
other input helps.
In $v_1$, the vector $c$ is close to $X_Ca$, but accompanies
$\ket1$ where we need $\ket0$.
Restore orthogonal records and tilt the state returned on $\ket0$ to
$(\ket1+z\ket0)/\sqrt{1+|z|^2}$. Starting from $\ket1$, the first call returns $\ket0$,
so the switch returns exactly this tilted state. Its derivative
has the component we want. To control the derivative of the
circuit using only a pointwise error bound, we exploit
polynomial dependence on $z$.

Let $v_1(z)$ be the polynomial obtained by inserting the unnormalized
map $D+zL$, $L=\ket{0,0}\bra0$, and put $h=v_1'(0)$. Each
zero in the private record marks a use of the tilted output.
For $m$ such uses the unnormalized vector is $(1+|z|^2)^{m/2}$
times the physical one. Different records stay orthogonal
under any test on the target. Test against the holomorphic bra
$\bra0-z\bra1$ (of norm $\sqrt{1+|z|^2}$), which annihilates the ideal return $\ket1+z\ket0$, to obtain
\[
 \|(\bra0-z\bra1)v_1(z)\|
 \le (1+|z|^2)^{(q+1)/2}\sqrt{2\eps},
\]
where $(1+|z|^2)^{q/2}$ bounds the unnormalized record factors and the extra $\sqrt{1+|z|^2}$ comes from the norm of $\bra0-z\bra1$.
On $|z|=1/\sqrt q$ the right side is $O(\sqrt\eps)$. Averaging the
vector inside the norm after division by $z$ picks out its linear
coefficient, giving $\|\bra0 h-c\|=O(\sqrt{q\eps})$.

We can now replace $X_Ca$ by $\bra0 h$. This is useful because
$\langle v_0|T|h\rangle=0$ exactly. Each term chooses positions $s<t$
for $T$ and one for $L$. Cancel backwards to the last chosen position.
There we find $D^\dagger WD=0$ or $D^\dagger L=0$. If $L$ lands
at $t$, our choice of orientation gives $WL=0$.

We need a norm estimate to exploit this cancellation.
Replace $D$ at $k$
increasing positions by a fixed list of \emph{centered} contractions $J$, meaning $D^\dagger J=0$. For any set of allowed position tuples, the
squared norm of the sum is at most the number of tuples. Indeed,
different last positions give orthogonal vectors. For each last
position, remove its contraction and induct on $k$. Apply this
to $WD,W^\dagger D,L$ in each possible order.
We get $\|T v_0\|,\|T^\dagger v_0\|\le q$ and $\|Th\|=O(q^{3/2})$
for distinct positions. At $s$ we have
$D^\dagger W^\dagger L=\ket1\bra0$, so centering fails when $L$
lands there. The triangle inequality costs $q$ for this sum,
and the later position still costs only $\sqrt q$ by orthogonality.

Subtracting the zero inner product therefore gives
\[
 |\langle v_0|X_C T|v_0\rangle|
 \le \|T^\dagger a\|\,\|X_Ca-\bra0 h\|
        +\|b\|(\|Tb\|+\|Th\|)
 =O(q^{3/2}\sqrt\eps).
\]
Together with the coefficient estimate this gives
$1\lesssim q^2\eps+q^{3/2}\sqrt\eps$, hence $\eps=\Omega(q^{-3})$.
The tilted channel has just two Kraus operators but can move the
maximally mixed state. A mixture of unitaries always fixes that
state. This is where we use a larger family than in
Theorem~\ref{thm:exact-simulation}.
\end{proof}

\Needspace{14\baselineskip}
\section{Finding the two calls}\label{app:force}

Inequality~\eqref{eq:backward} says that the mean of a centered
test is at most $2\sqrt\eps$ times the sum of two norms. Throughout Appendices~\ref{app:force}--\ref{app:separate}, let $n=2^k$ be a power of two and put $N=n^2$. To get
the cube root we want this sum divided by the mean to be
$O(b^{3/2})$, where $b=m/N$ for $m$ calls per box.
The size of the signal and the norm bound
both change at about $n^3$ calls per box.
\begin{center}
\papergrid
\begin{tabularx}{\linewidth}{|l|Y|c|c|}
\hline
\gridhead Calls per box & \ghead{How we find the calls} & \ghead{Mean} & \ghead{Sum of norms}\\
\hline
$N\le m\le\alpha n^3$ & Extract a pair from the interference & $\Omega(1/b)$ & $O(\sqrt b)$\\
\hline
$m\ge n^3$ & Follow a marked input & $\Omega(1)$ & $O(b^{3/2})$\\
\hline
\end{tabularx}
\end{center}
Padding by a constant factor covers the intervening range.
The first row uses the estimates in Appendices~\ref{app:locations}
and~\ref{app:weights}. The second uses Appendix~\ref{app:sampling}. Here we construct both tests and show how the estimates prove
the lower bound. Appendix~\ref{sec:completion} handles fixed
error and the reduction to identical boxes.

\subsection{Varying the one-time pad}\label{app:variation}

On either path the one-time pad returns maximally mixed data.
In the block between paths the same key appears once with a
transpose and once without. For $D=X^a Z^z$, averaging over $z$
selects a single value of $a$,
\begin{equation}\label{eq:pad}
 \E_{a,z}(-1)^{a\cdot z}D\ket i\bra j D^\dagger
   =\E_a [a=i\oplus j]\ket{i\oplus a}\bra{j\oplus a}
   =\ket j\bra i/n .
\end{equation}
Thus the off-diagonal block undergoes transposition scaled by
$1/n$. Applied to half a Bell pair, this map gives $\Swap/n^2$,
of trace norm one. Entanglement with a reference keeps the signal
visible even for large $n$.

We can now change the correlations while keeping the data
maximally mixed on each path at fixed $h$. We allow the
bit $h$ to control data unitaries before and after the pad.
We can also flip $h$ by a classical coin toss. The two paths occur in the same operator
\begin{equation}\label{eq:family}
 K=t_0\ket1\bra0\otimes W_0 D L_0+
   t_1\ket0\bra1\otimes W_1 D^{\mathsf T} L_1 .
\end{equation}
The part that stays on paths 0 and 1 is $\rho\mapsto\E K\rho K^\dagger$.
A call draws its own key $(a,z)$ and any coins used by
$L_r,W_r$. The hidden gates that set their distributions stay
fixed for the entire circuit. At most one
$t_r$ is below one. If so, path $r$ goes to a third path $\flag$
with probability $1-t_r^2$, incoherently. We specify this part of
the channel for each construction; the next lemma verifies up front that all of our constructions (including diversions to $\flag$ and marks in Appendix~\ref{sec:follow}) are valid mixtures of unitaries.

\begin{lemma}[Mixed-unitary realization of the channel family]\label{lem:mixed-unitary}
Every channel in the family~\eqref{eq:family} used in Appendices~\ref{sec:both}, \ref{sec:follow}, and~\ref{sec:completion}---including failed returns on $\flag$, biased marks with any $\tau\in[-1,1]$ and any diversion probability $p_\flag\in[0,1]$, and convex combinations thereof---is a mixture of unitaries on the $6n$-dimensional target space, with incoming $\flag$ states mapped independently of all hidden gates.
\end{lemma}

\begin{proof}
First dephase $\flag$ against the live paths $\{0,1\}$ by a random sign. If path $r\in\{0,1\}$ can be diverted (with probability $1-t_r^2$), depolarize the entire $\flag$ block by a random Pauli pad, apply a real rotation mixing path $r$ toward $\flag$ with cosine $t_r$, and dephase $\flag$ again. Next apply the live unitaries in~\eqref{eq:family} and exchange paths 0 and 1. On $\flag$, a diverted return depolarizes the data. For a mark (with Paulis $H,Y$, bias $\tau$, and output rotation $W_{\tilde h}$), flip $h$ on the negative eigenspace of $H$, flip $h$ independently with mean sign $\tau$, depolarize the data, flip $h$ on the negative eigenspace of $Y$, and apply $W_{\tilde h}$; erasing the old data implements the unread measurement of $H$, and the new data are block diagonal in $Y$. In a box with no diversion, an incoming $\flag$ passes unchanged; in a box that can divert path $r$, an incoming $\flag$ produces maximally mixed data and $h$ on paths $1-r$ and $\flag$ with probabilities $1-t_r^2$ and $t_r^2$, independently of all hidden gates. Since every step is a random unitary, the full channel (and any convex combination of such channels) is a mixture of unitaries.
\end{proof}

We need a single test that compares the two orders. Start on
path 0 with the data, $h$ and the control in Bell pairs
with references $R,h'$ and $c$. XOR $c$ into the returned control,
giving $(\ket0_c v_{\first}+\ket1_c v_{\second})/\sqrt2$. Here
$v_\pi$ is the purified circuit output for requested order $\pi$
after the XOR. We can test either order alone with a basis control
at error at most $\eps$. Using a Bell pair for the comparison
fixes a \emph{common} purification of both orders.

In the two constructions below, all dependence of the ideal
data operations on $h$ cancels or can be undone at the output.
This is a property of our choices of gates in~\eqref{eq:family}.
In Appendix~\ref{sec:both} only the final rotation depends on
$h$. In Appendix~\ref{sec:follow} an additional pair of rotations
cancels on the wire between the boxes.

Use $c$ to undo the final rotation $C_\pi$ for each order,
writing $w_\pi=C_\pi^\dagger v_\pi$. Conditional on the coin
flips, the only operation left on $h$ in the ideal output is
$I$ or $X$. Thus $X_hX_{h'}=1$ and $\Sigma=Z_hZ_{h'}$ gives
the parity of the flips. We use~\eqref{eq:response} also when the two
terms on the left are both nonzero. Its proof works in either order
for any Haar derivatives with Hermitian coefficients on $R$ and the
environments, independent of the differentiated gates, provided
$C_\pi^\dagger\D v=\D w+i Z_h M w$.

To specify the derivative of a final rotation $U_h$ we give the test
$M=\Pi\sum_H H_F B_H$, using~\eqref{eq:paulis} to read off $B_H$.
The variation is $U_h\mapsto U_h e^{iz(-1)^h H}$ at every call.
In the first term of~\eqref{eq:response} all operations after the
last insertion cancel. An insertion $E$ replacing an isometry $T$
is centered if $T^\dagger E=0$. Examples are a traceless operator on
a fresh Bell half and the sign of a fair coin used to choose
a trace-preserving operation. If the last insertion is centered, this term vanishes. The same
argument makes summands with different last positions orthogonal
when the later insertion is centered.

\subsection{Finding both calls from the interference}\label{sec:both}
Suppose $1\le b\le\alpha n$, where $\alpha$ is a small constant.
In Appendix~\ref{sec:bitprecision} we found two calls by changing
one number, the overlap between the two private records. Now we
need the input and output indices as well. We use a matrix of
overlaps on each connection in Figure~\ref{fig:records}.
The two end matrices identify the input and output. The middle
matrix must be shared. Independent choices would average the
leading cross term to zero. With a shared matrix the same entries
appear conjugated and unconjugated, giving a sum of squared moduli.

We need to keep the number of successful returns small, since
each one creates another candidate for the earlier output. Let
$p=\delta/b$ be the return probability. Then $mp=\delta N$. On
failure erase the data and pass $h$ on path $\flag$. In~\eqref{eq:family} use the
two blocks $D L_0$ and $\sqrt p\,U_h D^{\mathsf T}L_1$, with independent
Haar pairs $U_0,U_1$ at the boxes. Draw $L_0,L_1$ independently conditional on the hidden
matrices.
To see how to choose their means, compare the outward path at $A$
with input $j$ and returned data index $v$ to the return path with input $u$ and
returned data index $a$. By~\eqref{eq:pad}, since $D^{\mathsf T}=(-1)^{a'\cdot z'}D$ exchanges the row indices, averaging over the key $(a',z')$ and the independent coins of $L_0,L_1$ gives the environment inner product
\[
 \E_{a',z',L_0,L_1}
 \bra a D^{\mathsf T}L_1\ket u\,\overline{\bra v D L_0\ket j}
 =\frac1n\,\overline{(\E L_0)_{aj}}\,(\E L_1)_{vu}.
\]
Use $X$ on $a,j$ and $Y$ on the analogous indices at $B$. On the shared indices use the
same $Z$ with the indices reversed at one box. Reducing each overlap
by a factor $\eta=\gamma/b$ gives
\[
 \begin{array}{c|cc}
 & \E L_0&\E L_1\\ \hline
 A&\eta\bar X&Z^\dagger\\
 B&\eta\bar Y&\bar Z .
 \end{array}
\]
Take $X,Y,Z$ to be the leading $n\times n$ blocks of independent
Haar unitaries of size $2n$. Each mean in the table is a contraction.
We can realize it as the mean of two unitaries. In a singular
value decomposition replace every singular value $s$ by $s\pm i\sqrt{1-s^2}$
using one fair sign for all singular values of that matrix. Take $\delta,\gamma,\alpha$ sufficiently small.

Write $\psi_{\second},\psi_{\first}$ for the corrected vectors restricted to path 0 and
the correct control, dropping that control. The cross block $f=\Tr_{\rm
rest}\ket{\psi_{\second}}\bra{\psi_{\first}}$ is on $F,R$.
Take indices $a,i$ on the ket ($\second$) and $g,j$ on the bra
($\first$). The return at $A$ supplies $a$ and the outward call
at $A$ takes $j$, giving $\eta X_{aj}$. At $B$ the roles reverse,
giving $\eta\bar Y_{gi}$. Thus~\eqref{eq:pad} gives for the ideal switch
\begin{equation}\label{eq:cross}
        f^{\rm id}_{ai,gj}= p\eta^2 X_{aj}\bar Y_{gi}\|Z\|_{\rm HS}^2/n^3 .
\end{equation}
Here the middle factors contract to $\sum_{u,v}|Z_{uv}|^2$.
The two pads and the input Bell pair each contribute $1/n$.
Test $f$ against $\bar X_{aj}Y_{gi}$, the entries of
$(Y\otimes X^\dagger)\Swap$ with row $gj$ and column $ai$. On the
control Bell input we include both conjugate blocks, cancelling the
factor $1/2$. Each hidden block has expected squared Hilbert--Schmidt
norm $n/2$. Independence therefore gives ideal mean $p\eta^2/8$.
The observable has norm at most one, so the circuit loses at most
$2\eps$.

The circuit has to produce this score without knowing the matrices.
We want to tie each of the three factors in~\eqref{eq:cross} to a
specific connection in the circuit. First expose the overlap $\eta$
by an equivalent choice of environment. With probability $1-\eta$ copy the path
into the environment, and otherwise use the displayed means with
$\eta$ set to one. We call the former positions \emph{tagged}.
Tracing out the tag erases the block between paths and leaves
the diagonal blocks unchanged. Averaging therefore multiplies the
cross block by $\eta$, as desired. At tagged calls the pad makes
the data completely mixed, so we can use the unrotated environment
registers of Figure~\ref{fig:records}.

Tagged calls no longer depend on $X,Y,Z$. In the purification
the tag still tells us which path each history took.
Differentiating the reduced cross block (whose off-diagonal path blocks at each slot are bilinear in $\E L_0,(\E L_1)^\dagger$ and in $(\E L_0)^\dagger,\E L_1$ while the diagonal blocks are independent of $L_0,L_1$, so $f$ is multilinear across slots and affine of degree at most one per slot in each of $X,\bar X,Y,\bar Y,Z,\bar Z$) in a matrix entry selects an
\emph{untagged} call, pairing an outward history with a return
history. We can evaluate the same matrix element by inserting an
operator between the corresponding tagged sectors. This lets us
read off the direction of each call in the proof. The two tagged
amplitudes contribute $\sqrt{1-\eta}$ each. Multiplying by
$\eta/(1-\eta)$ restores the overlap factor $\eta$
(Appendix~\ref{app:extract}).

Appendix~\ref{app:locations} extracts the two calls in the score.
Integrating a conjugate entry of $X$ by parts selects an $A$ call
and leaves an entry of $\bar Z$. In the shortest term this entry
selects a $B$ call, leaving $\bar Y$ to pair with the external $Y$.
The three index contractions give the three Bell pairs. Longer
terms require at least four changes of path. Each change costs
$O(\eta\sqrt b)$ in norm. Relative to the leading factor $\eta^2$,
the fourth-order cost is $O(\eta^2 b^2)$. This explains our choice
$\eta=\gamma/b$. Taking $\gamma$ small makes the longer terms a
small fraction of the signal.

The leading term in~\eqref{eq:shortest} is proportional to
$\eta^2$ times the inner product of two lists, one per requested
order. Both lists use the same pairs $(s,t)$, with $A$ at $s$
and $B$ at $t$. For example, in the $\second$ list we project
the lower row of Figure~\ref{fig:records} onto its three Bell
pairs after applying a contraction to $R$. The squared norm of
the remaining vector is the contribution of $(s,t)$ to that list.
For order $\pi$ write $W_\pi$ for the mean squared norm of its list
and $W_\pi^-$ for the part with the return earlier than the outward
call. Appendix~\ref{app:locations} gives $W_\pi=O(p)$. Each pair has
the return first in exactly one list. Splitting the inner product by
time order and applying Cauchy--Schwarz gives, for $\eps\ll p\eta^2$,
\[
                 p\lesssim\sqrt{p W_{\first}^-}+\sqrt{p W_{\second}^-}.
\]
After possibly exchanging the boxes, $W_{\second}^-\gtrsim p$.
The conclusion concerns the \emph{sum} over positions. No individual
pair needs to be likely. The next lemma keeps a constant fraction of
this sum while centering the two fresh halves and limiting the effect
of repetitions.

\begin{lemma}[A test for pairs with the return first]\label{lem:locations}
Suppose $\eps\le c_0 p\eta^2$ for small enough $c_0$. In one requested order, say
$\second$ after relabeling, there is a test
\[
 M=\Pi\sum_{s<t}(\Phi_{F u_s}-I/N)\,B_t
                \big(E_{st}-\av_{v_t} E_{st}\big)
\]
on tagged calls $s$ of $A$ returning to 0 and $t$ of $B$ going from 0 to 1. Here
$B_t,E_{st}$ are weighted tests for $\Phi_{R u_t},\Phi_{v_s v_t}$, respectively, and
$\av_{v_t}$ traces against $I/n$, restoring the identity. Use~\eqref{eq:paulis} to
specify the derivative of the output rotation $U_h$ at $A$, varying it in \emph{every}
$A$ slot. Then
\[
 \E\langle w_{\second}|M|w_{\second}\rangle\gtrsim p,\qquad
             \|M w_{\second}\|_2+\|\D v_{\second}\|_2=O(\sqrt b).
\]
\end{lemma}

Repeated inputs can make the sum of the reference tests as large
as $m/n$, yet our squared norm budget is $b=m/n^2$. For Bell
projectors $P_t$ with a common center, discount the directions
already tested by taking $K_t=(I+\theta\sum_{i<t}P_i)^{-1}$.
Adding another test decreases the inverse. The useful point is
that its decrease pays for the weighted test itself,
\begin{equation}\label{eq:resolvent}
  K_t-K_{t+1}\succeq\frac{\theta}{1+\theta} K_t P_t K_t .
\end{equation}
Summing with $\theta=\lambda/b$ gives
$\sum_t K_tP_tK_t\preceq O_\lambda(b)I$ on \emph{every} input.
For a Bell pair independent of the past, we lose little since
$\langle I-K_t\rangle\le\theta(t-1)/N\le\lambda$ when $t$
counts calls to one box. The actual pairs need not be independent.
Appendix~\ref{app:weights} proves the lemma by controlling the
loss over the two lists together.

We can now verify Lemma~\ref{lem:backward} in this range.
Expand $\Phi_{F u_s}-I/N$ by~\eqref{eq:paulis} and group by $t$.
The coefficients involve only $R$ and environments through $t$.
Averaging $E_{st}-\av_{v_t}E_{st}$ over the fresh half $v_t$ gives
zero, as required. There are no flips, so
$\|(\Sigma-I)w_{\second}\|_2\le2\sqrt\eps$. Inserting $\Sigma$
therefore changes the mean by $O(\sqrt{b\eps})$, a small fraction of
$p$ when $b^3\eps$ is sufficiently small. Dividing the test by $p$
gives constant mean and cost $O(\sqrt b/p)=O(b^{3/2})$.

\subsection{Following the input from one call to the other}\label{sec:follow}

For $b\ge n$, repeated inputs can produce many accidental
matches. We will locate the input to $A$ in order $\first$,
follow it to $B$, then use interference to compare the orders.
To locate the input we use the mark of Section~\ref{sec:lower}.
With probability $p_\flag=\delta/b^2$ independent of the data,
$A$ diverts an outward call to path $\flag$ and $B$ passes it
through unchanged. The simulator can react to the mark. To learn
about calls that continue, we use a rotation of the marked output
to remove the final observation of $\flag$. A second rotation,
on the wire between the boxes, lets us follow the input to $B$.

On an ordinary path, each box flips $h$ according to a fresh fair
bit. Write $x,y$ for the signs of the flips at $A,B$ ($-1$ for a
flip) and $\tilde h$ for the outgoing bit. For independent hidden
Haar pairs $G_h,U_h,V_h$, the data operations in~\eqref{eq:family}
are
\begin{equation}\label{eq:rotations}
\begin{array}{c|cc}
 & 0\to1 &1\to0\\ \hline
 A& \sqrt{1-p_\flag}\,G_{\tilde h}^\dagger D & U_{\tilde h}D^{\mathsf T}\\
 B& D & V_{\tilde h}D^{\mathsf T}G_h
\end{array}
\end{equation}
On completing the trip, both orders have the same observable
parity $\Sigma=xy$. The gates $G^\dagger,G$ see the same bit and
cancel in order $\first$. Neither occurs in order $\second$.
Undo $V_h$ or $U_h$ on return. For $S=\Swap_{FR}$, the wiring
in Figure~\ref{fig:records} gives
\begin{equation}\label{eq:alignment}
             \|\Pi(w_{\first}-\sqrt{1-p_\flag}\,S w_{\second})\|_2
                   \le 2\sqrt\eps .
\end{equation}
Indeed, on a control Bell input use $c$ to make the corrections and
apply $S$ in order $\second$. On path 0 the ideal control reference is
proportional to $\sqrt{1-p_\flag}\ket0+\ket1$, because only the first order
risks a mark. Projecting $c$ onto the orthogonal direction thus has
probability at most $\eps$. The squared norm on the left is at most $2(2-p_\flag)\eps$.
Both vectors come from the same purification. No separate choice
of environment coordinates is allowed for the two orders.

\smallskip
\noindent\textbf{Reading the input from the bias.}
On a marked call we encode information about the input in a small
bias of the flip. We will differentiate at zero bias, where a mark
and an ordinary outward call store the same input in their private
registers. Fix hidden Hermitian Paulis $H\ne I$ and $Y$. Measure $H$ on the input,
with outcome $\sigma$, then prepare maximally mixed data and measure $Y$,
with outcome $y_*$. Choose the sign $x$ of the flip of $h$ so that
\[
                  \E[x\mid\sigma,y_*]=\tau\sigma y_*,
                       \qquad -1\le\tau\le1 .
\]
Return the post-measurement data rotated by $W_{\tilde h}$ for a
new hidden Haar pair. Box $B$ passes $\flag$ unchanged.

In order $\first$ undo $W_h$ on this path. Now $\Sigma=x$, and
$H_R^{\mathsf T}$ and $Y_F$ read the two outcomes. The ideal
expectation of $\Pi_\flag\Sigma H_R^{\mathsf T}Y_F$ is exactly
$p_\flag\tau$, where $\Pi_\flag$ tests for a marked output. The circuit's expectation is within $2\eps$ on the whole interval.
A degree-$m$ derivative bound would cost $O(m\eps)$, too large
compared with $p_\flag$. Only marks at the $m$ calls to $A$ depend on
$\tau$, and each contributes at most one power. Their number is
dominated by $\Bin(m,p_\flag)$, of mean $mp_\flag=\delta n^2/b\le\delta b$. Discarding histories with more
than a large constant times $b$ marks removes a polynomial of degree
at most $m\le b^3$ and uniform norm $e^{-\Omega(b)}$. Bernstein's
inequality at zero, applied separately to this tail and the remaining
polynomial of degree $O(b)$, gives slope
$p_\flag+O(b\eps)+e^{-\Omega(b)}$ for the circuit.

At $\tau=0$ we can realize a mark by storing the input in $u_s$
and creating a Bell pair between $v_s$ and the output before
rotation, just as on an ordinary outward call. The sign $x_s$ is fair. To implement
the bias it suffices to act on the two environment registers with
$\sqrt{I+\tau x_s H_{u_s}Y_{v_s}^{\mathsf T}}$ before discarding them. Differentiating the ket and bra
contributes half each, so the slope inserts $x_s H_{u_s}Y_{v_s}^{\mathsf T}$.
Sum over $H\ne I$ and all $Y$ including $I$, with weight $1/N^2$.
Using~\eqref{eq:paulis} twice gives
\begin{equation}\label{eq:slope}
 \E\left\langle\Pi_\flag\Sigma
    \sum_{s\ {\rm marked}} x_s(\Phi_{R u_s}-I/N)\Phi_{F v_s}
 \right\rangle_{w_{\first}}
 \ge (1-1/N)p_\flag-O(b\eps)-e^{-\Omega(b)} .
\end{equation}
Varying $W_h$ will remove the output pair. At the marked call
the derivative supplies a second copy of the flip sign $x_s$,
so the signs cancel. What remains tests the input data and the
bit $h$ \emph{before} the flip. We will transfer this test to an
ordinary call.
Let $\chi_s$ insert the path-0 projector times $Z_h$ just before
call $s$ at $A$ in $v_{\first}$. Write $J_s(R)$ for a weighted
version of $\Phi_{R u_s}-I/N$. The quantity we will test is
\begin{equation}\label{eq:Tinput}
          T=\sum_{s\ {\rm ordinary}}
                \langle v_{\first}|Z_{h'}J_s(R)|\chi_s\rangle ,
\end{equation}
with the sampling convention below. The Bell test checks the correlation of the data at $s$ with
the reference. The two $Z$'s check whether the bit at $s$ still
agrees with its own reference. Our goal is now to bound the same number in two ways,
\[
  \real\E T\gtrsim1\quad\text{from the marks},\qquad
  |\real\E T|\lesssim b^{3/2}\sqrt\eps\quad\text{from comparing orders}.
\]
This comparison needs the \emph{same} $J_s$ in both tests. We can
choose its weight using the past, before the current call decides
whether to mark.

\smallskip
\noindent\textbf{One sample for all the weights.}
Since $m\ge n^3$, the fluctuation scale $\sqrt{mn}$ is at most
the uniform count $m/n$ per direction. We can estimate those
counts by sampling earlier calls. Independently at each ordinary
call, the proof tosses a fair coin. On heads we measure the
environment registers to obtain unbiased matrix estimates
(classical shadows~\cite{huang2020}). On tails we keep the
registers for Bell tests with weight two. Marks count once.
This sampling coin is independent of the sign of the flip.
All factors in a product use the same sample, since averaging
each factor separately could change the expectation.
We compress the product back to the original space by the measurement
isometry. Appendix~\ref{app:record} gives the inverse weights $C_i^u,C_i^v$
computed from earlier shadows. Use these to weight $J_s$ and the
middle pair $E_{st}$ by writing
\begin{equation}\label{eq:calibration}
 J_s(F)=\frac1N\sum_{H\ne I}H_F\,\mathcal U_s(H^{\mathsf T}),\qquad
 E_{st}=\frac1N\sum_L D_s(L)L_{v_t}^{\mathsf T},
\end{equation}
where $\mathcal U_s(Q),D_s(Q)$ are positive scalar multiples of $C_s^u Q C_s^u,C_s^v Q
C_s^v$, respectively. Choose the scalars so that
\[
 \frac1N\sum_{H\ne I}\av(\mathcal U_s(H^{\mathsf T})H^{\mathsf T})=1-1/N=:\kappa,
 \qquad \frac1N\sum_L\av(D_s(L)L)=1 .
\]
Here $L$ ranges over all Paulis, including $I$. These constants ensure
that when a test and a derivative meet at the same call, tracing out
the fresh half gives exactly the unweighted answer.

\begin{lemma}[Weighted tests]\label{lem:adaptive}
For sufficiently large $n$, $b\ge n$ and $\eps\le c_0 b^{-3}$, with $c_0$ sufficiently
small, the score~\eqref{eq:slope} with $J_s(R)$ in place of $\Phi_{R u_s}-I/N$ is at
least $p_\flag/2$. The sum of the two norms in~\eqref{eq:response} is $O(\sqrt{p_\flag b})$ for the
$W$ variation and $O(b^{3/2})$ for the $U$ variation and the combined $V,G$ variation
defined below.
\end{lemma}

Appendix~\ref{app:sampling} proves these estimates. In the comparison of orders each of the two
signed sums of Bell tests costs $O(\sqrt b)$. For the third factor,
averaging over Pauli directions brings the rotation cost down from
$O(\sqrt m)$ to $O(\sqrt m/n)=O(\sqrt b)$. For a mark we only
need one signed sum, and the rotation acts on a branch of
probability $p_\flag$.

\smallskip
\noindent\textbf{From marks to ordinary calls.}
To lower bound $\real\E T$, remove the output test from~\eqref{eq:slope}. In order
$\first$, vary $W_h$ as in Section~\ref{sec:causal}. For every
Pauli $L$, including $I$, weight the derivative by
\[
              B_L=N^{-1}\sum_{s\ {\rm marked}}x_s J_s(R)L_{v_s}^{\mathsf T}.
\]
Call the weighted score $a_*$. The output term
in~\eqref{eq:response} is $i a_*$. Distinct slots in the circuit term vanish by the last fair
sign. At the same slot the derivative inserts $ix_s L_{v_s}^{\mathsf T}Z_h$,
with $Z_h$ on the input. The sign and the Pauli each occur twice and cancel.
Both alternatives of $A$ on path 0 store the same input in $u_s$.
After tracing out the other systems of this call, their contributions
are in the ratio $p_\flag/(1-p_\flag)$. Indeed, the weight was fixed
before the mark, the unsampled branch has weight
$2\Pr(\text{tails})=1$ on average, and later gates cancel
against their adjoints. The circuit term is therefore
$i\,p_\flag\E T/(1-p_\flag)$. Taking imaginary parts in~\eqref{eq:response} and
using $a_*\ge p_\flag/2$ gives
\begin{equation}\label{eq:phase}
                \frac{p_\flag}{1-p_\flag}\real\E T\ \ge\ p_\flag/2-O(\sqrt{p_\flag b\eps}).
\end{equation}

\smallskip
\noindent\textbf{From one order to the other.}
Return to the three pairs in Figure~\ref{fig:records}. Weight a candidate pair of calls
by the product of its two signs. In the switch this product agrees
with the observed parity. In a circuit a final unmatched sign
averages away. For ordinary calls $s$ at $A$ and $t$ at $B$, form
\[
 M_{\first}=\Pi\sum_{s<t}x_s y_t J_s(R)J_t(F) E_{st},
 \qquad M_{\second}= S M_{\first} S .
\]
Write $a_\pi=\E\langle w_\pi|\Sigma M_\pi|w_\pi\rangle$.
By~\eqref{eq:alignment} and Lemma~\ref{lem:adaptive},
\begin{equation}\label{eq:transfer-orders}
  a_{\first}=(1-p_\flag)a_{\second}+O(b^{3/2}\sqrt\eps),
\end{equation}
since $S$ commutes with $\Sigma$. We will show $a_{\first}$ is
large by varying only the gates $V,G$ in order $\first$.

In order $\first$ the rotation at $B$ \emph{can} meet its own sign.
Removing it leaves a test at the input to $B$, one step short of $A$.
This is why we inserted the cancelling gates in~\eqref{eq:rotations}.
Varying $G$ at $B$ reproduces that test, while varying $G^\dagger$
at $A$ gives precisely $T$. Since $G$ does not occur in the final
correction, we can subtract its derivative without changing the output
term in~\eqref{eq:response}. Write $\partial_{G,L}$ for the variation
$G_h\mapsto e^{iz(-1)^h L^{\mathsf T}}G_h$. From the derivative
specified by $M_{\first}$ for $V$, subtract
\[
                \frac{\kappa}{N}\sum_{s,L} x_s J_s(R) D_s(L)\partial_{G,L}.
\]
To verify the cancellation, let $\zeta_t$ denote the insertion of the path-1 projector times $Z_h$ just before $B$ at $t$,
and put
\[
 L_*=\E\sum_{s<t}\langle v_{\first}| Z_{h'}x_s J_s(R)E_{st}|\zeta_t\rangle .
\]
Here we have averaged over the sampling coin at $t$. In the circuit term of~\eqref{eq:response} we get
\begin{center}
\papergrid
\setlength{\tabcolsep}{11pt}
\begin{tabular}{|l|l|c|}
\hline
\gridhead Variation & \ghead{Surviving insertion} & \ghead{Contribution}\\
\hline
Final $V$ & $B$ at $t$, $s<t$ & $i\kappa L_*$\\
\hline
Subtract $G$ & $B$ at $t$, $s<t$ & $-i\kappa L_*$\\
\hline
Subtract $G$ & $A$ at $s$ via $G^\dagger$ & $i\kappa\E T$\\
\hline
\end{tabular}
\end{center}
Indeed, the $V$ derivative at $t$ inserts $iy_t H_{u_t}^{\mathsf T} Z_h$ on the return
path, with $Z_h$ on the input. The two $y_t$'s cancel. The fresh $u_t$ trace gives
$\kappa$ by the calibration after~\eqref{eq:calibration}, and averaging the current coin
restores all $t$. The $G$ derivative here inserts $iL_{v_t}^{\mathsf T} Z_h$,
reconstructing the same middle pair with the opposite coefficient. At $A$ on path 0 the
derivative of $G^\dagger$ at $s$ inserts $-ix_s L_{v_s}Z_h$. The two $x_s$'s cancel, and
the fresh $v_s$ trace gives one. In every other term the last
insertion averages to zero. The cancellation leaves just the desired input correlation,
so~\eqref{eq:response} in order $\first$ gives
\[
           a_{\first}=\kappa\real\E T+O(b^{3/2}\sqrt\eps).
\]
By~\eqref{eq:phase}, $\real\E T\ge (1-p_\flag)(1/2-O(\sqrt{b\eps/p_\flag}))$.
Since $p_\flag=\delta/b^2$, both errors are small for $b^3\eps$ sufficiently
small. Hence~\eqref{eq:transfer-orders} gives $a_{\second}\gtrsim1$.

To finish the proof of Lemma~\ref{lem:backward}, expand $J_s(F)$
in $M_{\second}$ using~\eqref{eq:calibration} and group by $t$.
Each coefficient depends only on earlier samples, the environment
through $t$ and $R$. Later sampling operations cancel against their
adjoints. The sign $y_t$ is fair even after specifying both environment
registers at $t$ and tracing out the return, so the coefficient is
centered. It is independent of $U$. The norm bound for the $U$
variation in Lemma~\ref{lem:adaptive} now gives the claim. For
$\alpha n<b<n$ pad to $n^3$ calls per box. This increases $b$ by
at most $1/\alpha$, completing the proof in all ranges.

We can now compare the two estimates for the same input
correlation. The marks gave $\real\E T\gtrsim1$. Combining
\eqref{eq:backward} on $a_{\second}$ with~\eqref{eq:transfer-orders}
and the formula for $a_{\first}$ gives the second estimate,
which we will use again for separate budgets,
\begin{equation}\label{eq:rotation}
                    |\real\E T|\lesssim b^{3/2}\sqrt\eps .
\end{equation}

\subsection{Completing the lower bound}\label{sec:completion}
Equation~\eqref{eq:goallb} proves the result for sufficiently small
error. Padding to $n^2$ slots lost the distinction between smaller
budgets. To recover it, fix a margin $\mu>0$ and take $\eps\le1/2-\mu$.
Keep $m=q$, let $p=1$ in Appendix~\ref{sec:both}, omit the output
rotations, and take hidden blocks from unitaries of size $n+r$ (retaining $r>0$ unused hidden rows for the integration by parts in Appendix~\ref{app:locations}).
Choose $\eta<1$ near one and $r/n$ a small positive constant so the
ideal score $\eta^2[n/(n+r)]^3$ exceeds $1-2\mu$ by a constant.
The overlap argument still forces $W^-_\pi$ bounded below in some
order. Yet the fresh later half and the weighted reference test give
$W_\pi^-=O(q/n^2)$ in both orders for $q\le c n^2$
(Appendix~\ref{app:fixed}). For all $n\ge n_0(\mu)$, this proves Proposition~\ref{prop:fixed-error} ($\Omega_\mu(n^2)$ calls), covering the remaining errors.

All constructed channels are mixtures of unitaries by Lemma~\ref{lem:mixed-unitary}. It remains to obtain both orders from identical boxes.

\begin{lemma}[Reduction to identical boxes and control $\ket+$]\label{lem:selector}
Given any pair of channels $A,B$ on $\C^{d_0}$, there is a single channel $E$ on $\C^{2d_0}$ (mixed-unitary whenever $A,B$ are) such that one query to $E$ can be simulated by one query to $A$ or $B$ (selected by a qubit input), and $\SW[A,B]$ on any input is recovered from $\SW[E,E]$ with fixed control $\ket+$ by a known encoding and decoding.
\end{lemma}

\begin{proof}
Store the choice of box in a selector qubit. Let $E$ have Kraus operators $\ket1\bra0\otimes A_i$ and $\ket0\bra1\otimes B_j$: on each call, measure the selector, call $A$ on outcome zero or $B$ on outcome one, then flip the selector. If both boxes are mixed-unitary, so is $E$, by dephasing the selector and applying controlled unitaries. Store the desired control in the selector and switch $E$ with itself using physical control $\ket+$. Only mixed Kraus pairs survive. XOR the selector into the physical control. For a fixed $i,j$ the two surviving Kraus operators, with the physical control written first, are then
\[
             \ket0\otimes S_{ij}/\sqrt2,\qquad
             \ket1\otimes S_{ij}/\sqrt2 .
\]
Each pair of selector outcomes specifies which slot used $A$ while preserving both orders in the same $S_{ij}$. Discarding the physical control gives $\SW[A,B]$. Every ordinary query to $E$ costs one call to the selected box, and the encoding and final decoding cannot increase diamond distance.
\end{proof}

Take a power of two $n$ with $12n\le d<24n$. Extend $E$ by the identity
with a random sign on the unused levels. This dephases the two
sectors, so we may measure the sector and make a dummy call on
unused levels. Uniform mixtures suffice by continuity, since repetitions
approximate any weights. Thus for all $d\ge 24n_0(\mu)$ the approximation lower
bound already holds for uniform mixtures of unitaries on the original
$d$ levels. The number of unitaries may grow with $d$ and the required
accuracy. For $2\le d<24n_0(\mu)$ (bounded dimension at fixed $\mu$), zero calls incur error at least $1/2$ by comparing identical boxes
$I$ with identical boxes $U$ satisfying $U^2\ket0=\ket1$, so $q\ge 1$, and Proposition~\ref{prop:qubit} gives $q=\Omega(\eps^{-1/3})=\Omega_\mu(d^2/\eps^{1/3})$. This proves
the lower bounds in Theorem~\ref{thm:simulation-summary}.\qed

\section{Locating two calls by averaging over bases}\label{app:locations}
We now prove that the score in Appendix~\ref{sec:both} forces
the two orders to use common pairs of calls. Averaging against
an entry of a hidden matrix selects a call. If the next average
selects a call to the other box, the two positions can give the
three Bell pairs of Figure~\ref{fig:records}. The score also counts
longer sequences. We must show that their combined contribution
is small.

We will also use this argument at fixed error. Let $X,Y,Z$ be the
upper-left $n\times n$ blocks of independent Haar unitaries of size
$n+r$. For each $M=X,Y,Z$, write $H_M$ for the remaining $r$ rows
of the first $n$ columns and $D_M=H_M^\dagger H_M=I-M^\dagger M$.
In Appendix~\ref{sec:both} we take $r=n$. For fixed margin $\mu>0$ below $1/2$, take
$m=q\le cN$, $p=1$, no terminal rotations and $r=\lceil\rho n\rceil$.
Choose $\eta<1$ and $\rho>0$ with $\eta^2/(1+\rho)^3>1-2\mu$, then
$c$ sufficiently small.
The score~\eqref{eq:cross} obeys
\begin{equation}\label{eq:score}
 \real\E\sum_{a,i,g,j}\bar X_{aj}Y_{gi} f_{ai,gj}
      \ \ge\ p\eta^2 \left(\frac n{n+r}\right)^3-2\eps ,
\end{equation}
since $\E\|M\|_{\rm HS}^2=n^2/(n+r)$. In each setting the right side is $\gtrsim
p\eta^2$, assuming $\eps\le c_0p\eta^2$ in the first and $\eps\le 1/2-\mu$ in the second.
Here and below $n$ is sufficiently large. Constants in the second setting may depend on
$\mu$.

At a tagged call write $P$ for the outward path $0\to1$ and
$C$ for the successful return $1\to0$. In the environment let $I_i$ hold
the input and $O_i$ the fresh half. Thus $(I_i,O_i)$ is $(u_i,v_i)$
on $P$ and $(v_i,u_i)$ on $C$. Each test specifying a tag is zero on all other sectors.
Let $s$ index a call to $A$ and $t$ a call to $B$. The map
$\Gamma_{st}$ selects a return at $s$ and an outward call at $t$,
applies the three normalized Bell bras on
\[
                    (F,O_s),\quad (I_s,O_t),\quad(R,I_t)
\]
and drops both tags. The first subscript names the return
regardless of time order. Thus $\Gamma_{ts}$ has $B$ returning
and $A$ going out. The two maps leave the same registers, so
we can compare the resulting vectors by an inner product.

We need a lower bound on the total squared norm for $s<t$,
when the return comes first. After possibly exchanging the boxes,
we claim there are random contractions $D,E$ (determined by $X,Y,Z$ and independent of the final
rotations) for which
\begin{equation}\label{eq:orderedmass}
             \E\sum_{s<t}\|\Gamma_{st}D_R E_{O_t}\psi_{\second}\|^2
                         \gtrsim p .
\end{equation}
Here the circuit calls $A$ at $s$ before it calls $B$ at $t$, although
the requested order is $\second$. The contractions come from
the Haar averages below. Appendix~\ref{app:weights} introduces
separate weights for repeated inputs and proves
Lemma~\ref{lem:locations}.

\subsection{From a matrix entry to a pair of calls}\label{app:extract}
In~\eqref{eq:score} a factor $\bar X_{aj}$ tests the dependence of
the answer on $X$. We want to turn that factor into a derivative,
since differentiating the circuit selects a call. This is why we
kept $r$ rows of each Haar unitary hidden. Mixing a visible row with
an unused one lets us differentiate the visible entries while leaving
their conjugates alone. Let $\widehat M$ be the full unitary for $M$. For a polynomial $g$ in visible
entries and their conjugates, possibly also involving some hidden rows, and a still
unused hidden row $k$,
\begin{equation}\label{eq:haaribp}
 \E\,\bar M_{aj}g
   =\sum_{l\le n}\E\,\overline{\widehat M}_{kj}\widehat M_{kl}
                         \,\partial_{M_{al}}g .
\end{equation}
Indeed the infinitesimal left translations for
$E_{ak}-E_{ka}$ and $i(E_{ak}+E_{ka})$ each integrate to zero by
Haar invariance. Their complex linear combination acts by $E_{ak}$
on entries and $-E_{ka}$ on conjugates. Apply it to
$\overline{\widehat M}_{kj}g$. The only conjugate it changes is
the displayed one. We average~\eqref{eq:haaribp} over unused rows
at each step.

Label the environment states by $\ket{P:j,v},\ket{C:u,a}$, with the
input index first. Keep both parts of the dilation. The tagged vector has amplitude
$\sqrt{1-\eta}$ and the untagged vector has amplitude $\sqrt\eta$
in an orthogonal sector. Within each path the vectors are orthonormal and independent
of the terminal rotations. Each $U_h$ acts only on the returned
half of a successful $1\to0$ call. Between different paths the
inner products $\langle P|C\rangle$, including both parts, are
\[
 \eta X_{aj}\bar Z_{uv}\quad\text{at } A,\qquad
 \eta Y_{gi}\bar Z_{uv}\quad\text{at } B
\]
between $P:j,v$ and $C:u,a$, and between $P:i,u$ and $C:v,g$, respectively. The reduced
cross block is multilinear in its channel slots and depends polynomially on these
overlaps. A derivative in $X_{al}$ selects the cross block
with input $l$ on the outward side and fresh index $a$ on the
return side. We can realize this derivative on the tagged part of
the \emph{undifferentiated} dilation by inserting, at one $A$ slot,
\[
          h_0\sum_{u,v}\bar Z_{uv}\ket{P:l,v}\bra{C:u,a},
                    \qquad h_0=\frac{\eta}{1-\eta}.
\]
In this insertion the kets stand for the normalized tagged
components only. The circuit supplies a factor $\sqrt{1-\eta}$
on each side of the slot. Dividing
by $1-\eta$ leaves the factor $\eta$ from the overlap. The returning
vector already contains $\sqrt p$. We differentiate the reduced
matrix element, so no derivative of a particular dilation is needed.

We can now follow a single matrix entry through the circuit.
Begin with $\bar X$ in~\eqref{eq:score}. Integrating it by parts
differentiates $f$ in $X$, selecting a call to $A$ and leaving $\bar Z$.
To remove $\bar Z$, apply~\eqref{eq:haaribp} again. This time we
differentiate in $Z$, so we change a position in the reverse
direction. This can happen at $A$ or $B$, leaving $\bar X$ or $\bar Y$.
The latter can close the sequence by differentiating the external
$Y$ in~\eqref{eq:score}. Otherwise we continue, alternating directions.
Each channel slot occurs linearly and can be used only once.

Call a change from $C$ to $P$ forward and the opposite change
reverse. The shortest sequence has one forward change at $A$, one
reverse change at $B$ and a derivative of the external $Y$.
It uses each hidden matrix exactly once, so each row average
inserts $D_M/r$ on the corresponding connection since
$\sum_k\overline{\widehat M}_{kj}\widehat M_{kl}=(D_M)_{jl}$
over hidden rows. In $\Gamma_{ts}$ the call to $A$ at $s$ is
outward, so the middle weight $D_Z$ acts on its fresh half $O_s$.
With the Bell bras normalized, the contribution is
\begin{equation}\label{eq:shortest}
 h_0^2(n/r)^3\real\E\sum_{s,t}
 \big\langle\Gamma_{ts}(D_X)_R(D_Z)_{O_s}\psi_{\first},\,
                \Gamma_{st}(D_Y)_R\psi_{\second}\big\rangle .
\end{equation}
Indeed the first change carries $(D_X)_{jl}$ and the second inserts
$\ket{C:v',g}\bra{P:i',u}$ with $(D_Z)_{vv'}$. Closing gives $(D_Y)_{i'i}$. Thus on the
ket the pairs share $a,u,(i,i')$ and on the bra they share $g,(v',v),(j,l)$, with the
three matrices on the paired indices. In particular $v$ labels
$O_s$ on the bra, and $(D_Z)_{vv'}=\overline{(D_Z)_{v'v}}$ gives
the stated orientation. Normalization of the six Bell vectors contributes $n^3$ and
the three row averages contribute $r^{-3}$. In particular the
\emph{same} indices $s,t$ occur on both sides of the inner product.
Since the directions alternate and closing requires a reverse
change at $B$, every longer sequence has at least four changes.
For these sequences we must exclude previously used rows in
each average.

\subsection{How many Bell pairs can share a register?}\label{app:port}
To show that~\eqref{eq:shortest} accounts for the score, we need
to control sums over all possible positions of each change. Each
position pairs a common register with a different partner. Counting
all partners separately would cost up to $m$ per change. We use
the spectrum of the sum of the Bell projectors, familiar from
port-based teleportation. For a center of dimension $h$ and a list of partners,
let $V_i$ insert a normalized Bell
pair on the center and the missing partner $i$. Write $V=(V_i)_i$ for the operator on
the direct sum, so $VV^\dagger$ is the port sum $\sum_i\Phi_{\rm center,\,i}$. Permuting the remaining sites splits their tensor space into
sectors indexed by Young diagrams. We use only how many sites
can be symmetrized or antisymmetrized in a sector, given by the
first row and column lengths. When these are at most $a$ and $a'$,
respectively,
\begin{equation}\label{eq:portbound}
     \|V\|^2\le1+a/h,\qquad
     \|V^\dagger V-I\|\le\max(a,a')/h .
\end{equation}
Only the row condition is needed for the first inequality. These are the port-based
teleportation eigenvalues~\cite[Lemmas 3.6--3.7]{christandl2021}. Indeed an off-diagonal
block of $V^\dagger V$ moves the missing position with factor $1/h$.
Thus $h(V^\dagger V-I)$ sums the transpositions that move that
position. This is the difference of the transposition sums on all sites and
on the remaining sites. On each Young diagram the sum acts by
the total content, the sum of $j-i$ over its boxes $(i,j)$.
Branching adds just one box, so the difference acts by the
content of that box. Deletion cannot increase the first row, so the
first bound applies to $VV^\dagger$ on the corresponding full-list sectors. For
a fixed completed tag string we may keep just the columns
$V_i$ corresponding to allowed choices of the missing partner.

The fresh half at each selected call limits the first row length
even if the circuit repeats the same input.
On any $a$ specified positions, the subnormalized fresh marginal requiring the tags is
bounded above by $(z/n)^a I$, with $z=p$ for $C$ and $z=1$ for $P$. To see this, trace
the future after the last selected position. The new half in the environment is maximally mixed
independent of earlier registers and the tag has effect at most $zI$ on the input.
Iterate. This argument permits adaptive inputs and does not condition on any future
tags.

The sum of the $a$-site symmetrizers dominates the
projection onto sectors with first row at least $a$. The sum is central and
by branching at least one summand has norm one there. The antisymmetrizers do the same for the first column.
Either exceptional probability is at most
\begin{equation}\label{eq:rows}
   \binom ma\binom{n+a-1}{a}(z/n)^a
      \le \left[\frac{e^2 mz(n+a)}{na^2}\right]^a .
\end{equation}
In the first setting $mp=\delta N$, so the fresh lists for $C,P$
have first rows $O(n),O(m/n)$ respectively, except on mass
$e^{-\Omega(n)}$. Thus the two Bell insertion maps have norms
$O(1)$ and $O(\sqrt b)$. At each box the number of $C$ successes is at most
$2\delta N$ with the same qualification by binomial domination (used in Appendix~\ref{app:lost}). In the second setting
all fresh rows and columns are at most $\beta n$ for any fixed $\beta>0$ by choosing $c$
small enough.

We will also use the joint $(I_i,O_i)$ list on $P$ in the first setting---on the full list at the end of Appendix~\ref{app:sequences} to bound the list norms $W_\pi=O(p)$, and on shorter dyadic intervals in Appendix~\ref{app:lost} to bound the discounting weights. Any fixed
rank-one test on this pair has conditional probability at most $1/n$ because one leg is
fresh. Resolve each symmetrizer into a Haar integral of tensor
powers~\cite[Prop.~6]{harrow2013} and test in chronological order. In an interval of
length $\ell$, the upper bound is now $\binom{\ell}a\binom{N+a-1}a n^{-a}$. Since $m\le
n^3$, the first row is at most
\begin{equation}\label{eq:jointrow}
                      a_\ell=C(\sqrt{n\ell}+n)
\end{equation}
on every dyadic interval, except on exponentially small mass. The intervals are on the
$m$ scheduled positions of the box. Sites with the wrong tag contribute zero. Pad to a
dyadic root of length at most $2m$. The joint projections on nested or disjoint
intervals commute. We use the fresh and joint estimates on the $P$ list separately.
Fixing a completed tag string is only for bounding operator norms.
The probability estimates sum over strings. We never assume a
half stays fresh conditional on later tags. Each
tail bound applies before restricting to the output and absorbs $\exp(O(\log^2 n))$
losses. For the joint list the center has dimension $N$. Thus
$a_{2m}/N=O(\sqrt{m/n^3}+1/n)$, small precisely in the range
where Appendix~\ref{sec:both} extracts both positions at once.
The shorter intervals will control the loss from weighting earlier
calls in~\eqref{eq:dyadic}.

\subsection{Bounding the longer sequences}\label{app:sequences}

We now express one change as a Bell contraction followed by a
Bell insertion. Carry the two indices of the current conjugate
entry in auxiliary registers. Apart from the scalar and
the row filter in~\eqref{eq:haaribp}, the forward changes are
\begin{align*}
 T_{s,A}&=n^{-1}\!\sum_{a,j,u,v}\ket{u,v}\bra{a,j}
             \otimes\ket{P:j,v}\bra{C:u,a}_s ,\\*
 T_{t,B}&=n^{-1}\!\sum_{g,i,u,v}\ket{u,v}\bra{g,i}
             \otimes\ket{P:i,u}\bra{C:v,g}_t .
\end{align*}
For example, $T_{s,A}$ contracts the first auxiliary index $a$
against the fresh half at $s$. It keeps $j$ as the new input index
and $u$ as an auxiliary index, and creates a Bell pair on the two
copies of $v$. The reverse changes are adjoints. Summing over positions
therefore costs at most the product of the two insertion norms
in~\eqref{eq:portbound}.

Two restrictions on these sums remain. First, the score is
multilinear in the channel slots, so a sequence must use distinct
slots. Independently color each slot forward or reverse
with equal probabilities, restrict each change to its color and
double its coefficient. At a given slot the first change flips the tag. To use that
slot again would require the opposite color. A sequence of $j$ distinct slots has probability
$2^{-j}$ of the prescribed colors, which cancels the $j$ doublings.

We will need the operator form of this sum at fixed error. Let
$V_C,V_P$ be direct sums of the two Bell insertion maps over completed
tag strings. Their domains specify the missing position. A forward sum has
the form $V_P U P_f V_C^\dagger$, where $P_f$ selects its color at the missing $C$
position. The partial isometry $U$ relabels that position and the two non-Bell indices
as in the displays for $T_{s,A},T_{t,B}$. Fixing the missing slot and all other tags
determines the old and new strings. A reverse sum has the adjoint form with $P_r=I-P_f$.

Second, within each matrix successive uses of~\eqref{eq:haaribp}
average over hidden rows without replacement. To enforce this restriction in
products of operators, use the same random weight for every
occurrence of a given row. Replace the row sums for $M$ by
products of
\[
                \widetilde D_M=H_M^\dagger\diag(z_k)H_M,
                   \qquad\|\widetilde D_M\|\le2 .
\]
Here the $z_k=2e^{i\theta_k}$ are independent with angle density
$(1+\cos\theta)/(2\pi)$. Their first moment is one and all higher positive moments
vanish. The weights appear without conjugation, so averaging removes
precisely those products that used a row more than once. Before a change involving $M$, apply $I\otimes\widetilde D_M^{\mathsf T}$ to
the auxiliary indices, and multiply by $2h_0 n/(r-j)$ if $j$ rows of $M$ have already
been used. At closure apply the final $Y$ filter with denominator $r-j$ and no slot
factor. To see the cost of closing the sequence, match
the auxiliary indices to the ends of
$f_{ai,gj}$ in~\eqref{eq:score}. The second index $i$ belongs to
the ket and $j$ to the bra. Thus we must rearrange the blocks of
the accumulated operator $T$ by exchanging $i$ and $j$,
\[
       \sum_{g,i,a,j} T_{gi,aj}\ket{g,i}\bra{a,j}
         \ \longmapsto\ \sum_{g,i,a,j} T_{gi,aj}\ket{g,j}\bra{a,i}.
\]
This transposes only the second auxiliary register. Grouping by
that register gives an $n$-by-$n$ block matrix with each block of
norm at most $\|T\|$. The norm grows by at most $n$, which the
last row denominator absorbs.

\smallskip
\noindent\textbf{Truncating the expansion.}
Stop at $L=2\lceil16\log_2 n\rceil$ changes, taking $n$ large
enough that $2(L+1)<r$. For an unclosed sequence of $L$ changes we can afford
the crude bound $n^6$ on the remaining matrix-entry contraction: there are four external indices in
\eqref{eq:score} and two indices of the remaining conjugate entry,
and each entry of a unitary has modulus at most one.
To track the Young-diagram row/column bounds across a chain of $j\le L$ changes, note that each change flips the tag of one slot (adding one site to one fresh list and deleting one from the other). By branching, a single change alters each relevant first row or
column by at most one. Thus, if we start inside the typical sectors of~\eqref{eq:rows} (first row/column below threshold $a_0$), the intermediate state after $s\le L$ changes stays inside sectors of first row/column at most $a_0+s\le a_0+L$. Projecting the initial vectors $\psi_\pi$ onto typical versus exceptional sectors splits every sequence into two parts. On the exceptional part, we bound each sum of changes crudely by $O(m)$ in operator norm; even over $L$ changes this costs at most $n^6(Cm)^L=\exp(O(\log^2 n))$, which is absorbed by the $e^{-\Omega(n)}$ tails in~\eqref{eq:rows}. On the typical sectors in the first setting, adding $L=O(\log n)$ leaves the two insertion norms $O(1)$ and $O(\sqrt b)$ (since $a_0+L=O(n)$ and $O(m/n)$). There are
at most two choices of box per change. Since $\|\psi_\pi\|^2\le p+\eps$,
the total beyond~\eqref{eq:shortest} is at most
\[
 (p+\eps)\left[\sum_{j=4}^{L}(C\eta\sqrt b)^j+
                   n^6(C\eta\sqrt b)^L\right]+e^{-\Omega(n)} .
\]
This is an arbitrarily small fraction of $p\eta^2$ for small $\gamma$ and large $n$,
since $\eta^2 b^2=\gamma^2$.

For fixed error $\eta$ must be close to one, so an individual change
can cost a large constant. We get a small factor instead from each
reverse change followed by a forward one. If the sequence continues, a reverse change leaves $\bar X$
or $\bar Y$, forcing the next change at the same box.
The first auxiliary register
inserts and then extracts a $C$ pair. The intervening filter $D'$
acts only on the second register, a spectator for $V_C$. Thus the middle factor is
\[
 P_f V_C^\dagger(I\otimes D')V_C P_r
       =(I\otimes D')P_f(V_C^\dagger V_C-I)P_r .
\]
The two colors are disjoint, so $P_fP_r=0$ kills the identity
term. The Gram difference has norm at most $\beta+L/n\le2\beta$
by~\eqref{eq:portbound} on the allowed sectors. A sequence of $2l$ changes contains
$l-1$ such disjoint transitions. All longer terms therefore cost at most $\sum_{l\ge2}
C_{\eta,\rho}^l\beta^{l-1}+o(1)$, including the open remainder since $n^6
C_{\eta,\rho}^{L/2}\beta^{L/2-1}=o(1)$ for small $\beta$. Choose $\beta$ then $c$.

In both ranges the longer sequences account for less than half
the required score. Dividing by the prefactor in~\eqref{eq:shortest}
leaves a sum of overlaps $\gtrsim p$. To apply Cauchy--Schwarz we
also need an upper bound on each of the two sums of squared norms.
Both are $O(p)$. In the first setting fix the return position, move any
middle filter across its Bell bra to the common center by transposition, and
apply~\eqref{eq:portbound} to the joint outward list using~\eqref{eq:jointrow}. Then sum
over the return list by its fresh bound. In the second setting simply drop the reference
test and use the two bounds on fresh halves. Each pair puts the
return before the outward call on one side. Split the sum according
to which side this is. Cauchy--Schwarz over positions and hidden
parameters selects one order for the whole ensemble and
gives~\eqref{eq:orderedmass}, with
$(D,E)$ equal to $(D_Y,I)$ or $(D_X,D_Z)$.

\subsection{The fixed-error bound}\label{app:fixed}
We now prove the fixed-error bound stated in Section~\ref{sec:lower} (Proposition~\ref{prop:fixed-error}) for sufficiently large $n\ge n_0(\mu)$. At fixed error $\eps\le 1/2-\mu$ we are done once the total squared overlap
in~\eqref{eq:orderedmass} is $O(q/N)$, since the score~\eqref{eq:score} already
forces a constant lower bound on this quantity. At
the later outward call the fresh $O_t$ passes the middle Bell test
with probability $1/N$.
To use this for all earlier returns, discount repetitions on the
reference leg. Let $L_t=\Phi_{R I_t}$ on
tagged outward $B$ positions and $K_t=(I+\sum_{i<t}L_i)^{-1}$. By~\eqref{eq:resolvent}
and Bell contraction,
\[
 \sum_t K_t L_t K_t\preceq 2I,\qquad
 L_t(I-K_t)^2 L_t\preceq \sum_{i<t}L_t L_i L_t\preceq (q/N)L_t .
\]
Insert $K_t+(I-K_t)$ to the left of $D_R$ in~\eqref{eq:orderedmass}. For the second
part, $\|(I-K_t)L_t(I-K_t)\|=\|L_t(I-K_t)^2 L_t\|\le q/N$ since
these products have the same nonzero eigenvalues. Replace the reference
test by $(q/N)I$ and use the two fresh bounds. For the first part drop the final-output Bell test and output
restrictions by positivity. Trace out the later operations. At $t$ the fresh half $O_t$ reduces
the filtered middle test to at most $I/N$. There are at most $q$ earlier $s$ and the
remaining reference tests sum to at most $2I$. Both parts have squared norm $O(q/N)$,
contradicting~\eqref{eq:orderedmass} for sufficiently small $c$. This proves the
fixed-error assertion in Appendix~\ref{sec:completion}.

\section{Discounting repeated inputs}\label{app:weights}

Appendix~\ref{app:locations} found a sum of squared overlaps
$\gtrsim p$ on pairs with the return first. At fixed error the
$O(m/n^2)$ upper bound on this sum was enough. For $m\ge n^2$ we
need the derivative argument of Section~\ref{sec:causal}. It requires
small norms even on inputs the circuit sends many times. We will
first limit the weight of these inputs while retaining the lower
bound on the sum. Only then will we center the tests and estimate
the derivative, proving Lemma~\ref{lem:locations}.

Write $Q_s=\Phi_{F O_s}$, $P_{st}=\Phi_{I_s O_t}$ and $L_t=\Phi_{R I_t}$. The indices
$i,s$ select tagged returns at $A$ and $j,t$ select tagged outward calls at $B$.
Every test requires these tags. There are $m=bN$ calls to
$B$ but only $O(N)$ successful returns at $A$ with high probability.
For each fixed $t$ we can limit the sum of middle tests on the
shorter list to $O(1)$. On the longer list we need a bound of
$O(b)$ for the sum of reference tests. Following~\eqref{eq:resolvent},
use strengths $\lambda$ and $\lambda/b$, respectively, with $\lambda>0$
small. Set
\begin{align}
 B_t&=D_R^\dagger K_t L_t K_t D_R,
 &K_t&=\left(I+\frac{\lambda}{b}\sum_{j<t}L_j\right)^{-1},\label{eq:weightsB}\\
 E_{st}&=E_{O_t}^\dagger R_s P_{st} R_s E_{O_t},
 &R_s&=\left[\left(I+\lambda\sum_{i<s}\Phi_{Y I_i}\right)^{-1}\right]^{T_Y}_{Y\to I_s}.
 \label{eq:weightsE}
\end{align}
Here $D,E$ are the contractions in~\eqref{eq:orderedmass}.
The middle test needs a weight at $s$ that works for every
later $t$. Its natural center $O_t$ is still in the future.
We therefore form the inverse on an auxiliary center $Y$ and
move it across the Bell pair to $I_s$ by partial transposition.
The result $R_s$ depends only on return inputs through $s$.
This common choice will let us compare all the partial sums of
derivatives with a single final vector in~\eqref{eq:prefix}.

At fixed tags, $Q_s$ uses $F$ and
$O_s$, $B_t$ uses $R$ and outward inputs, and $E_{st}$ uses
$O_t$ and return inputs. The three tests therefore commute. We first show that
\begin{equation}\label{eq:retained}
       \E\sum_{s<t}\ej{Q_s B_t E_{st}}_{\psi_{\second}}\gtrsim p ,
       \qquad \ej{M}_z=\langle z|M|z\rangle .
\end{equation}
This is the weighted version of~\eqref{eq:orderedmass}.

\subsection{Bell pairs with weights}\label{app:symbols}
A partial transpose can have large norm and can even destroy positivity.
The particular inverse in~\eqref{eq:weightsE} avoids both problems.
In dimension $n$ write $S=\sum_i\Phi_{Y i}$ and $K=(I+\theta S)^{-1}$. On a new pair
$\Phi_{Y j}$ we have $K\Phi_{Y j}K=R'\Phi_{Y j}R'$ where $R'=K^{T_Y}_{Y\to j}$. In fact
\begin{equation}\label{eq:transfer}
 K^{T_Y}=(I+\theta\av_Y K)[I+\theta(I+S^{T_Y})]^{-1},
 \qquad 0\preceq K^{T_Y}\preceq (1+\theta)I .
\end{equation}
To check this, write the operators in blocks on $Y$. Then $X_{ij}=n S_{ij}=\sum_{\rm
old}\ket i\bra j$. Invariance under $\bar U$ on $Y$ and $U$ on the partners gives
$[X_{ij},K_{ab}]=\delta_{ja} K_{ib}-\delta_{ib} K_{aj}$
by differentiation. Thus $(SK)^{T_Y}=K^{T_Y} S^{T_Y}+K^{T_Y}-\av_Y K$. Transpose
$K+\theta SK=I$ to get the identity in~\eqref{eq:transfer}.
By the content rule in Appendix~\ref{app:port}, the sum of
transpositions $n S^{T_Y}$ is at least $1-n$ because a column has
at most $n$ boxes. The inverse factor is therefore a positive
contraction. The two positive factors commute because their product
is Hermitian, giving both inequalities.

A weight can be small in a few directions and still preserve
most of a Bell pair, since a single leg is maximally mixed.
We need the corresponding estimate for a sum over partners.
Let $V=(V_t)_t$ insert the two Bell pairs with center $(R,I_s)$
at partners $(I_t,O_t)$, as in Appendix~\ref{app:port} with
dimension $N$. For any positive matrix $X$
on one center leg, on remaining-site sectors of first row at most $a$,
\begin{equation}\label{eq:leg}
             V^\dagger X V\preceq
                        \big(\av X+a\|X\|/N\big) I .
\end{equation}
First suppose $X$ projects onto a space of dimension $r$. Split
the partners according to membership in its conjugate subspace
on that leg. In each completed string the missing site must belong
to that subspace and the insertion has norm $\sqrt{r/n}$. The remaining
members still have first row at most $a$, by branching and since
their common projection commutes with permutations. Applying
\eqref{eq:portbound} in dimension $rn$ gives $(r/n)(1+a/(rn))=
r/n+a/N$. Integrate the spectral projections of $X$ to get~\eqref{eq:leg}.

\subsection{Replacing earlier inputs by a classical parameter}\label{app:gaussian-moments}

The weight in~\eqref{eq:leg} may also act on a list of earlier inputs.
A norm bound on that list would lose the saving from the normalized
trace. Instead we will express the weight, up to a small error, as
an average of matrices on the center alone. We can then apply
\eqref{eq:leg} to each matrix separately. Here and in
Appendix~\ref{app:sampling} we use the resolution of the identity on
the symmetric subspace~\cite{harrow2013}. To prove an operator bound,
evaluate it on an arbitrary state, including any other registers. Fix
the list of $k$ earlier wires of dimension $h$ used in a single
weight. The sum of Bell tests defining that weight is invariant
under permutations of this list, so we may average the state
over these permutations. In the Schur decomposition the result is
block diagonal in the Schur label. Within each block the permutation
factor is maximally mixed and independent of all other registers.
We can therefore copy the label to a second list, purify the
permutation factor with its conjugate there and put the new
unitary factor in a fixed state. The resulting $k$ pairs are
symmetric under simultaneous permutations. Tracing out the new
list recovers the averaged state, including its correlations
with the other registers. Our tests act only on the original legs.

View a standard complex Gaussian $h\times h$ matrix $g$ as a vector, with
$\E|g_{ij}|^2=1$. In this calculation write $q(g)=g^{\otimes k}/\sqrt{k!}$
and put $Y(g)=gg^\dagger/h$. We average a scalar or matrix
function $f$ against the Gaussian law $\mu$ by setting
\[
          \T(f)=\int f(g)\otimes\proj{q(g)}\,d\mu(g).
\]
Taking $f=1$ gives the identity on the symmetric space.
Write $Y=Y(g)$ in this calculation and let $S$ be the sum of
Bell tests between the first legs and an extra $h$-dimensional
center. We will use the first row of the table for $R_s$
via~\eqref{eq:transfer} and the second for $K_t$
in~\eqref{eq:weightsB}.
\begin{equation}\label{eq:moments}
\begin{array}{c|cc}
 L & \T(L)& \T(L^2)-\T(L)^2\\ \hline
 Y & I+S^{T_{\rm center}}& \T(Y)\\
 Y^{\mathsf T}& I+S & (1+k/h^2)I .
\end{array}
\end{equation}
To check the table, label the $h^2$ modes of the symmetric
space by $(i,\alpha)$, the two indices of $g$. Write
$a_{i\alpha}$ for the annihilation operator of that mode. In the
occupation basis the coordinate of $q(g)$ with counts $m_{i\alpha}$
is $\prod_{i,\alpha}g_{i\alpha}^{m_{i\alpha}}/\sqrt{m_{i\alpha}!}$.
Since $\E z^r\bar z^s=\mathbf1_{r=s}\,r!$ for a standard complex
Gaussian $z$, we can integrate each monomial with equally many
factors of $g$ and $\bar g$ by replacing $g$ by annihilation
operators on the left and $\bar g$ by creation operators on the
right. For example,
\[
 \T(Y)_{ij}=\frac1h\sum_\alpha a_{i\alpha}a^\dagger_{j\alpha}
 =\delta_{ij}I+\frac1h\sum_\alpha a^\dagger_{j\alpha}a_{i\alpha}.
\]
The last sum replaces $i$ by $j$ on one first leg at a time,
which gives the transposed Bell sum in the first row.

The difference in the last column comes from moving one creation
operator past one annihilation operator. For $Y$ this gives
\[
 [\T(Y^2)-\T(Y)^2]_{ij}
 =\frac1{h^2}\sum_{\ell,\alpha,\beta}
 a_{i\alpha}[a_{\ell\beta},a^\dagger_{\ell\alpha}]a^\dagger_{j\beta}
 =\T(Y)_{ij}.
\]
For $Y^{\mathsf T}$ the commutator is instead
$[a_{j\beta},a^\dagger_{i\alpha}]=\delta_{ij}\delta_{\alpha\beta}I$.
It leaves $\delta_{ij}h^{-2}\sum_{\ell,\alpha}
a_{\ell\alpha}a^\dagger_{\ell\alpha}$. The sum counts the $k$
particles plus one per mode, giving the second row.

In both rows the last column bounds the cost of taking the
inverse before applying $\T$. If $H\succeq I/2$ pointwise and $A=\T(H)$, then
\begin{equation}\label{eq:invcompression}
 0\preceq \T(H^{-1})-A^{-1}\preceq
  2A^{-1}\big(\T(H^2)-A^2\big)A^{-1} .
\end{equation}
Indeed, writing $\T(f)=W^\dagger f W$ for the analysis isometry $W$, the difference on
the left is the squared modulus of $H^{-1/2}(HW-WA)A^{-1}$.

\subsection{How much weight is lost?}\label{app:lost}
Fix $s$ and the tags. Let $V_t$ insert the two pairs at $t$ as
in~\eqref{eq:leg}. We will compare the list of vectors
in~\eqref{eq:orderedmass} with its weighted version in~\eqref{eq:retained}.
Moving $E$ across the middle Bell bra and suppressing the common
$Q_s$, the difference at $t$ is
\begin{equation}\label{eq:splitweights}
 V_t^\dagger E_{I_s}^{\mathsf T}(I-R_s)D_R\psi_{\second}
  + V_t^\dagger(I-K_t)E_{I_s}^{\mathsf T} R_s D_R\psi_{\second}.
\end{equation}
It is enough to bound the operator norm of each difference summed
in squares over $t$ by a small constant, since the $Q_s$ themselves
sum to a bounded operator on the typical sectors. We use the first-row
bounds of Appendix~\ref{app:port}. Deletion preserves these bounds
on the remaining sites, and the weights applied before each estimate
act outside the interval tested. All operator norms in this argument restrict the input to the
stated sectors. The exceptional mass is exponentially small and
all costs below are polynomial.

In the first term $R_s$ is common to every $t$. We can therefore use
the one-leg estimate on the whole list at once. On the $k\le 2\delta N$ earlier $A$ inputs take $H=I+\lambda Y(g)$. By~\eqref{eq:transfer}
and~\eqref{eq:moments}, $R_s$ differs from $\T(H)^{-1}$ by at most $\lambda$. The
correction in~\eqref{eq:invcompression} is $O(\lambda)$ since $\lambda^2\T(Y)$ is
sandwiched by two copies of $(I+\lambda\T(Y))^{-1}$. In fact $2\lambda^2 x/(1+\lambda
x)^2\le\lambda/2$ for $x\ge0$. Thus
\[
           (I-R_s)^2\preceq C\lambda I+2\T(I-H^{-1}).
\]
The matrix $E^{\mathsf T}(I-H^{-1})\bar E$ is a positive contraction. Its normalized
trace after compression is at most $\lambda(1+k/N)$, since $I-H^{-1}\preceq\lambda Y(g)$.
Apply~\eqref{eq:leg} pointwise and compress. Using~\eqref{eq:jointrow} on the whole $B$
list gives
\[
      \|V^\dagger E_{I_s}^{\mathsf T}(I-R_s)\|^2
                \lesssim\lambda+a_{2m}/N .
\]

For the second term in~\eqref{eq:splitweights} the inverse $K_t$
changes with $t$. We can still use one estimate on a whole
interval. Split the $B$ list repeatedly in half. Each position
$t$ has a prefix consisting of the left siblings $J$ on its
path down this tree. Write $\Delta_J$ for the decrease of the
inverse through $J$. Then $I-K_t=\sum_J\Delta_J$, and the same
$\Delta_J$ occurs at every position in the right sibling of $J$.
For $V=(V_t)_{t}$ on that right sibling of length $\ell$,
let $G$ project onto the sectors in which
the remaining sites have first row at most $a_\ell$. For $\theta=\lambda/b$, we prove two bounds (the crude $\ell/N$ bound controls short intervals so that splitting the dyadic sum at $\ell=\theta N$ avoids a $\log N$ factor):
\begin{equation}\label{eq:dyadic}
 \|G V^\dagger\Delta_J V G\|\lesssim
  \lambda\ell/m+\min\{\ell/N,\theta+(a_\ell+1)/N\}=:d_\ell .
\end{equation}
View $V^\dagger\Delta_J V$ as an $\ell\times\ell$ block matrix with $(t,t')$ block $V_t^\dagger\Delta_J V_{t'}$. First, $\Delta_J\preceq\theta K_{\rm old}(\sum_{j\in J} L_j)K_{\rm old}$, where $K_{\rm
old}$ is the inverse just before $J$. Each term between the inverses has weighted
normalized center trace at most $(1+\theta)^2/N$ by~\eqref{eq:transfer}, so every diagonal block $V_t^\dagger\Delta_J V_t$ has norm $O(\lambda\ell/m)$ (since $\theta/N=\lambda/m$). For an off-diagonal block ($t\ne t'$), contracting the two Bell pairs on the common center $R$ yields a wire relabeling times the partial transpose $\Delta_J^{T_R}$ divided by $N$. Applying~\eqref{eq:transfer} to both inverses in $\Delta_J=K_{\rm old}-K_{\rm new}$ gives $\|\Delta_J^{T_R}\|\le 2(1+\theta)$, so each of the $\ell-1$ off-diagonal blocks in a row has norm $O(1/N)$; summing row block norms gives the first bound $O(\lambda\ell/m+\ell/N)$.

Summing block norms is cheap for short intervals. For long ones the loss $\ell/N$ can be large, so we
return to~\eqref{eq:leg}. Apply the Gaussian representation of
Appendix~\ref{app:gaussian-moments} independently to the prefix
before $J$ and to $J$. Denote the resulting matrices by $Y_1,Y_2$
and the joint compression by $\T$. Put
$H_i=I+\theta\sum_{j=1}^i(Y_j^{\mathsf T}-I)$ for $i=1,2$.
The second row of~\eqref{eq:moments} gives
\[
 \T(H_1)=K_{\rm old}^{-1},\qquad
 \T(H_2)=K_{\rm old}^{-1}+\theta\sum_{j\in J} L_j .
\]
Thus $\Delta_J=\T(H_1)^{-1}-\T(H_2)^{-1}$. If the lists have lengths $k_1,k_2$,
the mixed terms cancel by independence. Hence~\eqref{eq:moments} gives
\[
 \T(H_i^2)-\T(H_i)^2
   =\theta^2\left(i+\sum_{j=1}^i k_j/N\right)I
   \preceq \theta^2(2+b)I ,
\]
since $k_1+k_2\le m=bN$. Both $H_i\succeq I/2$ (since $\theta=\lambda/b$ is small), so by
\eqref{eq:invcompression} replacing $\T(H_i)^{-1}$ by
$\T(H_i^{-1})$ costs $O(\theta^2(1+b))=O(\theta)$. Since $Y_2^{\mathsf T}\succeq 0$, we have $H_1\preceq H_2+\theta I$; because $H_2\succeq I/2$, operator monotonicity of inversion gives $H_1^{-1}\succeq (H_2+\theta I)^{-1}=H_2^{-1}-\theta H_2^{-1}(H_2+\theta I)^{-1}\succeq H_2^{-1}-4\theta I$. Thus $M:=H_1^{-1}-H_2^{-1}+4\theta I$
is positive and bounded ($0\preceq M\preceq (2+4\theta)I$), and $\Delta_J\preceq \T(M)+O(\theta)I$.
Its compressed normalized center trace $\av_R\T(M)=\av_R(\T(H_1^{-1})-\T(H_2^{-1}))+4\theta I$ differs from $\av_R\Delta_J+4\theta I$ by $O(\theta)$, and is therefore $O(\lambda\ell/m+\theta)$ by the diagonal estimate above.
Applying~\eqref{eq:leg} pointwise to $M$ and compressing (using $GV^\dagger VG\preceq(1+a_\ell/N)G$ for the $O(\theta)I$ error) gives~\eqref{eq:dyadic}.

To combine the scales, let $x$ lie in the allowed sectors of the
full right sibling. Since $\Delta_J$ acts outside that sibling,
deletion gives $V^\dagger\Delta_J x=G V^\dagger\Delta_J x$.
Hence
\[
 \|V^\dagger\Delta_J x\|^2\le
     \|G V^\dagger\Delta_J V G\|\,\ej{\Delta_J}_x
     \lesssim d_\ell\ej{\Delta_J}_x .
\]
At each depth the intervals $J$ are disjoint. Their decreases sum
to at most $I$, so the norm at this depth is $O(\sqrt{d_\ell})$. Summing over scales and splitting the minimum at $\ell=\theta N$
gives
\[
 \sum_{\ell\ {\rm dyadic}}\sqrt{d_\ell}
 \lesssim\sqrt\lambda+\sqrt{\lambda/b}\log(2b^2/\lambda)
              +(m/n^3)^{1/4}+n^{-1/2}\log n .
\]
Indeed, the short intervals contribute a geometric sum ending
at $\sqrt\theta$. On longer intervals $\sqrt\theta$ occurs at
most $O(\log(2b^2/\lambda))$ times. From~\eqref{eq:jointrow} we have
$\sqrt{a_\ell/N}\lesssim(\ell/n^3)^{1/4}+n^{-1/2}$, which gives
the last two terms. The total is uniformly small for small
$\lambda$, then small $\alpha$ and large $n$. Apply
the two estimates to~\eqref{eq:splitweights}. Since
$\E\sum_s\|Q_s\psi_{\second}\|^2=O(p)$ by~\eqref{eq:portbound}, the triangle inequality
in the direct sum over pairs proves~\eqref{eq:retained}.

\subsection{The mean and the derivative}\label{app:derivlow}

To obtain the mean in Lemma~\ref{lem:locations} we still have to
center the two fresh halves. By~\eqref{eq:resolvent} and Bell transfer, $\sum_t B_t\lesssim_\lambda b I$ and
$\sum_{s<t}E_{st}\lesssim_\lambda I$ for each $t$. The latter also holds after
normalized partial trace, with $\av_{O_t} E_{st}=R_s(EE^\dagger)^{\mathsf
T}_{I_s}R_s/N\preceq R_s^2/N$. In~\eqref{eq:retained} drop the correct-control
constraint by positivity but retain $\Pi$, whose mass is at most $p+\eps$. Subtracting
$I/N$ from $Q_s$ costs $O_\lambda((p+\eps)b/N)$. Subtracting $\av_{O_t}E_{st}$ costs the
same up to exponentially small tails by~\eqref{eq:transfer} and the fresh $O_s$ bound.
Both costs are $o(p)$. This proves the mean estimate.

To bound the derivative we will need the operator inequality
$\sum_t B_t^2\lesssim_\lambda bI$. Each $B_t$ acts on a different partial sum of derivatives.
Since the weight uses only earlier inputs, we can extend each sum
to the same final vector before applying the inequality. Write $z(t)$ for a vector propagated through time $t$ by the circuit, possibly with
additional centered increments as in Section~\ref{sec:causal}. If $D_t$ acts only on
references and environments through $t$, then
\begin{equation}\label{eq:prefix}
                    \|D_t z(t)\|_2^2\le \|D_t z({\rm end})\|_2^2 .
\end{equation}
Indeed all later increments are orthogonal to the propagated past even after applying
$D_t$. At the last slot move $D_t^\dagger D_t$ through the normal isometry and use
centering. This works for direct sums of vectors. It would fail for a test on the
circuit output.

We first apply this observation to the coefficients of the derivative.
Write $v=v_{\second}$ and $w=w_{\second}$. Before the return projection the coefficient
of $H_F$ in $M$ is
\[
 B_H=N^{-1}\sum_{s<t}H_{O_s}^{\mathsf T}B_t(E_{st}-\av_{O_t}E_{st}).
\]
The fresh half $O_t$ centers each increment, so different $t$
give separate squares. \emph{Within each square} we can replace
$O_t$ by the same auxiliary register $Y$ in a fixed purification
of $I/n$. Indeed, tracing out the output partner leaves $O_t$
independent of $I_t$, $R$ and the past, the registers used by
$B_t$. Put
\[
 D_s=E_Y^\dagger R_s\Phi_{I_s Y}R_s E_Y,\quad
 W_s=D_s-\av_Y D_s,\quad A_s=D_s+\av_Y D_s,\quad
 L_H(t)=\sum_{s<t}H_{O_s}^{\mathsf T} W_s .
\]
Then $\pm W_s\preceq A_s$, $\sum_s A_s\lesssim_\lambda I$ and
$\av_Y(A_s+W_s^2)\lesssim_\lambda I/N$. In particular $\|L_H(t)\|=O_\lambda(1)$. Its
increments on a history are centered by $O_s$. By~\eqref{eq:prefix}, with final sum
$L_H$,
\[
 N^2\|B_H v\|_2^2=\sum_t\|B_t L_H(t)v(t)\|_2^2
          \le\sum_t\|B_t L_H v\|_2^2\lesssim_\lambda b .
\]
The bound holds on every prefix. Each of the $N-1$ coefficients
therefore contributes $O_\lambda(\sqrt b/N)$ in norm. Summing over
$H$ gives $\|M w\|_2=O_\lambda(\sqrt b)$.

We next bound $\|\D v\|_2$ by distinguishing where the
$A$ rotation is differentiated. If its position $i$ is later
than $t$, the coefficient is already present when the derivative
acts. We can use the prefix bound directly. For
the full slot isometry $T_i$, its derivatives satisfy
\[
 T_i^\dagger T'_{i,H}=0,\qquad
 (T'_{i,H})^\dagger T'_{i,G}=p\,\delta_{HG}\proj1_{\rm path} .
\]
Indeed the returned paths are orthogonal and the successful data are maximally mixed
before rotation, including on the untagged alternative. In particular $\|\partial_H
v(t)\|_2^2\le mp$ on any prefix. The total squared cost is $O_\lambda(mpN
b/N^2)=O_\lambda(b)$.

If $i<t$ the differentiated call can interact with the test at $s$.
The cases $s<i$ and $i<s$ still have a centered last insertion.
We treat $i=s$ separately.
Split the last positions $t$ into squares as above. Before the $B_t$ test we
need to bound $N^{-1}\sum_H L_H(t)\partial_H v(t)$. For $s<i$ the derivative acts on a
bounded $L_H$ prefix, costing $O_\lambda(p/N)$ squared per $i$. For $i<s$ trace first
$O_s$ to separate the Paulis and then $Y$ to use $\av_Y W_s^2\lesssim_\lambda I/N$. The
squared cost per $s$ is at most
\[
             C_\lambda p N^{-3}\sum_H\|\partial_H v(s^-)\|_2^2
                \le C_\lambda p^2m/N^2 .
\]
Both strict orders have centered increments at the later of $i,s$.
Thus~\eqref{eq:prefix} and $\sum_t B_t^2\lesssim_\lambda b I$ give total squared cost
$O_\lambda(b)$ since $mp=\delta N$.

When $i=s$ the two Paulis cancel, so we lose centering at $s$.
Here we use $\sum_s A_s\lesssim_\lambda I$ in place of orthogonality. Write $\chi_s$ for the selected success with $Z_h$ on the
input, propagated to the end. Up to a scalar of modulus at most one the remaining
squared cost is
\[
 \sum_t\Big\|B_t\sum_{s<t} W_s\chi_s\Big\|_2^2
 \lesssim_\lambda\sum_t\sum_{s<t}\E\ej{B_t^2 A_s}_{\chi_s}
 \lesssim_\lambda (b/N)\sum_s\|\chi_s\|_2^2\lesssim b .
\]
For the first inequality factor $W_s$ through $A_s^{1/2}$ on each side and use
Cauchy--Schwarz. For the second, the two weights commute and we can trace $Y$. Finally
$\|\chi_s\|_2^2\le p$ and $mp=\delta N$. Thus even the coincident
terms have the required $O(\sqrt b)$ norm. We can fix $\delta,\gamma,\lambda,\alpha,c_0$ in this order, then
take $n$ large. This proves Lemma~\ref{lem:locations}.

\smallskip
\noindent\textbf{Unequal list lengths (for Appendix~\ref{app:separate}).}
The entire proof above separates the return list (using $\lambda$ in $R_s$, with at most $2\delta N$ successes) from the outward list (using $\theta=\lambda/y$ in $K_t$, padded to length $O(yN)$ with $y\le\alpha n$). Specifically, if the outward list has length at most $O(yN)$ and the per-slot return success probabilities sum to at most $\delta N$, the same retention estimate~\eqref{eq:retained} (using only the active-list length bound and $\le 2\delta N$ returns) and the same derivative norm bound $O(\sqrt y)$ hold verbatim once all activation strings are restored before centering.\qed

\section{Following a marked input}\label{app:sampling}

We prove Lemma~\ref{lem:adaptive} in the regime $b=m/n^2\ge n$ (for $n$ sufficiently large),
with marking probability $p_\flag=\delta/b^2$. The comparison in
Appendix~\ref{sec:follow} works only if we assign the same weight
to a marked call and to the call that would have continued.
We therefore choose the weight using a sample of \emph{earlier}
calls. It must preserve the correlation at a mark while suppressing
directions the simulator uses repeatedly.

The first three subsections construct these weights and bound the
error in reading a mark. The rest of the proof concerns the comparison
of orders. The two signed sums over calls together cost $O(b)$ in
norm. Differentiating a rotation would ordinarily add a factor of
$\sqrt m=n\sqrt b$. To save the factor $n$ we average over the
rotation directions together. This creates correlations in the
signed sums. Controlling them is the main task of
Appendix~\ref{app:reserve}.

\subsection{Estimating the input frequencies}\label{app:record}
Fix the earlier history and set the mark bias $\tau$ to zero.
Trace out the systems returned by an ordinary call
in~\eqref{eq:rotations}.
Its environment pair $(u,v)$ has subnormalized state
\begin{equation}\label{eq:conditional}
                          \rho\otimes I/n+I/n\otimes\sigma ,
\end{equation}
independent of the new sign. For fixed sign, distinct paths or
incoming bits give orthogonal output labels. Here $\rho,\sigma$ are
the inputs on paths 0 and 1, including any untouched systems.
At $A$, $\rho$ includes the probability $1-p_\flag$ of avoiding a mark.
At $B$, $\sigma$ includes the rotation $G_h$. Thus one half of the record carries an input, and the other
is fresh. Which half is fresh depends on the path.

The proof estimates how often the input points in each direction,
using some of the private registers and reserving the others
for Bell tests. The simulator sees none of these registers.
At each ordinary call the proof tosses a fair coin. On heads,
measure $u,v$ separately. For each register use
the measurement with effects $n\proj g\,dg$, where $g$ is a
Haar unit vector. Record $X_g=(n+1)\proj g-I$. Its mean is
the state of that register. On tails, leave them untouched.
We call the classical choices and outcomes the \emph{sample}.

For $u$ we keep separate lists for $A$ and $B$. Why do we
pool the $v$ registers? In $M_{\first}$ the call to $A$ at $s$ precedes the call
to $B$ at $t$. But the derivative of $G$ in
Appendix~\ref{sec:follow} sums over \emph{all} $B$ calls.
When $t<s$, the weight at $s$ must limit matches to the
entire list of earlier unweighted $B$ inputs
(see~\eqref{eq:uncorrected} and Appendix~\ref{app:remaining}).
A single list provides this control. We conjugate the estimates
at $B$ because a Bell test pairs conjugate directions.

For each list let $S_i$ sum its estimates strictly before $i$.
We compare its eigenvalues with the uniform count $T_0=m/n=bn$.
For a small constant $\lambda>0$ put
\[
             a=\lambda/T_0,\qquad C_i=(I+a S_i)^{-1}.
\]
A large eigenvalue of $S_i$ suppresses the corresponding direction.
Set $C_i=I$ if $I+a S_i\not\succeq I/2$ to keep the inverse bounded
on every sample.

When a derivative and a test meet at one call, the cancellation
in Appendix~\ref{sec:follow} requires the normalizations
in~\eqref{eq:calibration}. Take
\begin{equation}\label{eq:maps}
 \begin{split}
 \mathcal U_i(M)&=c_i C_i^u M C_i^u,\qquad
      c_i=\frac{\kappa}{(\av C_i^u)^2-\av((C_i^u)^2)/N},\\
 D_s(L)&=R_s L R_s,\qquad R_s=C_s^v/\av C_s^v .
 \end{split}
\end{equation}
Indeed, Pauli averaging sends $C$ to $(\av C)I$. Omitting the
identity Pauli subtracts the term $\av(C^2)/N$ from $(\av C)^2$
in the first normalization. Each shadow estimate $X_g$ has unnormalized trace $\Tr X_g=1$, hence normalized trace $\av X_g=1/n$. Even on the pooled $v$-list (at most $2m$ calls), $\av S_i\le 2m/n=2T_0$, so
$\av C_i=\av[(I+aS_i)^{-1}]\ge(1+a\av S_i)^{-1}\ge(1+2\lambda)^{-1}$ by Jensen's inequality (and $\av C_i=1$ trivially on reset samples). Since
$\|C_i\|\le2$, both maps are bounded for sufficiently large $n$. The tests are
\[
 J_i(D)=c_i C_i^u(\Phi_{D u_i}-I/N)C_i^u,\qquad
 E_{st}=R_s\Phi_{v_s v_t}R_s .
\]
For positive bounds we use $J_i^+(D)$, obtained by replacing
$\Phi_{D u_i}-I/N$ with $\Phi_{D u_i}+I/N$. Each term includes
the specified restriction to ordinary or marked calls.

All tests in a product must use the same sample. Write $\mathcal W$
for the measurement isometry and $o_i$ for the indicator of an
unsampled ordinary call. Thus~\eqref{eq:Tinput} means $\sum_s\langle\mathcal
W v_{\first}|2o_s Z_{h'}J_s(R)|\mathcal W\chi_s\rangle$. For example, the operator for order $\first$ is
\[
 M_{\first}=\Pi\mathcal W^\dagger
   \Big(\sum_{s<t}4o_s o_t x_s y_t J_s(R)J_t(F)E_{st}\Big)\mathcal W .
\]
Here $s$ indexes calls to $A$ and $t$ calls to $B$. Each
unsampled ordinary position carries weight two and a mark
weight one. For a norm upper bound we can drop the final
$\mathcal W^\dagger$. The measurement itself is independent of
the unknown gates, even though its outcome probabilities need
not be.

To bound the sum of positive tests we will turn weights into
counts. Apply $C_i/2$ as the success Kraus operator of a further
measurement in the proof. Keep the register on success. An extra coin
implements any bounded positive scalar up to a common constant.
Neither outcome affects later weights. These filters act on
separate registers and can be applied together. We call the
registers that pass the \emph{survivors}. The Bell tests on the
survivors share a center and need not commute.

\subsection{From counts to Bell tests}\label{app:counts}

We first replace the entangled reference by a fixed direction
$z$. Even if every input points along $z$, only $O(m/n)$
survivors pass a test against $\proj z$ with high probability.
The reason is that the sampled estimates in this direction
grow quickly, suppressing later inputs. Since $m\le b^3$, any polynomial in $m$ times $e^{-\Omega(b)}$
is still exponentially small in $b$. We call such errors negligible.
We first fix $\lambda>0$ small; subsequently, constants in the tail and operator bounds below (other than the explicit $O(\lambda)$ error bounds on good samples and in Appendix~\ref{app:mark}) may depend on $\lambda$.

We perform the tests in chronological order. Later sample
measurements act on other registers. Throughout, a tail bound
on good samples bounds the \emph{joint} probability of the
deviation and a good sample. We impose this event after the
martingale estimate to avoid conditioning on future outcomes.

For a fixed unit vector $z$, the scalar $z^\dagger X_i z$ (zero unless sampled) has
magnitude at most $n$, conditional mean half the corresponding subnormalized probability
in direction $z$, and conditional second moment $O(1)$. Indeed for a subnormalized state
$\rho$ before the coin, the Haar second and third moments give the mean and
\[
       \int n\ej{\rho}_g|\ip z g|^4\,dg
              =\frac{2\Tr\rho+4\ej{\rho}_z}{(n+1)(n+2)} .
\]
Conjugate the direction for the $B$ part of the common $v$ list. Up to constants the
same bounds hold for bounded vectors chosen from the past. Freedman's
inequality~\cite[Thm.~1.1]{tropp2011} bounds the tail of the centered partial sums at $K
T_0$, $K\ge1$, by
\begin{equation}\label{eq:freedman}
 2\exp[-c K^2 T_0^2/(m+n K T_0)]\le 2e^{-c' K b}.
\end{equation}
Use a $1/4$-net of size $9^{2n}$ on the centered matrices, then add back the positive
conditional means. Take $K$ a large constant. Since $b\ge n$, except on negligible mass
every $S_i$ and each part of the shared list are bounded below by
$-K T_0 I$ at every position, after increasing $K$ by a constant factor.
On these good samples $I+aS_i\succeq
3I/4$ for small $\lambda$, $\|C_i\|\le 1+O(\lambda)$ and $\av((I-C_i)^2)=O(\lambda)$ by
the trace bound.

We chose the inverse in $C_i$ so that weighted estimates telescope.
On every good sample $\sum_i C_i X_i C_i\preceq O(T_0) I$. Indeed sum
\[
 C_i-C_{i+1}=a C_i X_i C_i-a^2 C_i X_i C_{i+1} X_i C_i .
\]
Since $X_i^2\preceq(n-1)X_i+nI$, one absorbs the coefficient $2a(n-1)$ and pays
$O(1/a+anm)=O(T_0)$. Here $a^2nm=\lambda^2 n/b\le\lambda^2$.

Apply~\eqref{eq:freedman} to $C_i z$, which is fixed before
the sampling coin is tossed. The sample controls the count on
the other branch of this coin. Indeed, for the subnormalized
ordinary marginal $\rho_i$, the conditional mean of
$z^\dagger C_i X_i C_i z$ is $\tfrac12 z^\dagger C_i\rho_i C_i z$.
The joint probability of tails, filter success and a hit in
direction $z$ is $\tfrac18 z^\dagger C_i\rho_i C_i z$. Both include
the fair coin, and the latter also includes the squared factor
$1/4$ from the filter. Thus the sum of conditional hit
probabilities is $O(KT_0)$ with tail $O(e^{-cKb})$ on good
samples. The actual count satisfies the same bound by stopping
at this conditional budget and applying Freedman's inequality
again. A fixed density matrix in place of $\proj z$ works by
convexity of the moment bounds.

We also record a test of the two registers at one call to $A$ (used in Appendix~\ref{app:signed} for the shared-reference bound on $F_t$). For a
unit vector with reduced densities $Z_1,Z_2$, the probability of
surviving and passing this joint test is at most
\[
 \frac Cn\big[\Tr(\rho C_i^u Z_1 C_i^u)+\Tr(\sigma C_i^v Z_2 C_i^v)\big]
\]
by~\eqref{eq:conditional}. Thus the count and the sum of its conditional probabilities are both
$O(Kb)$ with the same tail. The gain of $1/n$ uses the fresh half.
The estimates for a single register allow arbitrary adaptive inputs.

\smallskip
\noindent\textbf{Restoring the entangled reference.}
A test against an entangled reference cannot be reduced to
counting in one basis. Apply the Gaussian symmetric-subspace resolution~\eqref{eq:moments} to the $k$
survivors of a single list with $h=n$ and put $D=gg^\dagger$.
For a center register $Y$ the second row gives
$\T(D^{\mathsf T}/n-I)=\sum_i\Phi_{Y i}$. Thus a bound on one
random matrix controls all the Bell tests together. To bound
its norm we need only the distribution in each fixed direction,
even though tests in different directions need not commute.

For any fixed $z$, the law of
$z^\dagger D z$ is obtained by drawing the count $c_z$ in direction $z$ and then a unit-scale
gamma variable of shape $n+c_z$. Indeed, rotate $z$ to the
first coordinate. In the occupation basis angular integration leaves
independent gamma variables of shapes $1+k_{ij}$ for the squared moduli, where $k_{ij}$
are the occupations. The first row sum of the occupations has precisely the count
distribution on the original wires. Also $\Tr D$ has shape $n^2+k$. For disjoint lists
(such as the signed lists in Appendix~\ref{app:signed})
use independent resolutions. Integrating the phases in the product occupation basis
shows that the gamma draws are conditionally independent given the counts, which retain
their original joint law. For a unit-scale gamma variable of shape $h$ the moment
generating function $(1-s)^{-h}$ bounds the tail at distance $u$ from $h$ by
$2\exp[-c\min(u^2/h,u)]$.

Gamma concentration and a $1/4$-net turn the
$O(T_0)$ directional bound into an $O(T_0/n)=O(b)$ bound
on the sum of Bell tests. We use the following shorthand, first for the
survivors and then after averaging over the extra filters,
\begin{equation}\label{eq:counts}
        \sum_i\Phi_{Y i}\lesssim bI,\qquad
        \sum_i J_i^2\lesssim\sum_i J_i^+\lesssim bI .
\end{equation}
These inequalities hold as quadratic form estimates on the
histories generated by the experiment. For example, summing
over ordinary positions gives
\[
            \sum_i\|J_i\xi\|_2^2
             \le C b\|\xi\|_2^2+e^{-\Omega(b)}
\]
for an unnormalized history $\xi$ from a unit vector, including
the sums of histories specified below. We pay the additive error before any conditioning. In particular,
fixing a sample does not give an operator bound on arbitrary
states of the remaining registers.

Later $A$ calls will also be tested against earlier $B$ inputs before
any weighting of those inputs. For unsampled ordinary $B$ positions before any fixed $s$,
\begin{equation}\label{eq:uncorrected}
                      \sum_{t<s} E_{st}\lesssim b I .
\end{equation}
In each direction the unsampled count minus the matching sampled estimate is a
martingale with the bounds in~\eqref{eq:freedman}, by the fair coin. Even for count $m$
the gamma fluctuation is $O(T_0)$ off a negligible tail. A net shows that $D^{\mathsf
T}$ for this list differs by $O(T_0)$ from the conjugated $B$ contribution to $S_s^v$.
The other contribution is bounded below by $-O(T_0)I$. Sandwich by $R_s$, use $C_s^v
S_s^v C_s^v=(C_s^v-(C_s^v)^2)/a$ and divide by $n$.

\smallskip
\noindent\textbf{Why the bounds survive a superposition of histories.}
Suppose the vector to be tested is $w=\sum_{r=1}^l w_r$.
Even if the estimate holds on each summand, bounding the
whole sum by the triangle inequality could lose a factor $l$
in the squared norm. Instead use the same filters, symmetric
extension and Gaussian measurement on the full list for every
summand. On good outcomes the resulting matrix is bounded by
$CbI$. We apply that bound directly to $w$, keeping all the
cancellations between histories.

Only the exceptional outcomes require a separate estimate for
each $w_r$. On these
outcomes bound the matrix by its norm. Pulling this
nonnegative function back through the common measurement
gives one positive operator $T$ on the input space. Thus
\[
 \langle w|T|w\rangle=\Big\|\sum_r\sqrt T\,w_r\Big\|^2
              \le l\sum_r\langle w_r|T|w_r\rangle .
\]
Here $l$ and the coefficients of the sum are at most polynomial
in $m$. Hence an exponentially small tail on each summand
suffices. Polynomial moments of $\Tr D$ absorb the size of the
matrix on that tail by Cauchy--Schwarz.

In our applications (such as~\eqref{eq:sumchi} and the derivative sums in Appendices~\ref{app:signed}--\ref{app:remaining}), each $w_r$ is produced from the original circuit by modifying a constant number of
slots with bounded insertions on a constant number of registers of
dimension polynomial in $n$. To verify that every $w_r$ obeys the same $e^{-\Omega(b)}$ tail, expand each non-local or multi-register
insertion across its slots in matrix units, costing only polynomially
many terms. At each modified slot, apply the corresponding local contraction as a two-outcome quantum instrument (adding a failure outcome) and bound the joint probability of instrument success and a tail deviation on the resulting subnormalized history. A bounded scalar depending on the sample
can be removed at bounded cost in this positive estimate.

At the changed slots allow arbitrary outcomes, with sample
contributions of norm at most $n$. They change a count by $O(1)$
and a sample sum by $O(n)$. In the telescoping calculation we
bound their two terms directly by $O(n+an^2)=O(T_0)$ after
division by $a$. The other slots still obey the conditional
estimates since these allow arbitrary earlier inputs. This
proves the required tail bound for each summand.

Consequently, if $\pm J_i\preceq A_i$ and $\sum_i A_i\lesssim L I$ in this sense, then
for $w=\sum_i J_i z_i$ of this form we can use
\begin{equation}\label{eq:rowsign}
 \|w\|^4\le\sum_i\ej{A_i}_w\sum_i\ej{A_i}_{z_i},
 \qquad
 \|w\|^2\lesssim L\sum_i\ej{A_i}_{z_i}
\end{equation}
up to negligible errors. The first inequality follows by factoring through $A_i^{1/2}$.

\subsection{Transfer from a mark to an ordinary call}\label{app:mark}

To control the change in the score~\eqref{eq:slope}, we need
the number $K$ of marks \emph{given} a final output $\flag$.
An unconditional binomial estimate could miss a simulator that
selects histories with many marks. We test for this selection by
increasing the marking probability. Write $f$ for the probability of $\flag$ in
order $\first$, with $|f-p_\flag|\le\eps$. Let $A'$ use the same mark with
probability one on path 0. By Lemma~\ref{lem:mixed-unitary} both $A'$
and $(A+p_\flag A')/(1+p_\flag)$ are mixtures of unitaries. The latter gives
\[
    f\,\E[2^K\mid\flag]\le (1+p_\flag)^m(2p_\flag+\eps) .
\]
Indeed its ideal probability of $\flag$ is at most $2p_\flag$. In the
expansion of the circuit into completely positive maps, a term with
$K$ marks has at least $2^K/(1+p_\flag)^m$ times its original weight.
Since $f\ge p_\flag-\eps\ge p_\flag/2$, Jensen's inequality gives
$\E[K\mid\flag]=O(1+mp_\flag)$. Note that this subsection uses only $b\ge n$, $mp_\flag\le\delta\min(b,N)$, $p_\flag b\le\delta$, $p_\flag\ge\delta/b^2$, and $\eps\ll p_\flag/b$ (used again with unequal budgets in Appendix~\ref{app:separate}).

For each sample, stack the Bell bras on $(R,u_s)$ and
$(F,v_s)$ over the $K$ marks. This stack has squared norm at most
$1+K/N$ since the off-diagonal Gram blocks have norm $1/N$.
Insert $I-\sqrt{c_s}C_s^u$ before each extraction. On good samples
the diagonal Gram blocks are now $O(\lambda)$
by~\eqref{eq:maps} and the normalized trace estimate, and the
off-diagonals are $O(1/N)$ by Bell contraction. Thus the difference
of the two stacks has squared norm $O(\lambda+K/N)$.
Cauchy--Schwarz conditional on $\flag$ bounds the change in
the score~\eqref{eq:slope} when we replace $\Phi_{R u_s}-I/N$ with
$J_s(R)$. The bound is
\[
               O(\sqrt{\lambda+\delta+1/N})\,f+o(p_\flag).
\]
Subtracting the identity terms costs $O(K/N)$ for each sample.
Bad samples contribute $o(p_\flag)$ since $m\le b^3$ and
$p_\flag\ge\delta/b^2$. Taking $\lambda,\delta$ and the error constant
sufficiently small retains at least $p_\flag/2$.

\smallskip
\noindent\textbf{Removing the observation of the mark.}
Keeping half the score is useful only if we can also control the
response to changing $W_h$. When the derivative
and the test meet, a mark will be replaced by an ordinary call.
For these ordinary unsampled positions we will use
\begin{equation}\label{eq:sumchi}
                   \Big\|\sum_s 2J_s(R)\chi_s\Big\|_2\lesssim b .
\end{equation}
Apply~\eqref{eq:rowsign} with $J_s^+$ as the positive bound.
Its expectation on $\chi_s$ is at most that on the original history.
Cancel the operations after $s$. Pulling the effect on $u_s,R$ and
earlier registers back through $s$ gives an operator diagonal in the
input path and independent of $h$ on path 0. Thus inserting the path projector and $Z_h$ cannot increase the
expectation. Use~\eqref{eq:counts}.

For the right derivative $\partial_L$ of $W$ use the coefficient
$B_L$ of Appendix~\ref{sec:follow}. On every prefix,
$\|B_L v_{\first}\|_2^2\lesssim p_\flag b/N^2$.
Indeed, the sign makes the terms for different $s$ orthogonal. In each
squared norm, cancel the operations after $s$ and replace the mark by
an ordinary path-0 call at ratio $p_\flag/(1-p_\flag)$. Use~\eqref{eq:counts}
with weight two on unsampled calls. The extra Pauli has norm one. Summing over $L$ by the
triangle inequality bounds the output term in norm by $O(\sqrt{p_\flag b})$.

The derivative can act before, after or at the mark $s$. If it
acts later, its fresh sign centers the derivative even for $L=I$. Its generators on the fresh half are orthogonal across $L$
with squared compression at most $p_\flag$. The squared cost is
$O(mp_\flag\cdot p_\flag b/N)$. If it is earlier, the sign at $s$ makes the different choices of
$s$ orthogonal. Tracing the fresh half separates the Paulis. Replace
the mark as before. On the ordinary call the
earlier derivative is the full derivative through $s$, since
coincidence would require a mark. Thus~\eqref{eq:prefix}
and~\eqref{eq:counts} bound the cost by
$O((p_\flag/N^2)b\sum_L\|\partial_L v_{\first}\|_2^2)$, again
$O(mp_\flag\cdot p_\flag b/N)$. Here $mp_\flag/N\le\delta$.

Finally, if the derivative acts at $s$ itself, subtract $i p_\flag/(1-p_\flag)$ times
$2J_s(R)\chi_s$ on the unsampled ordinary outcome. Their compressions agree,
so each difference is centered. The differences cost $O(p_\flag b)$
squared by the same positive comparison. The removed sum costs
$O(p_\flag^2b^2)$ by~\eqref{eq:sumchi}. This proves the estimate used
in~\eqref{eq:phase}.

\subsection{Two signed sums of Bell tests}\label{app:signed}

We turn to the two tests in~\eqref{eq:transfer-orders}. In either
test, fix an unsampled ordinary $B$ call at $t$ and sum over earlier
calls to $A$. In order $\first$ the earlier end of the test acts
on $R$. In order $\second$ it acts on $F$, where we will expand it
in Paulis. This gives two sums, for a Hermitian contraction $M$,
\[
     F_t=\sum_{s<t}2x_s J_s(R) E_{st},\qquad
     L_t(M)=\sum_{s<t}2x_s\mathcal U_s(M) E_{st} .
\]
Here $s$ ranges over unsampled ordinary $A$ slots. On the history $\xi(t)$ through $t$
in the common sampling isometry, restricted at $t$ but still unnormalized, we claim
\begin{equation}\label{eq:costtwo}
   \sum_t\|F_t\xi(t)\|_2^2+
      \sum_t\|J_t(R)L_t(M)\xi(t)\|_2^2\lesssim b^2 .
\end{equation}
Both estimates hold on any fixed prefix. The bound for $F_t$
also holds if $B$ uses arbitrarily correlated pairs in place of
its Bell pairs, with $A$ and the sampling rule unchanged. This
distinction matters in Appendix~\ref{app:reserve}. The joint counts
in this bound use a fresh half only at $A$. The pooled $v$ list
also contains entries from $B$, but there we need only the
single-register estimate, which allows arbitrary inputs.

Here is why these two sums suffice. Before the return projection,
the coefficients of $H_F$ in $M_{\first}$ and $M_{\second}$ have
respective increments at $t$
\[
 \frac{2 y_t}{N}\mathcal U_t(H^{\mathsf T}) F_t,\qquad
 \frac{2 y_t}{N}J_t(R)L_t(H^{\mathsf T}).
\]
With the original fresh pairs and after averaging over the
sample, the last sign $y_t$ lets us add squared norms.

The two sums differ in how they use the first end of the test.
In $L_t(M)$ we can measure a separate observable on each $u_s$.
In $F_t$ every term acts on the same reference $R$.
Begin with $L_t(M)$. At each $s$ the operator $\mathcal U_s(M)$
acts on its own $u_s$ and has bounded norm, say at most $C$.
Measure it with the two effects $(I\pm\mathcal U_s(M)/C)/2$.
Let $d_s\in\{1,-1\}$ be the
outcome. Filter $v_s$ and group the survivors by the sign $x_s d_s$.
Equation~\eqref{eq:conditional} gives conditional mean zero
for this signed test.
This remains true given the past, even though later inputs
can depend on earlier signs. Apply~\eqref{eq:moments} to the
two lists. The signed Bell
sum is the compression of $(D_+^{\mathsf T}-D_-^{\mathsf T})/n$. Suppose that in any
fixed direction the conditional count is $O(Kr)$ with tail $O(e^{-cKb})$ on good
samples, where $r\ge n$, and the signed outcomes have conditional
mean zero. Test the survivors in this direction in chronological order,
stopping when the sum of conditional success probabilities reaches $C K r$.
Freedman's inequality at deviation $K\sqrt{nr}$ gives tail $O(e^{-cKn})$. The two gamma
offsets $n$ cancel and the shapes are at most $n+O(Kr)$ except on the same tail. Gamma
concentration and a net show that for large enough $K$
\begin{equation}\label{eq:signed}
 \Pr\left\{\|D_+^{\mathsf T}-D_-^{\mathsf T}\|/n>C K\sqrt{r/n},
          \ \text{good sample}\right\}\le C e^{-c'Kn}.
\end{equation}
Here the net is on one random matrix. We only needed the law of
each direction separately. The bound applies under the integral
since $\|\T(f)\xi\|^2\le\ej{\T(f^\dagger f)}_\xi$. Its tail decays
in $n$, which can be much smaller than $b$. We therefore integrate
this tail wherever it appears.

For $L_t(M)$ the single-register count in Appendix~\ref{app:counts}
allows $r=T_0=bn$ in~\eqref{eq:signed}. Thus the typical matrix
norm is $O(\sqrt b)$. The matrix commutes with $J_t(R)$ at fixed sample. Its bounded part
therefore costs $O(b)\sum_t\|J_t(R)\xi(t)\|_2^2=O(b^2)$ by~\eqref{eq:counts} after
propagating all prefixes to the end. Integrating the squared tail for each $t$ with $\|J_t\|=O(1)$
costs $O(mb e^{-cn})=O(b^2 n^2 e^{-cn})=O(b^2)$ since $m=bn^2$. This step avoids a union bound over $m$, which can be
arbitrarily large compared with $n$.

\smallskip
\noindent\textbf{A shared reference.}
Repeating this measurement for $F_t$ would disturb $R$.
We keep $R$ and fix a direction at the \emph{other} end of the
middle pair, the register $v_t$ of the later call. To use one
direction for all $t$, first extend the sum over $s$ to the end
of the circuit. For a new register $Y$ put
\[
         F(Y)=\sum_s 2x_s J_s(R)R_s\Phi_{v_sY}R_s .
\]
Continue $F_t\xi(t)$ to the end, adding the corresponding term of
$F(v_t)$ at every later $A$ call. The fresh sign $x_s$ centers
each new term since $v_t$ is already present. This holds for
arbitrary states at $B$. Only the added terms need centering,
so the expected square can only increase. By~\eqref{eq:prefix}
the first sum is at most $\sum_t\|F(v_t)\xi({\rm end})\|_2^2$,
keeping the restriction at each $t$.

For the next identity work separately in each sample, keeping
its weight in the state. We will average over the samples
before applying the count estimates. The $k$ unsampled
ordinary $B$ registers $v_t$ are untouched by $F(Y)$.
Apply~\eqref{eq:moments} to this list and put $D_B=gg^\dagger$.
Since $\T((D_B)_{ji}-n\delta_{ij})=\sum_t\ket i\bra j_{v_t}$, the sum of
$G(v_t)$ for $G=F^\dagger F$ is the compression of
$\Tr_Y[(D_B-nI)G(Y)]$. Integrate out the radius. By homogeneity of
$q(g)$, $\Tr D_B$ has gamma shape $N+k$ independently of the direction.
Thus we may replace $D_B$ by $(N+k)D_B/\Tr D_B$. Dropping the
negative term and using $N+k\le2m$ gives the bound
\[
              2m\int\sup_{\|z\|=1}
                         \|F(Y)(\ket z\otimes\eta_y)\|^2\,dy .
\]
Here $y$ includes the sample and the direction of $g$, and $\eta_y$
is the remaining unnormalized vector. It can depend on that
direction, so the supremum must stay inside the integral.

Discard bad samples once and take a $1/4$-net $\mathcal N$ for this
positive quadratic form. At fixed $z$ its value is
\[
 \frac{1}{n^2}\sum_{j=1}^n
   \Big\|\sum_s 2x_s J_s(R)R_s\ket j\bra{\bar z}_{v_s} R_s\eta_y\Big\|^2 .
\]
Polarize $\ket j\bra{\bar z}$ into four rank-one tests. Apply
each test separately to the filtered $v_s$. On a hit, use
$u_s$ as the signed wire. Success in any
direction now requires passing a joint test at $A$, so $r=b$ suffices by Appendix~\ref{app:counts}.
Equation~\eqref{eq:signed} gives $O(K\sqrt{b/n})$ in norm. The identity subtraction is a
signed count divided by $N$ and has the same tail using just variance $m$, since
$\sqrt{mn}/N=\sqrt{b/n}$.

For the inner operator sum $A_{j,z}$, split the square at this
threshold in the compression. On the retained events,
\[
 \|A_{j,z}\eta_y\|^2\le C K^2(b/n)\|\eta_y\|^2+e_{j,z}(y),
 \qquad \int e_{j,z}(y)\,dy\le C(b/n)e^{-cKn} .
\]
Here $e_{j,z}(y)\ge 0$ is the nonnegative tail excess obtained by truncating the integrand for $A_{j,z}$ above $C K^2(b/n)$ at fixed $y$ (so $\sup_{z\in\mathcal N}\|A_{j,z}\eta_y\|^2 \le CK^2(b/n)\|\eta_y\|^2 + \sum_{z\in\mathcal N} e_{j,z}(y)$ pointwise in $y$, allowing the integral to pass inside the finite net sum).
To bound $\int e_{j,z}(y)\,dy$ for each fixed $z$, first
integrate out the Gaussian outcomes on the $B$ list. Because the $B$-list Gaussian measurement
acts on wires disjoint from the tests at $A$, integrating it out restores
their exact marginal even for correlated pairs at $B$. Then
\eqref{eq:signed} bounds the excess averaged over the original
samples. Only this excess is summed over the net.
The main term is uniform in $z$. Hence the integral of the
supremum is at most
\[
 \frac{2}{n^2}\sum_{j=1}^n
    \left(CK^2 b/n+\sum_{z\in\mathcal N}\int e_{j,z}(y)\,dy\right)
       =O(b/N)
\]
since a large fixed $K$ absorbs $|\mathcal N|\le9^{2n}$.
Multiplying by $2m$ gives $O(b^2)$.

We now sum the increments of the two Pauli coefficients over $t$.
For the original circuit the last sign centers both. The bounded $\mathcal U_t(H^{\mathsf T})$ commutes with
$F_t$ for each sample. Thus~\eqref{eq:costtwo} bounds each coefficient on any prefix by
$O(b/N)$ in root mean square, and either output test by $O(b)$ in vector norm after summing the
$N-1$ coefficients.

\Needspace{9\baselineskip}
\subsection{Averaging a derivative over Pauli directions}\label{app:supply}

Bounding the derivatives in the $N-1$ Pauli directions separately
would cost $N\cdot(b/N)\sqrt m=nb^{3/2}$. We need to save the
entire factor $n$. The same
unitary appears each time we differentiate a given rotation.
We will let it act on a supply of Bell pairs in advance. The
Gaussian measurement in~\eqref{eq:moments} then gives a
single matrix whose entries combine the responses in all
Pauli directions.

Fix one of the two values of $h$ and take $U$ to be the corresponding
$U_h$ or $V_h$ in~\eqref{eq:rotations}. Summing over the two bit
values costs at most a factor of two. The number of uses of the
chosen gate can still be in superposition. We can prepare all
potential uses together because whenever $U$ acts in~\eqref{eq:rotations},
the input has already been stored and the gate acts on half a
fresh Bell pair.
It therefore suffices to supply $\ket{\Phi_U}=(U\otimes I)\ket{\Phi_n}$.
For the analysis, prepare $2m$ such pairs in advance. At most
$m$ are used by the circuit; we keep the last $m$ untouched in reserve so that Appendix~\ref{app:reserve} can use them (via the reserve Gaussian matrix $D_m$ below) to control the conditioning bias induced by $g$.

Keep a coherent count of the pairs used so far. A call either
leaves the count at $k$ or takes pair $k+1$ and advances the
count by one. This defines an isometry $\mathcal V$ even for
correlated pairs. To check this, consider two branches with the
same count after a call. At a fixed sign and in a fixed sector,
the returned path and bit tell us whether the call used a pair.
Branches with different incoming counts must therefore have
orthogonal output labels. Within each branch using a pair just
assigns its two halves to the output and the private record.
For identical pairs,
\[
    \mathcal V \ket{\Phi_U}^{\otimes 2m}
     =\bigoplus_{k=0}^m v_k(U)\otimes \ket{\Phi_U}^{\otimes(2m-k)},
\]
where $v_k$ is the part of the original history $v(U)$ of degree $k$
in $U$. Since $U$ only occurs in the forward direction, replacing
$U$ by $e^{i\phi}U$ multiplies this part by $e^{ik\phi}$. Averaging
over $\phi$ separates the squared norms, also after a right derivative.

Differentiating the supply accounts for all possible uses of
$U$ at once.
Let $\rho=\E_U(\proj{\Phi_U})^{\otimes 2m}$ and $Q_H=\sum_{i\le2m}H_i^{\mathsf T}$ on
the second halves. Right multiplication of $U$ acts by the transpose on the
retained halves. Thus the supply derivative is $iQ_H$ times
the supply, and right invariance gives $[\rho,Q_H]=0$. Write $d_H$ for a right
derivative. For any coefficients $W_H$ independent of this $U$, let them act as the identity on
the counter and unused pairs and put $A_H=W_H\mathcal V$. With the retained legs first
in~\eqref{eq:moments}, $D=gg^\dagger$ and all sums omitting $I$,
\begin{equation}\label{eq:deriv}
\begin{split}
 \E_U\Big\|\sum_H W_H d_H v\Big\|^2
 &\le \Big\|\sum_H A_H\rho^{1/2} Q_H\Big\|_{\hs}^2\\
 &\le \int \Big\|\sum_H\Tr(H^{\mathsf T}D)
                         A_H\rho^{1/2} q(g)\Big\|^2\,d\mu(g).
\end{split}
\end{equation}
For the first bound differentiate the entire supply. In sector $k$ the derivative can act on $v_k$ or on one
of the $2m-k$ unused pairs. The latter terms are orthogonal to
the former even after summing over $H$, because
$\bra{\Phi_U}I\otimes H^{\mathsf T}\ket{\Phi_U}=\av H=0$. Including those terms can
therefore only increase the squared norm. For the second, $Q_H=\T(\Tr(H^{\mathsf T}D))$. After inserting the
resolution the operator has the form $\mathcal B\mathcal A$ where $\mathcal
A\psi(g)=\langle q(g)|\psi\rangle$ is isometric and $\mathcal B$ has the displayed
vector integrand as kernel. Thus $\|\mathcal B\mathcal A\|_{\hs}\le\|\mathcal
B\|_{\hs}$.

Normalize $\rho^{1/2}q(g)$ and draw $g$ with density equal to its
squared norm relative to $\mu$. The resulting pure states average
to $\rho$, since the Gaussian resolution integrates to the
identity on the symmetric subspace. Both the
coefficient in the test and the state of the pairs now depend
on this same $g$. For a coefficient linear in $H^{\mathsf T}/N$,
Pauli completeness replaces its argument by
\[
 M(g)=\frac1N\sum_{H\ne I}\Tr(H^{\mathsf T}D)\,H^{\mathsf T}
     =\frac{D-\av(D)I}{n} .
\]
For $\ell=m,2m$ let $D_\ell$ be the matrix of the Gaussian
measurement on $\ell$ pairs from the Haar supply, so $D_{2m}=D$.
Their retained halves have state $(I/n)^{\otimes\ell}$. By
Appendix~\ref{app:counts}, in any fixed direction the count is
$K\sim\Bin(\ell,1/n)$, and the quadratic form in $D_\ell$ given
$K$ has a unit-scale gamma law of shape $n+K$.

Write $A_\ell=D_\ell-(n+\ell/n)I$. For $u\ge1$, first exclude
$|K-\ell/n|>u\sqrt m/2$. On the remaining counts a deviation of
$u\sqrt m$ requires a gamma deviation of at least $u\sqrt m/2$,
with shape at most $n+\ell/n+u\sqrt m/2$. Both tail exponents
are at least a constant times
$\min\{u^2m/(n+m/n),u\sqrt m\}\gtrsim un$, since $m\ge n^2$.
A $1/4$-net therefore gives, for sufficiently large $u$,
\begin{equation}\label{eq:gen}
       \Pr\{\|A_\ell\|> u\sqrt m\}\le C e^{-c u n},\qquad
       \Pr\{\|M(g)\|>2u\sqrt b\}\le C e^{-c u n}.
\end{equation}

For instance, the Pauli sum for order $\second$ now has increments
\[
                   2y_t J_t(R)L_t(M(g)).
\]
If we could apply~\eqref{eq:costtwo} with the normalized matrix
$M(g)/\max\{1,\|M(g)\|\}$, the $O(\sqrt b)$ size of $M(g)$ and the $O(b)$
cost of the signed sum would give exactly $O(b^{3/2})$.
But~\eqref{eq:costtwo} uses a fixed matrix and fresh pairs at $A$.

Here is what changes in the two orders. In order $\second$ we
condition the supply at $A$. The sign $x_s$ can determine whether
the call uses a pair from that supply. Given $g$, the next pair
may be correlated with earlier ones. A test on its retained half
can then reveal something about $x_s$ even though $x_s$ is fair.
In order $\first$ the same problem arises at $B$ with $y_t$.
There we use $y_t$ to separate the squares \emph{before}
conditioning. We can still use the $F_t$ bound in~\eqref{eq:costtwo}
afterwards, since it allows correlated pairs at $B$.

\subsection{Controlling the bias with unused pairs}\label{app:reserve}

Consider order $\second$ first. We need the $O(\sqrt b)$ scale
of~\eqref{eq:signed} for the direction of $M(g)$, now with a
possibly biased signed count. We will subtract the conditional
mean at each step. We can afford a total bias of order $\sqrt m$.
A bound of order $n/\sqrt m$ per call would be too large by a factor
of $n$. The same bound per \emph{hit} suffices, since in a fixed
direction only $O(m/n)$ hits occur with high probability.

\smallskip
\noindent\textbf{Estimating the next pair.}
Consider an unsampled return at $A$ using the chosen $U_h$.
The earlier sample determines the filter on the stored input
$v_i$. We count a hit when the filtered input passes the directional
test. The binary test on $u_i$ uses the retained half of the next
pair. We need to know how far this half can be from $I/n$ given
the hit, before we perform the binary test.

\Needspace{12\baselineskip}
\par\smallskip
\noindent\includegraphics[width=\linewidth]{figures/reserve.pdf}\par\smallskip

In the drawing $m=5$. The next pair is 2 when $k=1$ and 4
when $k=3$. Both rows leave pairs 6 through 10 untouched.
Fix the past $\mathcal F_{i-1}$, including $g$, earlier signs,
samples and outcomes of the directional and binary tests. At count
$k$ only the first $k$ pairs have been touched. The rest are symmetric
even in a superposition of histories with this count. Thus we can
estimate the next retained half using the same last $m$ pairs in
every row.

Apply the Gaussian measurement to the reserve to obtain $D_m$.
This is a second measurement, distinct from the resolution that
gave $g$ in~\eqref{eq:deriv}. We can defer it to the end, since
nothing else acts on the reserve. Its outcome is excluded from
$\mathcal F_{i-1}$. Symmetry holds \emph{before} this measurement.
After averaging over $g$ and all circuit outcomes, the reserve
has its original Haar law, so~\eqref{eq:gen} bounds $A_m$.

For a call $i$ consider any event $B_i$ whose effect is
block diagonal in the incoming count and acts as the identity on
the unused pairs in each block. Write $\sigma_i$ for the unnormalized state of the
next retained half on this event, summed over sectors, and
$p_i=\Tr\sigma_i$. To see how the reserve estimates $\sigma_i$,
let $\tau_k$ be the unnormalized diagonal block of the
conditional state at count $k$ and $B_{i,k}$ the effect for this
event in that block. For any test $L$ on a retained half,
symmetry gives
\[
 m\Tr(L\sigma_i)
   =m\sum_k\Tr(B_{i,k}L_{k+1}\tau_k)
   =\sum_k\sum_{j=m+1}^{2m}\Tr(B_{i,k}L_j\tau_k) .
\]
The first sum tests pair $k+1$ in each sector. The second
tests the same $m$ pairs in all sectors. In the first row
of~\eqref{eq:moments} take $Y=D_m/n$. Since $n\Phi^{T_{\rm center}}$
is the swap, $\T(D_m-nI)$ is the sum of swaps with the retained
halves. Tracing against $L$ on the center gives $\sum_j L_j$.
Thus the second sum equals
$\E[\mathbf1_{B_i}\Tr(L(D_m-nI))\mid\mathcal F_{i-1}]$.
Since this holds for every $L$, centering gives
\[
 \sigma_i-p_i I/n=\frac1m
    \E[\mathbf1_{B_i} A_m\mid\mathcal F_{i-1}] .
\]
The event is block diagonal, so only the diagonal blocks enter
this identity. The circuit never measures the counter.
Let $\omega=\|A_m\|/\sqrt m$ and
$r_i=\E[(\omega-u)_+\mid\mathcal F_{i-1}]$. Splitting at $u$ gives
\begin{equation}\label{eq:reserve}
 \|\sigma_i-p_i I/n\|\le (u p_i+r_i)/\sqrt m,\qquad
       \E r_i\le C e^{-c u n}.
\end{equation}

\smallskip
\noindent\textbf{Bias of a signed hit.}
For a fixed direction let $H_i$ be a hit on the filtered $v_i$
at an unsampled ordinary $A$ call, and write
$a_i=\Pr(H_i\mid\mathcal F_{i-1})$. Let $d_i\in\{1,-1\}$ be the
binary outcome on $u_i$ used in the signed count. Only a return using the selected $U_h$ can introduce bias.
For each sign, take $B_i$ to be such a return with that sign
and a hit on the unsampled, filtered $v_i$. Write
$p_{i,\pm},\sigma_{i,\pm}$ for the corresponding probabilities and
states. We exclude the binary measurement on $u_i$ from this event.

To apply~\eqref{eq:reserve}, check the two requirements on $B_i$.
First trace out the returned path, bit and outgoing counter.
At a fixed sign, the returned labels determine whether the counter
advanced. Equal outgoing counts therefore force equal incoming
counts. Second, within a sector the hit tests the stored input
$v_i$ and acts as the identity on the unused pairs. Conditioning
on the hit may change their state through correlations. This is
why we use the unnormalized $\sigma_{i,\pm}$.

Replacing the next retained half by $I/n$ would center the
signed outcome by~\eqref{eq:conditional}.
Converting operator norm to trace norm costs at most $n$. Since
$p_{i,+}+p_{i,-}\le a_i$, we get
\[
 \big|\E[x_i d_i\mathbf1_{H_i}\mid\mathcal F_{i-1}]\big|
 \le \sum_{\pm}\|\sigma_{i,\pm}-p_{i,\pm}I/n\|_1
 \le n(u a_i+2r_i)/\sqrt m .
\]
The conditional variance is at most $a_i$. The factor $a_i$
is the saving we need. We pay the main term only in proportion
to the chance of a hit. Only the tail $r_i$ enters at every call.

We may include $g$ in the past when bounding the unsigned count.
The single-register estimate in Appendix~\ref{app:counts} allows
arbitrary inputs. It needs only the independent sampling coin.
Thus on good samples the sum of conditional hit probabilities is
at most $CuT_0$ except with probability $Ce^{-cub}$, for $u$
sufficiently large. This bounds $\sum_i a_i$ because we can drop the other box
from a sum of nonnegative conditional probabilities. Markov's inequality gives $\sum_i r_i\le m/n$
except with probability $Cn e^{-cun}$. The total absolute bias is thus at most
\[
     Cn\big(u\textstyle\sum_i a_i+2\sum_i r_i\big)/\sqrt m
                         \le C' u^2\sqrt m .
\]
Stop the centered count at the unsigned budget $CuT_0$.
At deviation $u\sqrt m$, the exponent in Freedman's inequality
is at least a constant times
$u^2m/(uT_0+u\sqrt m)\gtrsim un$, since $T_0=m/n$ and
$\sqrt m\ge n$. The actual unsigned count is $O(uT_0)$
outside the same tail, and the gamma fluctuations are $O(u\sqrt m)$.
Apply these directional bounds to the marginals of the matrix
in~\eqref{eq:signed} and take a net. For $M(g)/\max(1,\|M(g)\|)$,
the norm in~\eqref{eq:signed} is at most $Cu^2\sqrt b$ on good
samples except with probability $Ce^{-c'un}$.

\smallskip
\noindent\textbf{Order $\second$.}
For a derivative of $U_h$ at $A$, apply~\eqref{eq:deriv}
to the entire history. At fixed $g$ the last sign $y_t$ at $B$
still centers the term indexed by $t$, since only the pairs
at $A$ have changed. Thus the squared norms add. We can now use
the preceding estimate for $L_t$, which controls the bias at $A$. The matrix $M(g)$ has norm at most $2u\sqrt b$
by~\eqref{eq:gen}, and the signed matrix for its normalized
direction has norm at most $Cu^2\sqrt b$ by the preceding
estimate, except on a joint tail of probability $Ce^{-c'un}$
on good samples. A union bound suffices even though these
matrices are dependent. The bounded part costs
$O(b^2)\sum_t\|J_t(R)\xi(t)\|_2^2=O(b^3)$ squared. Integrating the tails separately at
each $t$ costs $O(m b^2 e^{-c'n})=O(b^3 n^2 e^{-c'n})=O(b^3)$ since $m=bn^2$. Negligible sample failures absorb polynomial
moments.

\Needspace{5\baselineskip}
\smallskip
\noindent\textbf{Order $\first$.}
For a derivative of $V_h$ at $B$, conditioning on $g$ can
correlate $y_t$ with the tested half $u_t$. We must therefore
separate the squares for different $t$ \emph{before} conditioning.
Consider first a derivative strictly before $t$. Use the last
sign $y_t$ to split the squared norm. Within each square we can
undo the current output rotation using the sign and returned
labels. The appended slot is now independent of $V_h$, so we
can apply~\eqref{eq:deriv} to the prefix before $t$.

Bound the normalized factor on $u_t$ by its norm. We are
left with a sum of squares involving $F_t$. To
use~\eqref{eq:costtwo} we need these squares to come from
\emph{one} circuit at fixed $g$. So far we have used the
conditioned supply only up to, but excluding, each $t$.

Let $T_t^0$ append the current call using a fresh pair and
$T_t^{\rm sup}$ use the conditioned supply for the selected
return. For the same incoming vector $\eta$,
\[
     \|o_t F_t T_t^0\eta\|^2
                   =\|o_t F_t T_t^{\rm sup}\eta\|^2 .
\]
Indeed, trace out the returned labels, counter and unused pairs.
At fixed sign, the returned path and bit tell us whether the
call consumes a pair. Equal outgoing counts therefore force
equal incoming counts. On a selected return $F_t$ can act on
the stored input $v_t$, but touches neither half of the pair.
Tracing both halves leaves the same reduced state on the
registers tested by $F_t$, even if the pair was correlated with
them. On all other branches the two calls agree.

For every $t$ we used the same $2m$ pairs and the same Gaussian
resolution in~\eqref{eq:deriv}. At fixed $g$ each incoming
vector is therefore a prefix of the circuit starting with the
same normalized $\rho^{1/2}q(g)$. The equality lets us include
the current call in that prefix. Now the first bound
in~\eqref{eq:costtwo} gives $O(b^2)$ uniformly in the supply at
$B$. Averaging $\|M(g)\|^2$ costs $O(b)$ by~\eqref{eq:gen},
for a total squared cost of $O(b^3)$.

A derivative after $t$ is simpler. The prefix estimate and
orthogonality on the fresh half give squared cost
$O(m N (b/N)^2)=O(b^3)$. This leaves a derivative at $t$ itself.
Here we need the cancellation in Appendix~\ref{sec:follow}.
Before dropping $\mathcal W^\dagger$,
combine the $V$ derivative with the terms $s<t$ of the $G$ derivative
at $B$. The latter only use samples through $s$, so keep the unsampled
branch at $t$ with twice its weight. On the return path the local
factor multiplying $F_t$ is
\[
      \frac1N\sum_{H\ne I}\mathcal U_t(H^{\mathsf T})H^{\mathsf T}
          -\kappa I
\]
apart from the input $Z_h$ and a scalar. It is bounded and has zero normalized trace
by~\eqref{eq:calibration}, so the increments are centered. At fixed
sign the returned labels are orthogonal for distinct input paths
and bits. Hence restricting to a return and inserting $Z_h$
cannot increase the squared norm after $F_t$.
Equation~\eqref{eq:costtwo} gives $O(b^2)$ squared.

\subsection{The two remaining terms from the intermediate basis}\label{app:remaining}

For the derivative of $G$ at $B$ we have handled $s<t$. When
$t<s$ the sign $x_s$ still makes squared norms add over $s$, but
the test at $s$ can depend on whether $t$ was sampled. Without $t$
in the sample, summing over $L$ gives $E_{st}$. We first bound
the change caused by including $t$, then show how to sum these
changes using the same sample for every $t$.

As before, let $\zeta_t$ insert the path-1 projector times $Z_h$
just before $B$ at $t$.
Omit trial $t$ in $C=C_s^v$. Work first on samples with
$I+aS_s^{v,(-t)}\succeq3I/4$, where the superscript denotes this
omission. The bound~\eqref{eq:freedman} holds for each omitted list,
so even the union of the exceptional events has negligible mass.
There we use the bounded reset filters. Elsewhere $an=\lambda/b$
is small enough that restoring any outcome cannot cause a reset.
Set $R_*=C/\av C$, $P=\Phi_{v_s v_t}$, $Q=n\proj g$
on $v_t$, $X=\overline{X_g}$ on $v_s$, and let $R_X$ normalize $(C^{-1}+aX)^{-1}$ to
normalized trace one. Holding all other measurement effects fixed on disjoint wires, the
sampled contribution is $\int Q R_X P R_X\,dg$. Only $R_s$ changes, since the $u$ lists of $A$
and $B$ are separate. The generator acts before the measurement,
so $Q$ must stay to the left of $P$. This is an identity for the
unnormalized history, with no resampling conditional on the future. We claim
\begin{equation}\label{eq:samplechange}
  \Big\|\Big(\int Q R_X P R_X\,dg-R_* P R_*\Big)\zeta\Big\|
           \lesssim b^{-1}\|P R_*\zeta\|+a\|\zeta\| .
\end{equation}
For $\Delta=R_X-R_*$, writing $C_X=(C^{-1}+aX)^{-1}$ gives $C_X-C=-a C_X X C$, where $X=\overline{X_g}=(n+1)\proj{\bar g}-I$ satisfies $\av |X|\le 2$. Hence $|\av C_X-\av C|\le a\|C_X\|\|C\|\av|X|=O(a)$, so the change in the denominator $\av C_X$ contributes $O(a)$ in operator norm and
\[
      \Delta=-a(n+1)R_X\proj{\bar g} C+O(a).
\]
Thus $\|\Delta\|=O(1/b)$ (since $an=\lambda/b$), and $\int\|P\Delta\zeta\|^2 dg\lesssim a^2\|\zeta\|^2$ by
$\|P(R_X\ket{\bar g}\otimes I)\|\lesssim n^{-1/2}$ and $\int\proj{\bar g}\,dg=I/n$.
Expand the difference inside the average as $\Delta P R_*+R_X P\Delta$. Cauchy--Schwarz,
$\int Q\,dg=I$ and $\|Q^{1/2}P\|=1$ prove~\eqref{eq:samplechange}.

\smallskip
\noindent\textbf{Restoring the common sample.}
Hold the outcomes at all positions other than $t$ fixed and write $\mathcal W_t$ for the sampling
isometry at this ordinary position $t$. Its unsampled part is
$I/\sqrt2$, and the measurement on $u_t$ drops out (since $R_s$ depends only on the $v$-list). Put
$A_0=R_* P R_*$ and $A_1=\int Q R_X P R_X\,dg$. Then
\[
 \underbrace{\tfrac12 A_0+\tfrac12 A_1}_{\text{both coin outcomes}}
 =\mathcal W_t^\dagger\,o_t(A_0+A_1)\mathcal W_t .
\]
The right side uses only the unsampled branch ($o_t=1$): its two factors
of $1/\sqrt2$ give exactly the average on the left, while the coin outcome at every other position $t'\ne t$ remains unchanged inside $\mathcal W$. Applying this
identity inside every summand $t<s$ \emph{before} dropping
$\mathcal W^\dagger$ puts all summands under the same global sampling
isometry $\mathcal W$, so we can take the norm of their sum for each fixed sample.
Crucially, on any sample where $t$ is unsampled ($o_t=1$), omitting $t$ from $S_s^v$ leaves $S_s^v$ unchanged, so $R_*$ equals the actual $R_s$ of that sample and $A_0=E_{st}$.

For example, consider two ordinary positions $t,t'<s$ at $B$.
If the sample includes $t'$ ($o_{t'}=0$) but omits $t$ ($o_t=1$), only $t$ contributes
from this pair, and the weight $R_s$ at $s$ already includes the record
at $t'$. If neither position was sampled ($o_t=o_{t'}=1$), both contribute and both use the
same actual $R_s$. In general, for every contributing $t$ ($o_t=1$) we write
$A_0+A_1=2E_{st}+(A_1-A_0)$, where $E_{st}$ uses the single sample's $R_s$ and only the small difference $A_1-A_0$ requires restoring a shadow outcome at $t$.

It remains to add the errors in~\eqref{eq:samplechange}.
After averaging over the sample, the last sign $x_s$ separates
the squares for different $s$. Notice that each $A_1-A_0$ is bounded by~\eqref{eq:samplechange} pointwise for every fixed sample outside the union of omitted-list bad events (of negligible total mass), so no correlation between different $t<s$ can break the triangle/Cauchy--Schwarz steps below.
For the term of size $a$ we can afford Cauchy--Schwarz over all
$t$, at squared cost at most
\[
      Cma^2\sum_t\sum_{s>t}\|J_s(R)\zeta_t\|_2^2
              \lesssim m^2a^2 b=\lambda^2 m\le\lambda^2 b^3
\]
by~\eqref{eq:counts} with $t$ omitted. For the remaining terms
fix $s$ and write $z_t=J_s(R)\zeta_t$. The leading terms involve
$E_{st}z_t$. Since $\sum_{t<s} E_{st}\lesssim bI$
by~\eqref{eq:uncorrected}, we can use~\eqref{eq:rowsign} with
$L=O(b)$. The $b^{-1}$ error in~\eqref{eq:samplechange} gives
the same sum. Indeed, on the unsampled branch
$\|P R_*z_t\|^2=\ej{E_{st}}_{z_t}$, and Cauchy--Schwarz over $t$
costs only $m/b^2\le b$ after squaring. Summing over $s$ gives
\[
             C b\sum_{t<s}\E\ej{J_s(R)^2 E_{st}}_{\zeta_t}
                         \lesssim b^2 m/N=b^3 .
\]
Indeed at $s$ the fresh trace of $J_s^2$ on path 1 or of $E_{st}$ on path 0 costs
$O(1/N)$, leaving the other factor. Drop the path restriction by positivity, extend
normally and apply~\eqref{eq:counts} to the $A$ sum at fixed $t$.

\smallskip
\noindent\textbf{The derivative of $G^\dagger$ at $A$.}
Let $i$ denote the differentiated position on path 0 and $s$
the position of the test. For $s<i$ the coefficients center by
$x_s$ and have squared norm $O(b)$ per $L$ before division by $N$, by~\eqref{eq:counts}.
The generators at $i$ are orthogonal on the fresh half, including $L=I$, and centered by
$x_i$. This costs $O(m N b/N^2)=O(b^2)$ squared.

For $i<s$ let $z_L$ sum the $A$ derivatives in direction $L$, of squared norm at most
$m$ by sign centering. Write $z_L^-(s)$ for the prefix propagated normally through $s$
without the current derivative. The last $x_s$ centers, so we must bound
\[
       \sum_s\Big\|J_s(R)\frac1N\sum_L D_s(L) z_L^-(s)\Big\|_2^2 .
\]
Split each square by the orthogonal returned paths. On input path 0 the $v_s$ half is
fresh. The normalized Hilbert--Schmidt Gram matrix of the $D_s(L)$ is bounded by $C I$
by Pauli orthogonality and boundedness of $R_s$. This leaves $C
N^{-2}\sum_{s,L}\|J_s(R)z_L^-(s)\|_2^2$ after dropping the path restriction. Including
the current derivative cannot reduce the sum since its cross term is centered by $x_s$.
Extend by~\eqref{eq:prefix} and use~\eqref{eq:counts}.

On path 1, tracing the fresh half against $J_s^2$ costs $O(1/N)$ and the current
derivative is absent. Drop the restriction on the full prefix and extend
by~\eqref{eq:prefix}. This leaves
$C N^{-3}\sum_s\|\sum_L D_s(L) z_L\|_2^2$.
Change the Pauli basis to the normalized matrix units
$\sqrt n\ket j\bra k$, transforming the coefficient vectors to
$z_{jk}$ by the corresponding unitary change of coordinates. For
$Z=\sum_{jk}\ket{j,k}z_{jk}$ we have
\[
 \sum_L D_s(L)z_L
 =\sqrt n\sum_{j,k}R_s\ket j\bra k R_s z_{jk}
 = n R_s\bra{\Phi_n}_{2,v_s} R_s Z .
\]
The right filter acts on $v_s$, and the left filter acts on the
first index returned by the contraction. By~\eqref{eq:counts} the
sum of squared norms over $s$ is at most
$O(Nb)\sum_L\|z_L\|_2^2$ up to negligible errors. Including the factor
$N^{-3}$ gives the same bound as on path 0, namely
$O(b N^{-2}\sum_L\|z_L\|_2^2)=O(b^2)$.

When the derivative and test coincide, $i=s$. Subtract the
average over the fresh half given by~\eqref{eq:calibration}. The centered part
costs $O(m)\le O(b^3)$ squared and the remaining sum costs $O(b^2)$
by~\eqref{eq:sumchi}. This completes the proof of
Lemma~\ref{lem:adaptive}.\qed

\section{The lower bound for separate budgets}\label{app:separate}

For $M_A\le M_B$ the larger budget enters twice in
Theorem~\ref{thm:separate}. Each pair uses one call to each
box, while the derivative can act at either box. To see the
saving from the smaller budget we need a fixed schedule that
preserves both counts up to constants.

Use $2M_A$ blocks of one $A$ followed by
$k=\lceil M_B/M_A\rceil$ calls to $B$. This gives
$\ell=2M_A$ slots for $A$ and $m=k\ell\le4M_B$ for $B$.
Fit each adaptive sequence greedily, filling gaps with dummy
calls. At most $M_A$ blocks use their $A$ slot. If $j>0$ blocks
skip $A$ while a query is pending, each skip after the initial
block follows a full block of $k$ calls to $B$. The last skip
itself serves at least one $B$, so $(j-1)k+1\le M_B$. Thus
$j\le\lceil M_B/k\rceil\le M_A$ and the blocks suffice.

We first show how the two budgets enter when the dimension
is bounded. To force a contribution from both boxes, use the
qubit channels of Appendix~\ref{sec:bitprecision} with independent
overlaps $r_A,r_B$ and a common phase. The ideal expectation of
$X_C$ on input $\ket0$ is $r_A r_B$. Put $r_A=\sin x$ and $r_B=\sin y$.
Average over the phase as in Appendix~\ref{sec:bitprecision}.
Taking one derivative in $x$ and one in $y$ at zero picks out
the $r_A r_B$ coefficient, so $T$ now contains just pairs
from different boxes. The two trigonometric degrees are at most $\ell,m$, so Bernstein's
inequality in each variable bounds the error by $4m\ell\eps$.
Tilt both boxes together. On the circle $|z|=1/\sqrt{m+\ell}$
the linear coefficient estimate in Appendix~\ref{sec:bitprecision}
costs $O(\sqrt{(m+\ell)\eps})$. Counting the allowed
tuples as in Appendix~\ref{sec:bitprecision} gives
\[
 \|T v_0\|,\|T^\dagger v_0\|\le\sqrt{m\ell},\qquad
 \|T h\|=O\big(\sqrt{m\ell(m+\ell)}\big).
\]
There are at most $m\ell(m+\ell)$ triples of distinct positions.
If the tilt occurs at the later position $t$ of the pair, the
term vanishes because $WL=0$ in Appendix~\ref{sec:bitprecision}.
If it occurs at the earlier one, we still have orthogonality
across $t$. For each $t$ there are $k_t$ choices of an earlier
slot of the other box. Even adding their norms costs at most
$\sum_t k_t^2\le(m+\ell)m\ell$ after squaring and summing over
$t$, since $\sum_t k_t=m\ell$. Thus
$1\le4m\ell\eps+O(\sqrt{m\ell(m+\ell)\eps})$. This gives
$\eps\gtrsim 1/(M_A M_B^2)$, enough for bounded $d$.

For larger $d$ we need to recover the dimension factors
as well. Choose a power of two $n=\Theta(d)$ as in
Appendix~\ref{sec:completion} and put $N=n^2$. Pad the lists
to $\ell=\beta N$ and $m=bN$ calls, respectively, where
$\beta=\max(1,2M_A/N)$ and $b=\max(1,4M_B/N)$.
Our goal is $\eps\beta b^2\gtrsim1$. The hard channels will
again be mixtures of unitaries. To see where to switch arguments,
consider marking the longer list ($m=bN$ calls to $B$) as in Appendix~\ref{sec:follow}.
Balancing the mark-transfer error $\sqrt{b\eps/p_\flag}$ against the target error $b\sqrt{\beta\eps}$ forces mark probability $p_\flag=\delta/(\beta b)$, giving at most
$mp_\flag=\delta N/\beta$ marks in expectation. Bernstein's mark-count truncation in Appendix~\ref{sec:follow} allows an $O(b)$ mark budget, which holds when $\delta N/\beta\le\delta b$, i.e., $\beta b\ge N$. Below this
threshold we can instead shorten the longer list by making $B$
act as the identity on a random fraction of its calls.

\subsection{When the longer list can be shortened}

We can still locate both calls when $\beta\le\alpha n/2$ and
$\beta b\le N$. Only the longer list can exceed the range of the
row estimates in Appendix~\ref{app:locations}. Set
$c=\min(b,\alpha n/2)$ and activate $B$ with probability
$r=c/b$ independently at each call. Otherwise it acts as the identity.
If $B$ acts as the identity in the switch, only $A$
advances the path. The trip then ends at 1 in either order.
Testing for a return to 0 therefore removes all such terms.
For $x=\beta,c$ indexing the smaller and larger boxes, respectively, set
\[
 p_x=\delta/x,\qquad \eta_x=\gamma x^{-1/2}(\beta c)^{-1/4},
 \qquad \pi_x=r p_x .
\]
Here $\pi_x=rp_x$ is the probability of ending on path 0 in the
order whose last box has budget $xN$ after shortening (both orders require $B$ to be active once, so both carry the factor $r$). The choices
of $\eta_x$ equalize the two costs $\eta_x\sqrt x$ of a change.
The ideal score in~\eqref{eq:score} is now
$\sqrt{\pi_\beta\pi_c}\,\eta_\beta\eta_c/8\asymp
r/(\beta c)^{3/2}\gtrsim1/(\beta b^2)$, since $b\ge c\ge\beta$.

Expand over the independent choices of which calls are active.
Discard strings with more than
$3cN/2$ active calls at the larger box. Their total cost is exponentially
small before the expansion of Appendix~\ref{app:extract}, and
$b\le N$ makes all the required accuracies inverse polynomial in $n$.
Apply the row estimates to the active lists. Each change costs
$O(\eta_x\sqrt x)=O(\gamma(\beta c)^{-1/4})$. After averaging,
Cauchy--Schwarz on the two history norms bounds the terms of length
four and above by $O(\gamma^4\sqrt{\pi_\beta\pi_c}/(\beta c))$,
a small fraction of the score. Accuracy for the channel averaged over activation strings
bounds the mean squared norm on path 0 by $\pi_x+\eps$. We use
no guarantee for an individual string.
Thus in the shortest sequence the two squared norms are
$O(\pi_\beta)$ and $O(\pi_c)$ for small enough $\eps\beta b^2$.
The pairs with the return first therefore have squared norm $\gtrsim\pi_x$ in some order ending at $x$.

Write $y$ for the other box. In Appendix~\ref{app:weights} use
$\theta=\lambda/y$ for $K_t$, with the active list padded for the
dyadic estimate to $\lceil3yN/2\rceil$ before rounding up to a power
of two. The inverse at $s$ is unchanged. The retention argument in Appendix~\ref{app:weights} (see the unequal-length remark at the end of Appendix~\ref{app:derivlow}) uses
only this length bound and the $O(N)$ successful returns. By positivity we can restore all strings in~\eqref{eq:retained}.
Restoring the strings before centering is essential. A cutoff
on the full list would make the tests depend on future activations.
The sum of squared reference tests remains $O(y)I$ for \emph{every}
list length by~\eqref{eq:resolvent}. In Appendix~\ref{app:derivlow} the success factor
per slot of $x$ is $p_x$ for the smaller box and $r p_x$ for the
larger, summing to $\delta N$ in either case. Hence the two norms
are $O(\sqrt y)$. It follows that
\[
       \pi_x\lesssim\sqrt{y\eps},\qquad
       \eps\gtrsim\frac{r^2}{x^2y}\ge\frac{r^2}{\beta c^2}
                =\frac1{\beta b^2}.
\]

\subsection{When the longer list supports sampling}

In the remaining range either $\beta b>N$ or $\beta>\alpha n/2$.
In the latter case we may raise both budgets to at least $nN$ at
constant cost; in the former case, $\beta\le\alpha n/2$ and $\beta b>N$ already imply $b\ge n$ (taking $\alpha\le 2$). We may therefore assume $b\ge n$ and $\beta b\ge N$.
Apply Appendix~\ref{sec:follow} to the ordered pair $(B,A)$.
Thus $s$ indexes the $m=bN$ calls to the marked box $B$, and
$t$ indexes the $\ell=\beta N$ calls to $A$. We keep these
indices in the tests and derivatives of Appendix~\ref{app:sampling}.
Take $p_\flag=\delta/(\beta b)$. Assume $\eps\beta b^2$ sufficiently
small, so $b\eps\ll p_\flag$ and $p_\flag\ge\delta/b^2$. The mark argument in
Appendix~\ref{sec:follow} and Appendix~\ref{app:mark} uses only
$b\ge n$, $mp_\flag\le\delta\min(b,N)$, $p_\flag b\le\delta$, $p_\flag\ge\delta/b^2$, and $\eps\ll p_\flag/b$, as noted in Appendix~\ref{app:mark}; thus it yields~\eqref{eq:phase} directly for these budgets. We need to reduce the cost in~\eqref{eq:rotation}
from $b^{3/2}$ to $b\sqrt\beta$.

We need the shorter list to contribute only $\sqrt\beta$,
yet it may be too short to estimate input frequencies.
Keep the sample for the middle pair and for inputs to $B$.
For $C_t^u$ at $A$ alone use the inverse of
Appendix~\ref{app:weights}.
Take $K_t=(I+(\lambda/\beta)\sum_{j<t}\Phi_{R u_j})^{-1}$ on earlier
unsampled ordinary $A$ calls and transfer it by~\eqref{eq:transfer}
to $C_t^u=K_t^{T_R}|_{R\to u_t}$. The averages of $C_t^u$ and
$(C_t^u)^2$ over $u_t$ belong to the center of the permutation
algebra on the earlier wires by Schur--Weyl duality. Hence they
commute with $C_t^u$. Also $\av C_t^u\succeq (1-\lambda)I$
by $K_t\succeq I-(\lambda/\beta)\sum_{j<t}\Phi_{R u_j}$.
The normalizer $c_t$ in~\eqref{eq:maps} is now a bounded positive
operator on the earlier $A$-wires, commuting with $C_t^u$. Its denominator is at least
$[(1-\lambda)^2-(1+\lambda)^2/N]I$ by~\eqref{eq:transfer} (since $\av C_t^u\succeq(1-\lambda)I$ and $0\preceq C_t^u\preceq(1+\lambda)I$). By Pauli averaging,
$N^{-1}\sum_{H\ne I}\mathcal U_t(H^{\mathsf T})H^{\mathsf T}
=c_t(C_t^u\av C_t^u-(C_t^u)^2/N)$, with normalized partial trace
$\kappa I$ on the current wire $u_t$ (as required in~\eqref{eq:calibration}). Moreover,
\[
 \sum_t J_t(R)^2\lesssim
 \sum_t\big(K_t\Phi_{R u_t}K_t+I/N^2\big)\lesssim \beta I
\]
by~\eqref{eq:resolvent}. Because $C_t^u$ and $c_t$ act only on $u_t$ and earlier $u$-wires at $A$, while $L_t$ in Appendix~\ref{app:signed} acts only on $B$'s wires and the $v$-wires (not $R$) and $F_t$ acts only on $B$'s wires, the $v$-wires, and $R$, $J_t(R)$ commutes with $L_t$, and $\mathcal U_t$ applied to any Pauli commutes with $F_t$---precisely the two commutativity properties used in Appendix~\ref{app:signed} and Appendix~\ref{app:reserve} (note that $J_t(R)$ never commutes past $F_t$, nor does one filter $C_t^u$ ever need to commute past a later filter $C_{t'}^u$, because each squared norm in Appendix~\ref{app:signed} and Appendix~\ref{app:reserve} splits over $t$ via the sign $y_t$ before bounding $L_t$ or $F_t$).

The saving enters the three derivatives in different places.
For $U$ at $B$ we still use $2m$ pairs. In
Appendix~\ref{app:reserve}, the sum over the last $A$ sign now
uses the bound $O(\beta)$ above. This gives squared cost
$O(\beta b^2)$, including a tail of $O(\ell b^2e^{-\Omega(n)})$.
For $V$ at $A$, retain the $O(b^2)$ bound
for $F_t$ in~\eqref{eq:costtwo} but use only $2\ell$ Bell pairs.
The generator in~\eqref{eq:gen} costs $O(\sqrt\beta)$ by the same
net bound since $\ell\ge N$, and there are only $\ell$ possible later
derivative positions. For $G$ in Appendix~\ref{app:remaining}, the leading cost when $A$
comes first is $O(b^2\ell/N)$ squared. All remaining squared
costs are $O(m+b^2)\le O(\beta b^2)$, including the sampling
error $O(m^2(\lambda/(bn))^2b)=O(\lambda^2m)$.
Here $m=bN\le\beta b^2$ is exactly the condition used to bound
the number of marks. Thus
$1\lesssim\sqrt{b\eps/p_\flag}+b\sqrt{\beta\eps}$,
which gives $\eps\gtrsim1/(\beta b^2)$ for this range as well.
This completes the proof of Theorem~\ref{thm:separate}.\qed

\section{Recording a Haar basis}\label{app:haar}
The comparison experiment has to satisfy two constraints.
It should repeat the hidden label when the circuit returns a
basis state, and the state visible to the circuit should look
almost maximally mixed. We can do both because a circuit that
returns a state gives up its copy. The record that lets us reuse
the label remains private.

To relate Figure~\ref{fig:paths} to the notation of
Ma and Huang~\cite[Definition~37]{mahuang2025}, store $(i,x_i)$
on the left list and $(i,y_i)$ on the right for each $i\in S$.
For a new label $j$, their operator $E^R$ has a term that takes $\ket y$ to $\ket j$ and
appends $(j,y)$ with amplitude $1/\sqrt d$.
Then $E^L$ takes $\ket j$ to each $\ket x$ and appends $(j,x)$
with the same amplitude. Summing over $x$ creates a normalized
Bell pair. On the return component for an old label $i$,
we can undo the left entry and put it back. In both cases the relevant entries are created
on an empty position, so the occupation factors are one. Before
normalizing the combined operation this gives
\[
 E^L\proj j E^R=d^{-1/2} W_j T_j\quad(j\notin S),\qquad
 E^L\proj i E^{L\dagger}=W_i W_i^\dagger\quad(i\in S),
\]
with the maps of Section~\ref{sec:recording}. These return
tests overlap. Contracting the pair for $i$ against that for
$j\ne i$ relabels a register with factor $1/d$. A single polar
decomposition will separate the return spaces. We first state
the one-call estimate and show how it implies the adaptive
bound. Appendices~\ref{sec:errproof} and~\ref{sec:chance} then
prove the estimate.

\subsection{The error of one call}\label{sec:errcall}
We can assume $q^2/d$ is sufficiently small. Otherwise
$O(q/\sqrt d)$ already covers the maximum trace distance of one. Put $k=|S|$ and $\delta=d^{-1/2}$.
In~\eqref{eq:noise-eval}, summing over a common row index
$x_i=y_j$ gives $\sum_a U_{ai}\overline{U_{aj}}=\delta_{ij}$.
For $i=j$ this removes one pair of factors.
Different tensors can thus describe the same function of $U$.
To keep this redundancy from distorting norms we work in the
\emph{traceless} subspace
annihilated by all $\bra\Phi_{X_iY_j}$, also called the no-EPR
subspace~\cite{schuster2025,brakerski2026}. Write $H$ for its projector.
Appendix~\ref{sec:errproof} bounds the cost of the omitted pairs.

For each $i\in S$, $\Gamma_S w$ is linear in $P_i$ once we
fix the other seen columns. Only a repeat of $i$ can introduce a
higher power. Let $L_i=L_{S,i}$ be the $L^2$ projector
onto functions $z+\sum_{a,b}(P_i)_{ab}Z_{ab}$ whose coefficients depend
only on the other seen columns. All history vectors are unnormalized. Their squared norms
already include their probabilities, so every $L^2$ norm uses
the original Haar measure.

\begin{lemma}[One recorded measurement]\label{lem:noise-step}
Suppose $q^2/d$ is sufficiently small. On traceless tensors
with $k\le q$, $\Gamma_S$ preserves squared norms up to a factor
$1+O(k^2/d)$. For $k<q$ there is an isometry $w\mapsto(w'_j)_{j=1}^d$
on the query and the traceless hidden space, with $w'_j$ traceless
on the pairs for $S\cup\{j\}$. Its reduced state on the circuit
differs from applying $\Omega$ to the query by at most
$C(k+1)\|w\|^2/d$ in trace norm. In $L^2$ the difference from the
actual measurement satisfies
\begin{equation}\label{eq:noise-step}
       (P_j\Gamma_S w)_j-(\Gamma_{S\cup\{j\}}w'_j)_j
            =(e_j)_j+(R_j)_j,\qquad \|(R_j)_j\|_{L^2}\le C\delta\|w\|.
\end{equation}
Here $e_j=0$ for new labels. For each $i\in S$, $P_i e_i=e_i$ and
\begin{equation}\label{eq:noise-conditional}
 \|(I-L_i)P_i L_i\|\le C\delta,\quad
 \|e_i\|_{L^2}\le C\delta\|w\|,\quad
 \|L_i e_i\|_{L^2}\le C\delta^2\|w\| .
\end{equation}
\end{lemma}

\subsection{Accumulation of error}\label{sec:accum}

The remainder $R$ in~\eqref{eq:noise-step} can be summed directly,
at total cost $O(q/\sqrt d)$. The errors $e_i$ on old labels have
combined norm $O(\sqrt{k/d})$ per unit input. Summing these norms
would lose a factor $\sqrt q$. Instead we will compare how well two
states predict the next outcome. One prediction comes from mixing
the true and recorded experiments with equal probabilities at
the start. The other comes from the part of the true history
already nonlinear in $P_i$. Only this part can have a large
overlap with the next error $e_i$.

Fix a sequence $h$ of outcomes. Let $f_h$ be the true vector
and $w_h$ the tensor of the comparison experiment. Its value
at the hidden basis is $g_h=\Gamma_{S(h)}w_h$. We track one
residual for each old label $i$, namely the part of $f_h$
outside the range of $L_i$. Write $s_h^2$ for the mean
probability of $h$ in the two experiments. Let $b_{h,i}$ be the
norm of the residual and $r_{h,i,j}$ its norm after outcome $j$,
\[
 s_h^2=(\|f_h\|^2+\|w_h\|^2)/2,\qquad
 b_{h,i}=\|(I-L_i)f_h\|,\qquad r_{h,i,j}=\|P_j(I-L_i)f_h\|.
\]
Here $\|w_h\|$ is the tensor norm before evaluation, so the
recorded experiment is exactly norm preserving. Take $s_h\ge0$.
Summing over the next outcome gives $\sum_j s_{hj}^2=s_h^2$ and $\sum_j r_{h,i,j}^2=b_{h,i}^2$.
By~\eqref{eq:noise-conditional} the residual for an old label $i$ obeys
\begin{equation}\label{eq:noise-recurrence}
         b_{hj,i}\le r_{h,i,j}+C\delta s_h\mathbf1_{j=i}.
\end{equation}
Indeed, multiplication by $P_j$ for $j\ne i$ maps the range of
$L_{S,i}$ into that of $L_{S\cup\{j\},i}$. Circuit isometries act
only on the coefficients. A new label starts with zero residual because it has appeared
only once. The residuals for different labels can overlap.
We never need to assume they are orthogonal.

We now count how often a residual predicts a repeat of its
own label. At depth $t$ put
\[
 A_t=\sum_h\|f_h-g_h\|^2+\sum_{h,i}b_{h,i}^2,\qquad
 \mathcal R_t=\sum_{h,i}s_h r_{h,i,i}.
\]
The first quantity tracks our total squared error together
with the individual residuals. The second uses only the outcome $i$ for the residual
indexed by $i$. We claim
\begin{equation}\label{eq:noise-repetitions}
     A_{t+1}\le A_t+C\big((t+1)\delta^2+\delta\sqrt{A_t}+\delta \mathcal R_t\big).
\end{equation}
For the residuals this follows by squaring~\eqref{eq:noise-recurrence}.
For the histories use $f_{hj}-g_{hj}=P_j(f_h-g_h)+e_j+R_j$
before the next known operation. The squared errors from one call cost
$O((t+1)\delta^2)$ and the cross term with $R$ costs $O(\delta\sqrt{A_t})$.
For an old label, $P_i e_i=e_i$ and $L_i g_h=g_h$ give
\[
 |\langle P_i(f_h-g_h),e_i\rangle|
 \lesssim s_h\big(\delta^2\|f_h-g_h\|+\delta r_{h,i,i}\big)
\]
by~\eqref{eq:noise-conditional}. Summing over $h,i$ and using
$t\delta^2\le\delta$ gives~\eqref{eq:noise-repetitions}.

Only $\mathcal R_t$ could still cost an extra factor of $\sqrt q$.
If all the residuals predicted the same distribution as the
history, replacing
$r_{h,i,i}$ by $b_{h,i}s_{hi}/s_h$ would give
$\mathcal R_t\le\sqrt{A_t}$ by Cauchy--Schwarz. When the predictions differ, the loss of overlap
bounds the error in this replacement. Compare the square roots $u=(s_{hj}/s_h)_j$ and
$v=(r_{h,i,j}/b_{h,i})_j$ of the two distributions, omitting zero
denominators. Put
\[
 Y_t=\sum_{h,i}s_h b_{h,i},\qquad
 D_t=\tfrac12\sum_{h,i}s_h b_{h,i}\|u-v\|^2
     =Y_t-\sum_{h,i,j}s_{hj}r_{h,i,j}.
\]
The weighted sum of squared Hellinger distances $D_t$ is
exactly the overlap lost in one step. To see why these losses
can be summed, compare the last sum with $Y_{t+1}$. Both use the
child weight $s_{hj}$. The residual at that child has norm at most
$r_{h,i,j}$ unless $j=i$. Only a repeat of the same label can
therefore replenish the overlap. By~\eqref{eq:noise-recurrence},
$Y_{t+1}\le Y_t-D_t+C\delta\sqrt q$, since
$\sum_{h,i}s_{hi}^2\le1$ and $\sum_{h,i}s_h^2\le q$. Starting at $Y_0=0$ gives
$\max_t Y_t,\sum_t D_t=O(q^{3/2}\delta)$.
We can now make the replacement. Write $v_i=u_i+(v_i-u_i)$ to obtain
\[
 \mathcal R_t\le\sum_{h,i}s_{hi} b_{h,i}+\sqrt{2Y_tD_t}
     \le\sqrt{A_t}+\sqrt{2Y_tD_t}.
\]
Cauchy--Schwarz gives both bounds and also
$\sum_t\sqrt{Y_tD_t}\le\sqrt{q\max_tY_t\sum_tD_t}=O(q^2\delta)$.
Summing~\eqref{eq:noise-repetitions}
up to a maximizing depth gives
\[
 A_*=\max_{t\le q}A_t\lesssim q^2\delta^2+q\delta\sqrt{A_*},
 \qquad\text{hence}\quad\sqrt{A_*}=O(q/\sqrt d).
\]
To compare the visible states, take outer products and trace
out the histories and the Haar register. The trace norm of the
difference is $O(\sqrt{A_*})$, since the direct sums of $f_h$
and $g_h$ have bounded norm. Removing the final encoding costs
$O(q^2/d)$ by Lemma~\ref{lem:noise-step}, since each visible contraction
$F$ tests $F\otimes H(\Gamma_S^\dagger\Gamma_S-I)H$ on $w_h$.
By the lemma and trace-norm contractivity, replacing the recorded calls by $\Omega$ backwards from call $q$ down to call $1$ (so that after each replacement the remaining calls ignore the hidden registers, allowing us to trace them out) shows that the reference
experiment differs from the circuit with $\Omega$ by another $O(q^2/d)$.
Replacing $\Omega$ by $\Lambda$ costs at most $q/(d+1)$ in trace
distance by~\eqref{eq:validation-pair}. This proves
Lemma~\ref{lem:noise-comparison}.\qed

\subsection{Constructing the recorded measurement}\label{sec:errproof}
To prove Lemma~\ref{lem:noise-step} we will orthogonalize the
return spaces in tensor norm. We first show that evaluation at
$U$ changes squared norms on traceless tensors by a factor
$1+O(k^2/d)$ in $L^2$. More
generally take two lists $X,Y$ of total length $N\le2q+1$ (allowing odd $N=2k+1$ for Appendix~\ref{sec:chance}, where the query register $Q$ enters as an extra $Y$ leg), using
distinct column indices within each list. With normalization
$d^{N/2}$ the factor is $1+O(N^2/d)$. If one column occurs twice
in each list, we still have operator norm $O(1)$. We need this
second estimate in Appendix~\ref{sec:chance}, where a column
already in the record occurs once more in a projector.

For this estimate the traceless condition rules out row pairings
within a tensor. The only other issue is how many permutations
can match the same columns. In the unitary integration formula~\cite[Corollary~2.4]{collins2006}
the squared norm is a sum over row and column matchings $\pi,\sigma\in S_N$
with weight $w_d(\pi^{-1}\sigma)$, the convolution inverse of
$g(\tau)=d^{\#\mathrm{cycles}(\tau)-N}$. Inserting one symbol at a
time into permutation cycles and using the Neumann series gives
\[
 \|g-\delta_e\|_{\ell^1}=\prod_{a=0}^{N-1}(1+a/d)-1=O(N^2/d),
 \qquad \|w_d-\delta_e\|_{\ell^1}=O(N^2/d).
\]
Order the nonconjugated factors as $X,Y'$ and the conjugated factors
as $X',Y$, primes denoting the second copy. A row matching joining $X$
to $Y$ vanishes on traceless tensors. The remaining row matchings
permute the lists separately. The column matchings permute equal
indices. A permutation preserving both lists and all column
labels must fix each entry that occurs only once in its list. The intersection of the two subgroups is trivial, or has
size four in the repeated case. This bounds the multiplicity of
each $\pi^{-1}\sigma$ by one or four, respectively, proving the estimates.

\smallskip
\noindent\textbf{Omitting a pair.}
In projecting onto traceless tensors we may remove any one of
the $k$ pairs. We need the sum over omissions to cost no extra
factor of $k$.
For traceless $z_i$ on the remaining pairs we have
\begin{equation}\label{eq:noise-omission}
 \left\|\sum_{i\in S}\Gamma_{S\setminus\{i\}}z_i\right\|_{L^2}^2
 \le (1+O(k^2/d))\sum_i\|z_i\|^2.
\end{equation}
In a cross term the column matchings form a coset. The products
$\pi^{-1}\sigma$ are still distinct and must move the position of
the column occurring only in the first tensor's $X$ list, since it
has to match a $Y$ position. The $\ell^1$ mass of $g$ on permutations
moving a specified position is
$(N-1)d^{-1}\prod_{a=0}^{N-2}(1+a/d)=O(N/d)$ by subtraction.
For $|w_d|$ the Neumann series costs at most an additional factor
$\sum_{\ell\ge1}\ell\|g-\delta_e\|_1^{\ell-1}=O(1)$, since one factor must
move the position. Thus each cross term costs at most
$O(k/d)\|z_i\|\|z_j\|$. The row sum of these costs contributes
$O(k^2/d)$ to the coefficient in~\eqref{eq:noise-omission}.

\smallskip
\noindent\textbf{Separating the returns.}
To test for a return, restrict the insertion $W_i$ of
$\ket{\Phi}_{QX_i}$ to tensors annihilated by every remaining
$X$--$Y$ contraction, including those with the unpaired $Y_i$. Put $Wv=\sum_i W_i v_i$ on their direct sum and
$\widehat W=HW$ with blocks $\widehat W_i$. The return spaces nearly form an
orthogonal sum. Projecting onto traceless tensors changes them
little, even after evaluation. In operator norm we claim
\begin{equation}\label{eq:noise-insertion}
 \|\widehat W^\dagger \widehat W-I\|=O(k/d),\quad
 \|W-\widehat W\|=O(\sqrt k/d),\quad
 \|\Gamma_S(W-\widehat W)\|=O(1/\sqrt d).
\end{equation}
Take $k\ge1$. For $k=0$ there are no return spaces.
Stack the contractions $C_{ij}=\bra\Phi_{X_iY_j}$ into a map $C$.
Let $D$ insert a Bell pair at $X_iY_j$ for each $(i,j)$ and sum the
results, with traceless inputs on the remaining registers.
The diagonal blocks of $CD$ are identities. Disjoint pairs give
zero by tracelessness. Pairs sharing one register give a relabeling
times $1/d$ by teleportation. All outputs are traceless, so
$CD=D^\dagger D$ under the natural inclusion. Hence $\|CD-I\|\le2(k-1)/d$ by block row
and column sums.
Likewise $\|W^\dagger W-I\|\le(k-1)/d$.

Only $W_i v_i$ contributes to $C_{ij}Wv$, giving $v_i/d$ with
$Y_j$ relabeled as $Q$. Thus $CWv$ belongs to the domain of $D$,
$\|CW\|=\sqrt k/d$ and the diagonal subvector has norm $\|v\|/d$.
Set $z=(CD)^{-1}CWv$. Then $Wv-Dz$ is traceless and $Dz$ is
orthogonal to traceless tensors. Consequently $(W-\widehat W)v=Dz$.
This gives the first two bounds in~\eqref{eq:noise-insertion}.
To get the third, only the diagonal $z_{ii}$ matter. Indeed
$\|(z_{ii})_i\|\le(1/d+O(k^{3/2}/d^2))\|v\|$
and by column orthogonality
$\Gamma_S Dz=\sqrt d\sum_i\Gamma_{S\setminus\{i\}}z_{ii}$.
Now~\eqref{eq:noise-omission} gives the third bound.

We can now implement the two updates of Figure~\ref{fig:paths}
in a single measurement. Since
$G=\widehat W^\dagger \widehat W$ is invertible, $\widehat W G^{-1/2}$ is an isometry from
the direct sum of return spaces. Apply its adjoint to a traceless
input $w$ and keep the orthogonal remainder,
\[
 v=G^{-1/2} \widehat W^\dagger w,\qquad
 w_0=(I-\widehat W G^{-1}\widehat W^\dagger)w .
\]
This preserves squared norm, $\sum_i\|v_i\|^2+\|w_0\|^2=\|w\|^2$.
The first summand is absent for $k=0$. Since contracting $Q,X_i$
in $w_0$ leaves a traceless tensor, $\widehat W_i^\dagger w_0=0$ implies
$\bra\Phi_{QX_i}w_0=0$ for every $i$. Thus moving $Q$ into a new
register $Y_j$ gives a traceless tensor $w_0^{(j)}$.

For a return, restore the pair with $V_j=\widehat W_j(\widehat W_j^\dagger \widehat W_j)^{-1/2}$.
Otherwise choose uniformly among the $d-k$ unused labels. This gives
\begin{equation}\label{eq:noise-ideal}
 w\longmapsto (w'_j)_{j=1}^d,\qquad
 w'_j=
 \begin{cases}
  V_j v_j,&j\in S,\\
  V_j w_0^{(j)}/\sqrt{d-k},&j\notin S.
 \end{cases}
\end{equation}
In the second line form $V_j$ on the enlarged list $S\cup\{j\}$.
Replacing $V_j$ by $W_j$ would give the circuit exactly $\Omega$. Indeed,
the split acts only on the query and hidden registers and preserves
the memory marginal. Then each branch returns half of a fresh Bell
pair. Since $\|V_j-W_j\|=O((k+1)/d)$ by~\eqref{eq:noise-insertion},
the reduced state changes by only $O((k+1)/d)\|w\|^2$ in trace norm.

For the one-step estimate~\eqref{eq:noise-step}, set $e_j=P_j\Gamma_S w_0$ for old
outcomes and $e_j=0$ otherwise.
Indeed, $w=\widehat W G^{-1/2}v+w_0$. By~\eqref{eq:noise-insertion},
replacing $\Gamma_S \widehat W G^{-1/2}v$ by $\Gamma_S Wv$ costs
$O(\delta)\|v\|$. The latter produces exactly the old outcomes
$\Gamma_S W_j v_j$ by~\eqref{eq:noise-return}. For a new outcome,
substitution gives
$P_j\Gamma_S w_0=d^{-1/2}\Gamma_{S\cup\{j\}} W_j w_0^{(j)}$.
Replacing each $W_j$ by $V_j$ after encoding costs $O(\delta)\|w\|$
in the direct sum by~\eqref{eq:noise-insertion} and the Haar estimate
on traceless tensors. In particular the encoded $W_j$ have bounded norm by comparison with the
traceless $\widehat W_j$. The normalization changes thus cost only
$O((k+1)/d)\|w\|$.

\subsection{The cost of a chance repeat}\label{sec:chance}
It remains to prove~\eqref{eq:noise-conditional}. Fix an old
label $i$. Multiplication by $P_i$ can take a vector out of
the linear space at cost $O(1/\sqrt d)$. For the part of the input
that failed the return test, the error projected back into the
linear space must be smaller still, of order $1/d$.
Condition on the other seen columns. Then $u=u_i$
is uniform on the unit sphere in the $n=d-k+1$ dimensional space with
subspace projector $J=I-\sum_{j\in S\setminus\{i\}}P_j$. We first bound how much multiplication by $P_i$ can take out of the
linear space. The last two norms in~\eqref{eq:noise-conditional} will
then require an average over all columns.

Write $Mf=\bra u_Q f$. The part of $Mf$ linear in $\bar u$ can be
large. Let $\Pi$ project onto these linear functions with the other
seen columns fixed. We claim
$\|(I-\Pi)ML_i\|\le\sqrt{2/(n+2)}$.
To see this, use coordinates on the $n$-dimensional subspace. The range
of $ML_i$ lies in the span of $c_{abc}(u)=u_a\bar u_b\bar u_c$, which also
contains the linear functions of $\bar u$. By the sphere second moment
the integral kernel of $L_i$ is $n(n+1)|\langle u|v\rangle|^2-n$.
For $ML_i M^\dagger$ multiply this kernel by $\langle u|v\rangle$.
The second and third moments give
\[
 \Pi c_{abc}=\frac{\delta_{ab}\bar u_c+\delta_{ac}\bar u_b}{n+1},
 \qquad
 ML_i M^\dagger c_{abc}=\frac{2c_{abc}+n\Pi c_{abc}}{n+2}.
\]
Indeed, putting $s=\langle u|v\rangle$ in the integral,
$\E_v s^2\bar s\,c_{abc}(v)=
2(c_{abc}(u)+(n+1)\Pi c_{abc}(u))/[n(n+1)(n+2)]$
by the six pairings. Thus $ML_i M^\dagger$ has eigenvalue one
on the linear functions and $2/(n+2)$ on the remaining cubics.
Since $P_i=M^\dagger M$ and $M^\dagger\Pi$ has range in $L_i$,
we obtain the first bound in~\eqref{eq:noise-conditional}.

For a chance repeat $e_i=P_i\Gamma_S w_0$, the tensor $w_0$ has
already failed every Bell test for a return. This removes the leading
linear term. Return to the ambient
$d$-dimensional coordinates. For $g_0=\Gamma_S w_0$, put
$\xi=\Gamma_{S\setminus\{i\}}w_0$
with indices $a,b,c$ for $X_i,Y_i,Q$. By the sphere second moment,
\[
 \Pi M g_0=\frac d{n+1}\sum_{a,b,c}\xi_{abc}
           (\bar u_b J_{ac}+\bar u_c J_{ab}).
\]
The identity part of $J$ contracts $X_i$ with $Q$ or $Y_i$.
The first contraction vanishes because $w_0$ failed the return
test. The second vanishes because $w_0$ is traceless. After factoring out $-d/(n+1)$, the two terms for each $P_j$
are $d^{-3/2}$ times Haar evaluations with columns $(j,i,j)$ and
$(j,j,i)$ on $(X_i,Y_i,Q)$, counting $Q$ as an extra $Y$. The tensor is traceless, so
the Haar estimate
gives $\|\Pi M g_0\|_{L^2}=O(k d^{-3/2})\|w_0\|=O(\delta^2)\|w_0\|$.
Since $g_0=L_i g_0$, this gives $\|e_i\|=\|M g_0\|\lesssim\delta\|w_0\|$.
Finally, with $D=(I-\Pi)ML_i$ we have
$L_i e_i=L_i M^\dagger\Pi M g_0+D^\dagger Dg_0$.
The first term costs $O(\delta^2)\|w_0\|$ by the preceding
calculation. The second costs the same since $\|D\|=O(\delta)$.
This proves the last estimate of
Lemma~\ref{lem:noise-step}. In particular, the component that
can interfere with a history still linear in $P_i$ has norm
only $O(1/d)$, as required in Appendix~\ref{sec:accum}.\qed

\section{Two measurement devices and an ordinary test}\label{app:collisions}

We first record the extension of Theorem~\ref{thm:c6} to estimating the mutual eigenspace disturbance of two fixed unknown bases, and then prove the nearly matching ordinary-circuit upper bound (Proposition~\ref{prop:ordinary}).

\begin{corollary}[Estimating two-basis disturbance]\label{cor:two-device}
Consider two devices with fixed unknown bases $U,V$ on $\C^d$, each making an unread measurement with known probability $p\in(0,1]$ and otherwise acting as the identity. Fix an additive accuracy $0<\eta<1/2$, and suppose $d$ satisfies $1-1/d>2\eta$ for $\operatorname{MED}^2$ (respectively $\sqrt{1-1/d}>2\eta$ for $\operatorname{MED}$; in particular, any $d\ge2$ suffices for $\operatorname{MED}^2$ when $\eta<1/4$). Estimating $\operatorname{MED}^2(U,V)$ (or $\operatorname{MED}(U,V)$) to additive accuracy $\eta$ with success probability at least $2/3$ takes $\Theta_\eta(1/p)$ calls using a block-slot switch and $\Omega_\eta(\sqrt d/p)$ calls using any adaptive ordinary circuit.
\end{corollary}

\begin{proof}
A block of $m=\lceil1/p\rceil$ calls to the first device gives
$(1-s)\id+s\Delta_U$ with $s=1-(1-p)^m\ge1-e^{-1}$, and
similarly for the second. Switching the blocks gives $\ket-$
only if both contain a measurement. By~\eqref{eq:visibility},
$2\Pr[-]=s^2\operatorname{MED}^2(U,V)$. Since $s$ is known,
$O_\eta(1/p)$ calls suffice to estimate $\operatorname{MED}^2(U,V)$ to additive accuracy $\eta$ with success probability at least $2/3$ (and for $\operatorname{MED}(U,V)$, estimating $\operatorname{MED}^2(U,V)$ to accuracy $\eta^2$ and taking the square root achieves accuracy $\eta$, since $|\sqrt a-\sqrt b|\le\sqrt{|a-b|}$). Comparing two equal bases ($\operatorname{MED}^2=0$) against the computational and Fourier bases ($\operatorname{MED}^2=1-1/d>2\eta$, respectively $\operatorname{MED}=\sqrt{1-1/d}>2\eta$), the all-identity event $(1-p)^q$ yields the matching $\Omega(1/p)$ switch lower bound for every $d$ in the stated range.

For the ordinary lower bound, draw one Haar basis for both devices or two independent Haar
bases, then keep them fixed. In either case replacing both
boxes by $\mathcal M_p$ changes the mean output of a $q$-call
ordinary circuit by $O(pq/\sqrt d)$ in trace distance.
For a common basis apply Lemma~\ref{lem:noise-comparison} as
in Section~\ref{sec:noise-lower}. For independent bases hold $V$
fixed as a known operation and replace the $U$ calls, then
average over $V$ and replace the remaining calls.

For identical bases the disturbance is zero. For independent bases
$\E[1-\operatorname{MED}^2(U,V)]=2/(d+1)$ by~\eqref{eq:validation-pair}.
Thus $\operatorname{MED}^2\ge1-1/\sqrt d$ except with probability at most
$2\sqrt d/(d+1)$ by Markov's inequality. Once $d$ is large enough that $1-1/\sqrt d>2\eta$ (respectively $\sqrt{1-1/\sqrt d}>2\eta$) and $2\sqrt d/(d+1)\le1/4$ (e.g.\ $d\ge64$), an estimator of accuracy $\eta$ and success probability $2/3$ separates the mean outputs by at least $\frac23(1-\frac14)-\frac13=1/6$, requiring $\Omega(\sqrt d/p)$ ordinary calls. For the remaining bounded values of $d$ satisfying $1-1/d>2\eta$ (respectively $\sqrt{1-1/d}>2\eta$), the all-identity event on equal versus computational-and-Fourier bases gives the same $\Omega_\eta(\sqrt d/p)$ bound.
\end{proof}

To place both two-device disturbance testing and the single-device task of Theorem~\ref{thm:c6} under one ordinary algorithm below, note that we can combine the two devices into one: on each call, flip a
fresh fair coin to choose which device to use, keeping both bases
fixed. Conditional on two measurements, half the time the coin
selects the same device twice and the disturbance is zero. The mean
squared disturbance is therefore $\operatorname{MED}^2(U,V)/2$.
Each call still costs one query, so distinguishing zero from at
least $1/8$ takes $\Omega(\sqrt d/p)$ ordinary calls.

\subsection{An ordinary test for repeated labels}\label{app:ordinary-test}

We return to two devices with gap $1/4$. Mixing them as above
leaves a gap of at least $1/8$ for the ordinary test. Let $A,B$ be mixtures of unread
basis measurements. Given $(1-p)\id+pA$ and $(1-p)\id+pB$,
we test the mean $D_{AB}$ of $\operatorname{MED}^2(U,V)$
for independent draws from $A,B$. By~\eqref{eq:visibility},
$D_{AB}=2\Pr[-\mid A,B]$.

\begin{proposition}\label{prop:ordinary}
An ordinary circuit distinguishes $D_{AB}=0$ from $D_{AB}\ge1/4$
with success probability at least $2/3$ using $O(\sqrt d\log d/p)$ calls.
For Theorem~\ref{thm:c6}, take $A=B$ to be the unknown measurement
channel. Then $D_{AB}$ is zero or $(d-1)/(d+1)\ge1/3$.
\end{proposition}

\begin{proof}
Choose a device independently and uniformly on each call.
Conditional on a measurement this gives $C=(A+B)/2$. If $D_{AB}=0$,
the two basis draws agree almost surely up to phases and relabeling.
By independence they share a single fixed basis. If $D_{AB}\ge1/4$,
two draws from $C$ have mean squared disturbance at least $1/8$,
since half the time they come from different devices. These two
cases also cover the single device above, with $C$ given directly.

The idea is to look for two registers with the same hidden
label. Although the device keeps its outcome private, the
coherence between two addresses can tell us whether it
distinguished them. We prepare a list of
$r=\max(2,\lfloor\sqrt d/2\rfloor)$ independent maximally
mixed registers and a uniform superposition of their addresses.
On address $a$ we swap entry $a$ into a blank query register
$Q$, call the device once and undo the swap.
\par\smallskip
\noindent\includegraphics[width=\linewidth]{figures/address.pdf}\par\smallskip

The output goes back into slot $a$ of the list, and $Q$ returns cleanly to $\ket0$ (which rested untouched in slot $a$ during the call, even when the device disturbs the swapped entry).
All addresses share the same basis draw because the swaps
surround a single call. We keep the address register for a
joint measurement with the addresses from later trials.

In the fixed-basis case, decompose $I/d^r$ as a mixture of lists
of basis states with independent uniform labels $j_1,\ldots,j_r$.
Condition on one such list. The call leaves each entry intact.
The environment can distinguish two addresses only when the
device measures and the labels differ. The address state therefore
has entries $\rho_{ab}=(1-p+p\mathbf1_{j_a=j_b})/r$. A projection
onto $v_{ab}=(\ket a-\ket b)/\sqrt2$ succeeds with probability
zero for equal labels and $p/r$ for different labels. For
example, if addresses 1 and 3 share a label, columns 1 and 3 of
$\rho$ coincide, so the difference of those two addresses is
absent. Here is the case $r=4$, $p=1$ with distinct $i,j,k$.
\par\smallskip
\noindent\includegraphics[width=\linewidth]{figures/collision.pdf}\par\smallskip

We use the same list for $t=\lceil(2r/p)\log(64d)\rceil$
calls in total, with a fresh address for each call.
Conditional on the fixed list, the addresses have joint state
$\rho^{\otimes t}$. To test whether a direction is absent on
every trial, put
\[
    D_{ab}=(I-\proj{v_{ab}})^{\otimes t},\qquad
    Z=\sum_{a<b}D_{ab},\qquad L=\binom r2,\quad \lambda=L/d .
\]
A collision makes the test $D_{ab}$ for its pair pass with
certainty. We do not know the pair and the projectors need
not commute. We accept a common basis using the single effect
$f(Z)$ on the addresses, where $f(z)=\min(z,1)$.

For a common basis fix a list with $K$ colliding pairs. For any purification $\psi$
of the address state, a colliding pair has $D_{ab}\psi=\psi$. For any other
pair $\|D_{ab}\psi\|^2=(1-p/r)^t$. Thus
$\|(Z-K)\psi\|\le L e^{-pt/(2r)}\le\lambda/64$.
Since $f$ is $1$-Lipschitz, applying this estimate in an eigenbasis
of $Z$ bounds the acceptance probability within $\lambda/64$ of $f(K)$. The collision probability is at least
$\lambda-\lambda^2/2$ by inclusion--exclusion, since two distinct pairs
collide with probability $1/d^2$. For $r\ge3$ we have $\lambda\le1/8$,
and for $r=2$ the collision probability is exactly $\lambda$.
Hence acceptance is at least $59\lambda/64$.

When the basis can change, the calls can disturb the list and
the address registers need no longer be independent. Since
$f(Z)\preceq Z$, we can analyze one pair at a time. For a fixed
pair $a,b$ we may test each address as soon as we obtain it,
since we never reuse it. For a fixed basis draw $U$, the Kraus operators for detecting
$v_{ab}$, including the probability of a measurement, are
$\sqrt{p/(2r)}(P_i^{(a)}-P_i^{(b)})$. Squaring and summing over
$i$ gives the detection effect
$(p/r)(I-\sum_i P_i^{(a)}P_i^{(b)})$. Thus the same basis enters
twice, once at each address.

Let $X=\E_U\sum_i P_i\otimes P_i$, with $U$ drawn from $C$.
Squaring $X$ brings in a second independent basis, so
\eqref{eq:med} gives mean squared disturbance
$D_C=1-\Tr(X^2)/d\ge D_{AB}/2$. Let $\tau_j$ be the
unnormalized list state after avoiding $v_{ab}$ for $j$ trials,
with $\tau_0=I/d^r$. The unconditional map is unital and trace
preserving. Since the detection Kraus operators are Hermitian,
subtracting the detection map gives an avoidance map $R$ with
\[
             R(I)=R^\dagger(I)=I-(p/r)(I-X_{ab}),
\]
where $X_{ab}$ denotes $X$ acting on list registers $a$ and $b$.
Thus $\tau_j\preceq\tau_0$. Writing $\Tr\tau_{j+1}=\Tr(\tau_j R^\dagger(I))=(1-p/r)\Tr\tau_j+(p/r)\Tr(\tau_j X_{ab})$ and applying $2X_{ab}\preceq I+X_{ab}^2$ together with $\tau_j\preceq\tau_0$ on the $X_{ab}^2$ term gives
\[
 \Tr\tau_{j+1}\le(1-p/(2r))\Tr\tau_j+
                \frac p{2r}\Tr(\tau_0 X_{ab}^2),\qquad
 \Tr(\tau_0 X_{ab}^2)=\frac{1-D_C}{d}.
\]
It follows that $\E D_{ab}=\Tr\tau_t\le (1-D_C)/d+e^{-pt/(2r)}$.
Whenever $D_C\ge1/8$, in particular if $D_{AB}\ge1/4$, this gives
$\E f(Z)\le\E Z\le57\lambda/64$.
Finally $d<4(r+1)^2$, so $\lambda>r(r-1)/(8(r+1)^2)\ge1/36$.
The two acceptance probabilities differ by at least $\lambda/32$.
A constant number of independent repetitions therefore suffices.
The logarithm in the query count comes from making the chance
of missing a direction small enough for all $\binom r2$ pairs.
\end{proof}

\endgroup
\Needspace{7\baselineskip}
\pdfbookmark[1]{Earlier version and independent work}{earlier}
\section*{Earlier version and independent work}\label{sec:prior}
The first version~\cite{li2026v1} ruled out exact simulation
for general channels and gave an $O(d^2/\eps)$ simulation.
On qubit registers it proved an $\Omega(d^{1/4})$ lower
bound at fixed error. For the noise test it gave the block
protocol in Theorem~\ref{thm:c6} and an $\Omega(d^{1/16}/p)$
lower bound on qubit registers by applying Ma and
Huang's theorem~\cite{mahuang2025} to identical and mutually
unbiased bases.

We obtained the earlier simulation results and the hidden-basis
comparison in September 2026. The
\href{https://github.com/dtlics/Indefinite-Causal-Order/blob/0721317a5bb955a13bdec324af80137199a352bf/proofs/lean/THEOREMS.txt}{October
snapshot} of the repository~\cite{repo} lists the exact
impossibility result for general channels, the earlier fixed-error
lower bound and the comparison of identical and mutually unbiased
bases. The repository also contains certificates and formal
proofs using Lean-QIT~\cite{leanqit2026}.

While preparing the first version we learned of independent work
by Cheng~\cite{cheng2026} and Goldin~\cite{goldin2026}. Cheng
proved exact impossibility for general channels. Theorems S3.2
and S3.4 and Corollary S3.10 of version four give an
$O(d^2/\eps)$ simulation and an $\Omega(d^2)$ lower bound for
every fixed $0<\eps<1/2$ in arbitrary dimension. Cheng also
locates a common pair of calls, using two independent Haar
isometries. Goldin proved an $\Omega(d^{1/3})$ lower bound
even for identical channels via a different one-bit problem.

Here we narrow the exact obstruction to a fair mixture of two
unitaries and determine the cost of accuracy for general channels
(Theorems~\ref{thm:exact-simulation}, \ref{thm:simulation-summary}
and~\ref{thm:separate}). Comparing a fixed Haar basis with fresh
draws raises the ordinary lower bound for the noise test to
$\Omega(\sqrt d/p)$ (Lemma~\ref{lem:noise-comparison}), nearly
matched by the $O(\sqrt d\log d/p)$ ordinary test of
Proposition~\ref{prop:ordinary}.

\Needspace{10\baselineskip}
\begingroup
\small
\pdfbookmark[1]{References}{paperrefs}
\setlength{\bibsep}{1.35pt plus .6pt minus .5pt}
\bibliographystyle{unsrtnat}
\bibliography{references}
\endgroup
\end{document}